\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hmargin=0.94in,vmargin=1in]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{enumitem}
\usepackage{xcolor}
\newcommand{\versiondate}{December 22, 2026}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Uniform open image for Drinfeld modules of higher rank (Version 3)},
  pdfauthor={Dakota Charles Baker},
  pdfsubject={Version 3, \versiondate}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{fact}[theorem]{Fact}
\newtheorem{introthm}{Theorem}

\newtheorem{introcor}[introthm]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Fq}{\mathbb{F}_q}
\newcommand{\FQ}{\mathbb{F}_Q}
\newcommand{\Fbar}{\overline{\mathbb{F}}_q}
\newcommand{\kbar}{\overline{k}}
\newcommand{\Ahat}{\widehat{A}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cL}{\mathcal{L}}

\newcommand{\cV}{\mathfrak{v}}
\newcommand{\cG}{\mathcal{G}}

\newcommand{\cK}{\mathcal{K}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cU}{\mathcal{U}}

\newcommand{\fa}{\mathfrak{a}}
\newcommand{\fn}{\mathfrak{n}}
\newcommand{\fD}{\mathfrak{D}}
\newcommand{\fsl}{\mathfrak{sl}}
\newcommand{\fpgl}{\mathfrak{pgl}}
\newcommand{\nuG}{\nu_{\mathrm{G}}}
\newcommand{\vd}{v_\partial}
\newcommand{\Kd}{\mathcal{K}_\partial}
\newcommand{\wsum}{\sideset{}{^*}\sum}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Frac}{Frac}

\DeclareMathOperator{\spann}{span}
\DeclareMathOperator{\pr}{pr}
\DeclareMathOperator{\divv}{div}

\DeclareMathOperator{\adj}{adj}
\newcommand{\pole}{\wp}

\title{Uniform open image for Drinfeld modules of higher rank}

\author{Dakota Charles Baker}
\email{dcb@dakotacharlesbaker.com}

\keywords{Drinfeld modules, Galois representations, open image,
uniformity, isogenies, Drinfeld modular varieties}

\begin{document}

\begin{abstract}
Let $A$ be the ring of functions on a smooth projective geometrically
irreducible curve over $\Fq$ that are regular away from a fixed closed
point, and let $k$ be its field of fractions.  We prove that for all
integers $r\ge3$ and $D\ge1$ there is a constant $C(A,r,D)$ with the
following property: for every finite extension $L$ of $k$ of degree at most
$D$ and every Drinfeld $A$-module $\phi$ of rank $r$ over $L$ whose
characteristic map is the inclusion $A\subset L$ and whose endomorphism
ring over $\overline L$ is $A$, the image of the adelic Galois
representation of $\phi$ has index at most $C(A,r,D)$ in $\GL_r(\Ahat)$.
Moreover the closed commutator subgroup of the image contains a principal
congruence subgroup of $\SL_r(\Ahat)$ whose level depends only on $A$, $r$
and $D$.  The kernel of a primitive isogeny defined over an extension of
degree at most $d$ over $L$ has size at most $C(A,r,D)d$, and division
fields have degree bounded below by the order of $\GL_r$ over the
corresponding quotient of $A$, up to the constant.  For $A=\Fq[T]$ and composite rank, the
hypothesis on the endomorphism ring cannot be replaced by the absence of
complex multiplication.  The core of the proof is an arithmetic theorem on
projective packets.  For fixed admissible coefficient data, no sequence of
normalized Drinfeld modules of rank $r$ with geometric endomorphism ring $A$,
of bounded coefficient-field degree over $k$ and with heights tending to
infinity, has packets invariant under the Galois groups of their numerical
coefficient fields at either kind of evaluation: points $z_n\in Z(B_n)$
over finite extensions $B_n$ of the fixed finite field $F_c$ of the
coefficient data, with $[B_n:F_c]\to\infty$, that eventually avoid every
fixed proper closed subvariety of the evaluation variety $Z$, or
truncations of growing order of one fixed generic $F_c[[u]]$-arc in $Z$.
Its proof uses Pl\"ucker volumes, a valuation at the initial end of the
truncated algebras, a Frobenius-adapted metric, the ramification of
auxiliary division fields and a differential argument.  At large primes it
is combined with the theorem of Larsen and Pink on finite subgroups of
algebraic groups, and at small primes with an openness criterion for
compact subgroups of products of special linear groups over local fields of
positive characteristic and a finite-level commutator certificate; in this
way it gives, for levels supported on a fixed finite set of primes, the
finiteness of points of bounded degree with geometric endomorphism ring
$A$ on
Drinfeld modular varieties of large level index.  The constant is not made
explicit.
\end{abstract}

\maketitle

\begin{center}
\small Version 3 (\versiondate)
\end{center}

\section{Introduction}
\label{sec:intro}

\subsection{Setting}

Let $\Fq$ be a finite field of characteristic $p$, let $X$ be a smooth
projective geometrically irreducible curve over $\Fq$, let $\infty$ be a
closed point of $X$, let $A$ be the ring of rational functions on $X$
regular away from $\infty$, and let $k=\Frac(A)$.  Throughout, $L$ denotes
a finite extension of $k$ inside a fixed algebraic closure $\kbar$,
$L^{\rm sep}$ its separable closure in $\kbar$, and
$G_L=\Gal(L^{\rm sep}/L)$.  For $0\ne a\in A$ put $\deg a=\log_q\#(A/aA)$.
A Drinfeld $A$-module of rank $r$ over $L$ \emph{with characteristic map
the inclusion} is a ring homomorphism $\phi\colon A\to L\{\tau\}$,
$a\mapsto\phi_a$, into the twisted polynomial ring ($\tau c=c^q\tau$) such
that $\phi_a$ has constant term $a$ and $\tau$-degree $r\deg a$ for every
$a\ne0$ \cite{Dri74}, \cite[Ch.~4]{Gos96}.
For a nonzero ideal $\fa$ of $A$ the
$\fa$-division points $\phi[\fa]$ form a free $A/\fa$-module of rank $r$
inside $L^{\rm sep}$ on which $G_L$ acts, and passing to the limit gives the
adelic representation
\[
  \rho_\phi\colon G_L\longrightarrow\GL_r(\Ahat),\qquad
  \Ahat=\varprojlim A/\fa=\prod_\lambda A_\lambda,
\]
with reductions $\bar\rho_{\phi,\fa}\colon G_L\to\GL_r(A/\fa)$.  Pink and
R\"utsche proved that if $\End_{\overline L}(\phi)=A$, then $\rho_\phi(G_L)$
is open in $\GL_r(\Ahat)$, over every finitely generated field of generic
characteristic \cite[Theorem~0.1]{PR09}.  This is the analogue for
Drinfeld modules of Serre's open image theorem for elliptic curves without
complex multiplication \cite[\S4, Th\'eor\`eme~3]{Ser72}.
The index depends on $\phi$.  For elliptic curves over $\mathbb{Q}$ without
complex multiplication, Serre asked whether the residual image is
surjective at every prime above a bound independent of the curve
\cite[\S4.3]{Ser72}; Mazur's theorem on rational isogenies of prime degree
\cite[Theorem~1]{Maz78} is the classical result in this direction.
In a companion paper \cite[Version~2, Theorem~A(a)]{Bak26} we proved a
uniform bound for the adelic index of rank-two Drinfeld $\Fq[T]$-modules
with characteristic map $T\mapsto\theta$, geometric endomorphism ring
$\Fq[T]$ and a fixed bound on the total degree of the field of definition
over $\Fq(\theta)$.
The present paper treats every rank $r\ge3$ and every $A$ as above.

\subsection{Results}

\begin{introthm}
\label{thm:A}
Let $A$ and $k$ be as above, and fix integers $r\ge3$ and $D\ge1$.  There
are a constant $C(A,r,D)$ and a nonzero ideal $\fn=\fn(A,r,D)$ of $A$ such
that for every finite extension $L/k$ with $[L:k]\le D$ and every Drinfeld
$A$-module $\phi$ of rank $r$ over $L$ whose characteristic map is the
inclusion $A\subset k\subset L$ and which satisfies
$\End_{\overline L}(\phi)=A$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $[\GL_r(\Ahat):\rho_\phi(G_L)]\le C(A,r,D)$;
\item the closure of the commutator subgroup of $\rho_\phi(G_L)$ contains
      the principal congruence subgroup
      $\ker\bigl(\SL_r(\Ahat)\to\SL_r(A/\fn)\bigr)$.
\end{enumerate}
\end{introthm}

The degree $[L:k]$ is the total degree; $L$ need not be separable over $k$.
Our proof does not produce explicit values of $C(A,r,D)$ or $\fn(A,r,D)$.

The hypothesis $\End_{\overline L}(\phi)=A$ is stronger than the absence of
complex multiplication in the usual sense (an endomorphism ring whose
fraction field has degree $r$ over $k$), and in composite rank the weaker
hypothesis does not suffice: Proposition~\ref{prop:composite} gives, for
$A=\Fq[T]$ and every factorization $r=sh$ with $s,h>1$, a Drinfeld module of
rank $r$ over $k$ with $\End_{\kbar}(\phi)\cong\mathbb{F}_{q^s}[T]$, of rank
$s<r$ over $A$, whose adelic image has infinite index.

Call an isogeny $f\colon\phi\to\psi$ \emph{primitive} if its kernel contains
$\phi[\lambda]$ for no prime $\lambda$ of $A$.

\begin{introcor}
\label{cor:B}
Let $A$, $r$, $D$, $L$ and $\phi$ be as in Theorem~\ref{thm:A}, and put
$C=C(A,r,D)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every nonzero ideal $\fa$ of $A$,
      $[L(\phi[\fa]):L]\ge\#\GL_r(A/\fa)/C$.
\item If $L'/L$ is a finite extension of degree at most $d$ and
      $f\colon\phi\to\psi$ is a primitive isogeny defined over $L'$, then
      $\#\ker f\le C d$.
\end{enumerate}
\end{introcor}

For the torsion of Drinfeld modules over fields of bounded degree, an
explicit uniform bound, polynomial in the degree and valid in every rank
without any hypothesis on the endomorphism ring, is given in
\cite[Theorem~5 (p.~5; proof in Appendix~G, pp.~54--59) and
Corollary~8.1 (p.~31)]{Bak26b}; it is a quantitative form of
the uniform boundedness conjecture of Poonen
\cite[arXiv:math/9507217v1, Conjecture~2]{Poo97}.

The proof of Theorem~\ref{thm:A} rests on an arithmetic theorem about
\emph{projective packets}, Theorem~\ref{thm:C} below, whose precise
statement is Theorem~\ref{thm:packets} in Section~\ref{sec:packets}.  We
state it here informally.  Fix a nonconstant separating element $T\in A$
and put $\theta=T\in k$ and $R=r[k:\Fq(\theta)]$; after an extension of
degree at most $q^R-1$, the restriction of $\phi$ to $\Fq[T]$ has the form
\[
  \phi_T=\theta+g_1\tau+\cdots+g_{R-1}\tau^{R-1}+\tau^R,
\]
and we write $H(\phi)$ for the height of the point $(1:g_1:\dots:g_{R-1})$.
Fix \emph{coefficient data} as in Definition~\ref{def:data}.  They include
a geometrically integral affine variety $Z$ over $F_c=\mathbb{F}_s$,
where $s$ is a power of $q$, and one or two nonconstant maps to $\Spec A$.
In the two-map case neither map is the other composed with a power of
the $q$-power Frobenius, including the zeroth power.  The group is
$\PGL_r$ for one map, $\PGL_r\times\PGL_r$ for two maps, or the first jet
group $J^1\PGL_r$ for one map with its first jet when $p\nmid r$.
The data also specify a representation $\beta$ over $F_c(Z)$ and a
nonzero vector $x$ whose line is not fixed by the group.  At an evaluation
$z\in Z(B)$, the evaluated fundamental matrix or matrices of the Drinfeld
motive act on $x$ through $\beta$.  The resulting line over
$\kbar\otimes_{F_c}B$ is the \emph{packet}
(Definition~\ref{def:packet}).

\begin{introthm}[informal]
\label{thm:C}
Fix $A$, $r\ge3$, $D_0\ge1$ and coefficient data as in
Definition~\ref{def:data}.  There is no sequence of pairs $(\phi_n,z_n)$
with all of the following properties.  Each $\phi_n$ is a normalized
Drinfeld $A$-module of rank $r$ over $\kbar$ with characteristic map the
inclusion and geometric endomorphism ring $A$.  With
$F_n=kF_c(g_{1,n},\dots,g_{R-1,n})$, where $g_{j,n}$ are the coefficients
of the normalized $\phi_n$, we have $[F_n:k]\le D_0$ for every $n$ and
$H(\phi_n)\to\infty$.  The evaluations $(z_n)$ are either points of
$Z$ over finite extensions $B_n/F_c$ with $[B_n:F_c]\to\infty$ that
eventually avoid every fixed proper closed subvariety of $Z$, or the
reductions modulo $u^{N_n}$, with $N_n\to\infty$, of one fixed formal arc
over $F_c$ whose generic point maps to the generic point of $Z$.
For every $n$, choices as in Lemma~\ref{lem:fund}(c) give a packet of
$\phi_n$ at $z_n$ invariant over $F_n$.
\end{introthm}

The hypothesis $r\ge3$ is used in the rigidity of a congruent algebraic
graph (Lemma~\ref{lem:rigid}), in the commutator identities behind
Corollary~\ref{cor:PR}, Lemma~\ref{lem:linear} and \eqref{eq:Kij}, in the
recognition of transvections (Lemma~\ref{lem:typeA}) and in the level
separation of Proposition~\ref{prop:cert}.  For $r=2$ the proof of
Lemma~\ref{lem:rigid} does not apply: in $\PGL_2$ the subtorus on which the
two diagonal entries coincide is trivial, so its centralizer places no
condition on the image of a root group, and there is no diagonal entry
outside the $2\times2$ block to normalize.

For modules as in Theorem~\ref{thm:A}, the group theory turns a failure of
uniformity into such a sequence.  At a large prime, a residual image not
containing $\SL_r$ preserves a proper
subspace of a fixed representation, by the theorem of Larsen and Pink, or
satisfies a graph relation between two Frobenius-twisted coefficient
points.  At a fixed small prime, a limit of images whose commutator
subgroup is not open fails one of three algebraic conditions (Zariski
density, density of first jets, absence of a graph relation between two
coefficient embeddings), and each failure yields an invariant line over a
truncated algebra.  Theorem~\ref{thm:C} excludes all of these.  In
particular it gives, for the higher-dimensional Drinfeld modular varieties,
the finiteness of points of bounded degree with geometric endomorphism ring
$A$ on quotients of large level index, for levels supported on a fixed
finite set of primes (Theorem~\ref{thm:modfin}); we do not use the
geometry of these varieties.

\subsection{The method}

The proof of Theorem~\ref{thm:C} is by contradiction and estimates, at the
places of the fields $F_n$, the different of $F_n$ over a fixed base and
the order of a fixed nonzero differential, which are related by
Riemann--Hurwitz.  The packet satisfies a Frobenius difference equation
$\sigma P=\cB P$ whose matrix has height $O(H+1)$.  Viewing a line over a
coefficient algebra of dimension $b$ as a numerical subspace of dimension
$b$, the difference equation bounds its Pl\"ucker height by $O(b(H+1))$
(Section~\ref{sec:volume}).  A Siegel lemma after Frobenius pullback and a
Frobenius amplification turn this into detectors: a polynomial row that is
small on the packet at a typical place is small on the whole algebraic
relation space of the packet (Section~\ref{sec:typical}).  That relation
space is the whole representation, by a specialization argument that uses
the theorem of Pink and R\"utsche for a single module over an ultraproduct
field (Lemma~\ref{lem:generic}).

For a truncated algebra $\mathbb{F}_s[u]/u^N$ a single generator of the
packet need not have bounded coefficients, and the naive projective chart
fails.  The Pl\"ucker increments of the packet are monotone, which yields a
generator with bounded coefficients through half the length, and the
initial end of the truncated algebras carries a multiplicative valuation
whose completion is a field (Section~\ref{sec:thick}).  In that field the
packet is uniformly generic, and this controls each purely inseparable
coefficient projection of the inverse Frobenius iterates of the difference
equation.  The resulting metric bounds the different of the division
fields at fixed auxiliary primes (Section~\ref{sec:aux}).  A reverse
isogeny at such a prime reduces the poles of the module by a fixed large
factor and has small top coefficients (Section~\ref{sec:deflation}).  A
comparison of two conjugate systems through the algebraic stabilizer of
their relation space (Sections~\ref{sec:two}--\ref{sec:contact}) shows that
the different of $F_n$ is $o(H)$, and differentiating the isogeny relation
shows that a fixed differential has order at least a fixed multiple of
$H$; these two facts contradict Riemann--Hurwitz
(Section~\ref{sec:proofC}).  In this way the existence of invariant
packets forces the genus of the coefficient fields to grow linearly in the
height, while their different stays sublinear.

The adelic part follows the outline of Serre's argument.  At large primes,
for normalized modules with geometric endomorphism ring $A$, we combine
Theorem~\ref{thm:C} with the theorem of Larsen and Pink
\cite{LP11}, a uniform determinant bound, a first-order cocycle computation
and commutator identities.  The determinant bound is proved by comparing
the determinant line of the motive with that of one fixed module
(Proposition~\ref{prop:det}); the facts on automorphisms and isogenies of
groups of type $A$ that we need are proved in Section~\ref{sec:large}.  At
the finitely many small primes we use a finite-level commutator
certificate: either the index of the image grows by a factor of two between
two fixed levels, or the commutator subgroup contains a fixed principal
congruence subgroup.  A limit of images of high index is excluded by an
openness criterion for compact subgroups of products of $\SL_r$ over local
fields of positive characteristic (Proposition~\ref{prop:compact}), proved
with an order generated by the adjoint image and a power-series scalar ring
acting on the left, whose hypotheses are supplied by Theorem~\ref{thm:C}.

\subsection{Related work}

Pink and R\"utsche \cite[Theorem~0.1]{PR09} proved openness of the adelic image for one
module at a time, in every rank and over every finitely generated field of
generic characteristic.  Their proof uses Pink's theory of compact
subgroups of linear algebraic groups over local fields
\cite[Definition~0.1 and Main Theorem~0.2]{Pin98}, which
describes such groups through models over closed subrings; the openness
criterion of Section~\ref{sec:compact} is closely related to that work,
and we give its proof in full.  Larsen and Pink
\cite[Theorems~0.2 and~0.6]{LP11} gave a
classification-free description of finite subgroups of algebraic groups in
positive characteristic, which we use for the residual images at large
primes.  That the determinant of the Galois representation of a Drinfeld
module is the representation of a rank-one module is due to Anderson
\cite{And86} and van der Heiden \cite{vdH04}, and rank-one modules are
described by the explicit class field theory of Hayes \cite{Hay74,Hay79};
our determinant bound avoids these inputs by a direct comparison.  For odd
$q$ and rank $r\ge3$, Ray \cite[Theorem~A]{Ray26} proves that for a
density-one set of polynomial tuples $(g_1,\dots,g_r)$, ordered by degree,
the module $\phi_T=\theta+g_1\tau+\dots+g_r\tau^r$ over $\Fq(\theta)$ has
adelic image of index dividing $q-1$ and commutator subgroup equal to
$\SL_r(\widehat{\Fq[T]})$.  Theorem~\ref{thm:A} gives bounds for all modules
with geometric endomorphism ring $A$ over extensions of bounded total
degree, for fixed $A$, $r$ and $D$.
Ishii and Sakamoto \cite[Theorems~1.1 and~6.1]{IS26} determine the
$\Fq(\theta)$-rational points of $Y_0(\fn)$ for every nonzero ideal
$\fn$ of $\Fq[T]$, giving the possible levels of cyclic isogenies over
$\Fq(\theta)$ of rank-two $\Fq[T]$-modules.  For $A=\Fq[T]$, the companion paper
\cite[Version~2, Theorem~A(a) and~(c)]{Bak26} proves the rank-two
analogue of Theorem~\ref{thm:A} for every $q$.  Its small-prime argument
uses the function-field Mordell--Lang theorem and a gonality bound
obtained by reduction at a fixed prime of odd degree away from the level
\cite[Version~2, Propositions~2.16 and~11.5]{Bak26}.  For $q\ge5$ a
linear gonality bound also follows from Cornelissen, Kato and Kool
\cite[arXiv:1211.2681v3, Theorem~8.4]{CKK15}.  We use neither gonality
nor the function-field Mordell--Lang theorem here.

Explicit Drinfeld modules with surjective adelic Galois representation
were constructed by Zywina \cite[Theorem~1.2]{Zyw11} in rank two for odd
$q\ge5$ and by Chen
\cite[Ch.~3, Main Theorem]{Che22} in each odd prime rank $r$ for
$q\equiv1\bmod r$ and $p$ sufficiently large in terms of $r$.
For odd $q\ge7$, Kumar and Shit \cite[arXiv:2510.04007v1, p.~2 and Theorem~7.1]{KS25}
prove adelic surjectivity for a family of rank-three $\Fq[T]$-modules over
$\Fq(\theta)$ with $\phi_T=\theta+u^{q-1}\tau+v^{q-1}\tau^2+\theta^{q-1}\tau^3$.  The
parameters $u,v\in\Fq[\theta]$ satisfy
$\gcd(u,\theta^q-\theta)\in\{\theta,\theta^q-\theta\}$ and
$\gcd(v,\theta^q-\theta)=1$.
For $\Fq[T]$-modules over $\Fq(\theta)$ of rank $r\ge2$ with good reduction
at every finite prime, Chen \cite[Proposition~6.1]{Che26} proves
irreducibility of the residual representation at all primes of degree
above an explicit bound depending only on $r$.
For $p>3$, Chen \cite[Theorem~C(c) and Remark~5.3]{Che26} proves that
every rank-three Drinfeld $\Fq[T]$-module over $\Fq(\theta)$ without
complex multiplication and with good reduction at every finite prime
has surjective residual representation at every prime of degree at least $13$.
Poonen \cite[arXiv:math/9507217v1, Conjecture~2]{Poo97} formulated the
uniform boundedness conjecture for
torsion over extensions of bounded degree for general $A$ and proved it
in rank one \cite[arXiv:math/9507217v1, Theorem~1]{Poo97}.  In rank two
for $A=\Fq[T]$, Schweizer \cite{Sch03}
bounded the $\mathfrak p$-primary torsion uniformly for a fixed prime
$\mathfrak p$ and a fixed bound on the extension degree
\cite[Theorem~5.3]{AHP24}.  P\'al \cite[arXiv:0708.4243v3,
Theorem~1.4]{Pal10} settled the case of
$\mathbb{F}_2(T)$ itself, and Armana \cite[Th\'eor\`eme~7.5]{Arm12}
obtained results for prime levels of degrees three and four over
extensions of small degree.  In every rank, Ishii proved a uniform bound
on $\mathfrak p$-primary torsion for a fixed prime $\mathfrak p$ along a
fixed one-dimensional family over a finitely generated extension $L/k$,
as the parameter ranges over $L$-rational points
\cite[Theorem~5.4]{AHP24}.
The survey \cite[\S5]{AHP24} describes these
results, and describes the uniform version of the open image theorem as
open in every rank $r\ge2$.  Isogeny estimates for Drinfeld modules in
terms of the height were proved by David and Denis \cite{DD99};
Corollary~\ref{cor:B}(b) instead bounds the kernel of a primitive isogeny
over an extension of bounded degree independently of the height, for
modules with endomorphism ring $A$.

For a fixed $\phi/L$ as in Theorem~\ref{thm:A}, the Pink--R\"utsche index bound
\cite[arXiv:0810.3147v1, Theorem~3.1]{Bre10} gives the estimate in
Corollary~\ref{cor:B}(a) with a constant depending on $\phi$ and $L$, since the
division-field degree equals the order of the image at that level.  Breuer
\cite[arXiv:0810.3147v1, Corollary~4.2]{Bre10} bounds the degree of any cyclic isogeny
from $\phi$ defined over a finite extension $E/L$ by $C(\phi,L,r)[E:L]^{1/(r-1)}$.
The bounds of Corollary~\ref{cor:B} are uniform for fixed $A$, $r$ and $D$,
and part~(b) allows noncyclic primitive kernels.

\subsection{Version note}

Versions~1 and~1.1 omitted the hypothesis that the geometric endomorphism
ring is $A$ in Propositions~\ref{prop:residual}, \ref{prop:locallift}
and~\ref{prop:indep}.  The example $\phi_T=\theta+\tau^r$ in
Remark~\ref{rem:extra-constants} shows why the hypothesis is needed.
Version~2 adds it to all three propositions.  Theorem~\ref{thm:A}
already includes the hypothesis, and Corollary~\ref{cor:B} inherits it.

Version~3 adds Lemma~\ref{lem:ftpg}, the fundamental theorem of projective
geometry in the form used in Lemma~\ref{lem:typeA}, with its proof; it
writes out several arguments in full and adds exact locators.  No other
result changes, and no earlier result is renumbered.

\section{Preliminaries}
\label{sec:prelim}

\subsection{Conventions and normalization}
\label{subsec:normal}

Fix once and for all a nonconstant element $T\in A$ such that $k$ is
separable over $\Fq(T)$; such an element exists because $A$ is not
contained in $k^p$.  Since $T$ has its only pole at $\infty$, $A$ is the
integral closure of $A_0=\Fq[T]$ in $k$ and is a free $A_0$-module of rank
\[
  d_A=[k:k_0],\qquad k_0=\Fq(\theta),\qquad \theta:=T\in k .
\]
We keep two copies of the variable apart: $T$ is the element of the
coefficient ring $A$, and $\theta$ is its image in the base field.  Put
$R=rd_A$.  For a Drinfeld $A$-module $\phi$ of rank $r$ over $L$ the
restriction $\phi|_{A_0}$ has $\tau$-degree $r\deg T=R$, so
\[
  \phi_T=\theta+g_1\tau+\dots+g_{R-1}\tau^{R-1}+\Delta\tau^R,
  \qquad g_i\in L,\ \Delta\in L^\times .
\]
We call $\phi$ \emph{normalized} if $\Delta=1$.

\begin{lemma}
\label{lem:normalize}
Let $\phi$ be as above, let $\xi\in\kbar$ with $\xi^{q^R-1}=\Delta^{-1}$,
and put $L'=L(\xi)$.  Then $\tilde\phi=\xi^{-1}\phi\,\xi$ is a normalized
Drinfeld $A$-module over $L'$, the map $x\mapsto\xi^{-1}x$ is a
$G_{L'}$-equivariant isomorphism of $A$-modules from the torsion of $\phi$
to that of $\tilde\phi$, $[L':L]\le q^R-1$, and
$\End_{\kbar}(\tilde\phi)\cong\End_{\kbar}(\phi)$.  In particular
$\rho_{\tilde\phi}(G_{L'})$ is conjugate in $\GL_r(\Ahat)$ to
$\rho_\phi(G_{L'})\subseteq\rho_\phi(G_L)$.
\end{lemma}

\begin{proof}
The top coefficient of $\xi^{-1}\phi_T\xi$ is $\Delta\xi^{q^R-1}=1$, and
conjugation by $\xi\in L'$ commutes with $G_{L'}$.  The rest is immediate.
\end{proof}

\emph{Heights and places.}  For a finite extension $F$ of $k_0$ and a place
$w$ of $F$ we write $v_w$ for the normalized valuation of $F$ at $w$,
extended with rational values to algebraic extensions of the completion,
and $\deg w=[\kappa(w):\Fq]$.  We write
\[
  \wsum_w c_w=\sum_w\frac{\deg w}{[F:k_0]}\,c_w .
\]
For a finite extension $F'/F$, use $c_{w'}=e(w'/w)c_w$ with the normalized
valuations at the places $w'$ above $w$.  Then the sum is unchanged, since
$\deg w'=f(w'/w)\deg w$ and
$\sum_{w'\mid w}e(w'/w)f(w'/w)=[F':F]$.  The height of $(x_0:\dots:x_n)\in\PP^n(F)$ is
$h(x)=\wsum_w\max_i(-v_w(x_i))$.  For a normalized $\phi$ put
\[
  H(\phi)=h(1:g_1:\dots:g_{R-1})=\wsum_w m_w,\qquad
  m_w=\max\bigl(0,\max_j(-v_w(g_j))\bigr).
\]
\emph{Coefficient fields.}  Let $F_c$ be a finite extension of $\Fq$; in
Sections~\ref{sec:packets}--\ref{sec:obstr} it is the constant field of the
coefficient data (Definition~\ref{def:data}), after the fixed constant
extensions of Lemma~\ref{lem:frames} and Section~\ref{sec:obstr}, and
elsewhere $F_c=\Fq$.  Let $k'=kF_c$ be the compositum of $k$ with $F_c$,
and for a normalized $\phi$ over $\kbar$ put
$F_\phi=k'(g_1,\dots,g_{R-1})$.
It contains the coefficients of every $\phi_a$: writing $\phi_a=\sum_ib_i\tau^i$ with $b_0=a$, the coefficient of
$\tau^i$ in $\phi_a\phi_T=\phi_T\phi_a$ gives $b_i(\theta^{q^i}-\theta)$ as a
polynomial in $b_0,\dots,b_{i-1}$ and the $g_j$, and
$\theta^{q^i}\ne\theta$ for $i\ge1$.  No coefficients of a generator of a
packet are ever adjoined to $F_\phi$.  Restricting a Galois representation to an extension of degree at
most $D'$ changes its image by index at most $D'$, so in the uniformity
problem we may replace $L$ by $F_\phi$ and back at a bounded cost
(Section~\ref{sec:proofA}).

\emph{Gauss valuations.}  For a valued field $E$ and a polynomial, a
vector or a matrix with entries in $E$ or in a polynomial ring over $E$,
$\nu$ and $\nuG$ denote the minimum valuation of the entries, respectively
of all coefficients of the entries.

\subsection{An example in composite rank}

\begin{proposition}
\label{prop:composite}
Let $A=\Fq[T]$, let $r=sh$ with integers $s,h>1$, put $Q=q^s$ and let
$\phi$ be the Drinfeld module over $k=\Fq(\theta)$ with
\[
  \phi_T=\theta+\theta^{-1}\tau^s+\tau^{sh}.
\]
Then $\End_{\kbar}(\phi)$ is the image of $\FQ[T]$ under $c\mapsto c$,
$T\mapsto\phi_T$; it has rank $s<r$ over $A$, and
$[\GL_r(\Ahat):\rho_\phi(G_k)]=\infty$.
\end{proposition}

\begin{proof}
(1) \emph{Commutativity.}  Let $f=\sum_if_i\tau^i$ be a nonzero
endomorphism and $j$ the least index with $f_j\ne0$.  Comparing the
coefficients of $\tau^j$ in $f\phi_T=\phi_Tf$ gives
$f_j\theta^{q^j}=\theta f_j$, so $j=0$.  Hence $f\mapsto f_0$ is an injective
ring homomorphism $\End_{\kbar}(\phi)\to\kbar$, and the endomorphism ring
is commutative.

(2) Every $c\in\FQ$ commutes with $\phi_T$, since $c^{q^s}=c$; so
$\FQ[T]\to\End_{\kbar}(\phi)$, and every endomorphism commutes with $\FQ$.
Taking $c$ a generator of $\FQ$, the relation $fc=cf$ forces $f_i=0$
unless $s\mid i$, so $\End_{\kbar}(\phi)\subseteq\kbar\{\tau_Q\}$ with
$\tau_Q=\tau^s$.

(3) Let $v$ be a valuation of $\kbar$ extending the valuation of $k$ at
$\theta=0$, and choose $z$ with $z^{Q-1}=\theta$.  The module
$\phi'=z^{-1}\phi z$ has
\[
  \phi'_T=\theta+\tau_Q+\theta^{(Q^h-1)/(Q-1)}\tau_Q^h,
\]
with integral coefficients and reduction $\bar\phi'_T=\tau_Q$.  For an
additive polynomial $g$ over the completion $\cC$ of $\kbar$ and a real
$\varrho>0$ put $|g|_\varrho=\max_i|g_i|\varrho^{q^i}$, the Gauss
supremum on the disc of radius $\varrho$ centred at zero.  For a nonzero
additive inner polynomial $g'$, one has
$|g\circ g'|_\varrho=|g|_{|g'|_\varrho}$.  For a radius in the value
group, scale the input to the unit disc and divide the inner polynomial
by a coefficient of largest norm.  Its reduction is nonconstant.
Rescale the outer variable by the same coefficient and normalize the
outer polynomial.  Its nonzero reduction composed with the inner
reduction stays nonzero, giving the Gauss identity.  Density of the
value group and continuity give the identity for other radii.  If
either additive polynomial is zero, the composition is zero.  Let $f$
be a nonzero endomorphism of $\phi'$ and $\varrho_f=|f|_1$.  Then $|f\circ\phi'_T|_1=|f|_{1}=\varrho_f$,
while
\[
  |\phi'_T\circ f|_1=\max\bigl(|\theta|\varrho_f,\ \varrho_f^{Q},\
  |\theta|^{(Q^h-1)/(Q-1)}\varrho_f^{Q^h}\bigr).
\]
If $\varrho_f>1$ the right-hand side is at least $\varrho_f^Q>\varrho_f$,
and if $0<\varrho_f<1$ it is smaller than $\varrho_f$.  So every nonzero
endomorphism of $\phi'$ has integral coefficients and nonzero reduction.
Reduction is therefore an injective ring homomorphism from
$\End_{\kbar}(\phi')$ to the centralizer of $\tau_Q$ in $\Fbar\{\tau_Q\}$,
which is $\FQ[\tau_Q]$.  The reductions of the endomorphisms coming from
$\FQ[T]$ already fill $\FQ[\tau_Q]$.  Hence $\End_{\kbar}(\phi')$, and with
it $\End_{\kbar}(\phi)$, is the image of $\FQ[T]$.

(4) The endomorphisms are defined over $\FQ(\theta)$, a field of degree
$s$ over $k$, so at each prime $\lambda$ the group
$H_\lambda=\rho_{\phi,\lambda}(G_{\FQ(\theta)})$ commutes with the image of
$\End_{\kbar}(\phi)\otimes_AA_\lambda=\FQ\otimes_{\Fq}A_\lambda$ in
$\End(T_\lambda\phi)$.  To see faithfulness, write $\lambda=(P)$.
A nonzero class in $\FQ[T]/(P^m)$ has a representative $b$ with
$\deg_T b<m\deg_T P$.  Its action polynomial has degree
$q^{r\deg_T b}<q^{rm\deg_T P}$, the number of distinct $P^m$-torsion
points, so it cannot annihilate them all.  Passing to the limit and
localizing at $K_\lambda=\Frac A_\lambda$ gives a faithful action of
$\FQ\otimes_{\Fq}K_\lambda$ on $T_\lambda\phi\otimes_{A_\lambda}K_\lambda$.
This algebra has dimension $s\ge2$ over $K_\lambda$ and cannot lie in
the scalars, so its centralizer is a proper $K_\lambda$-subalgebra of
$M_r(K_\lambda)$.
Hence $H_\lambda$ lies in the unit group of that subalgebra, a proper
Zariski-closed subgroup of $\GL_r$.  A closed subgroup of finite index in
$\GL_r(A_\lambda)$ is open, so it contains a principal congruence subgroup
and is Zariski dense in $\GL_r$; therefore $H_\lambda$ has infinite index in
$\GL_r(A_\lambda)$.  Finally $\rho_\phi(G_k)$ contains $\rho_\phi(G_{\FQ(\theta)})$
with index at most $s$, so its projection to $\GL_r(A_\lambda)$, and with it
$\rho_\phi(G_k)$ in $\GL_r(\Ahat)$, has infinite index.
\end{proof}

Thus $\phi$ is not of complex multiplication type in the sense that
$\End_{\kbar}(\phi)\otimes k$ has degree $s<r$ over $k$, and the hypothesis
$\End_{\overline L}(\phi)=A$ of Theorem~\ref{thm:A} cannot be weakened to
that condition.

\subsection{Results from the literature}
\label{subsec:inputs}

Besides standard facts on global function fields and local fields and on
affine algebraic groups and their images, we use the following results.
The standard facts, with the places where we use them, are: the product
formula; the Riemann--Roch theorem \cite[Theorem~5.4]{Ros02}, which by
additivity of the Euler characteristic along a filtration with invertible
quotients gives $\chi(\cE)=\deg\cE+\operatorname{rk}(\cE)\,f(1-g)$ for a
vector bundle $\cE$ on a curve of genus $g$ with constant field
$\mathbb{F}_{q^f}$, degrees and dimensions being taken over $\Fq$
(Lemma~\ref{lem:siegel}); the different of a finite separable extension of
complete discretely valued fields, its expression $(P'(\pi))$ through the
minimal polynomial of a generator of the ring of integers
\cite[Ch.~III, \S6, Prop.~11, Cor.~2]{Ser79} (Section~\ref{sec:typical} and
Lemma~\ref{lem:matched}), its transitivity in towers
\cite[Ch.~III, \S4, Prop.~8]{Ser79} (Proposition~\ref{prop:auxdiff} and
Lemma~\ref{lem:matched}), its exponent $e-1$ for a ramification index $e$
prime to the residue characteristic, with separable residue extension
\cite[Ch.~III, \S6, Prop.~13]{Ser79} (Proposition~\ref{prop:auxdiff}), and
its expression $v_L(\fD_{L/K})=\sum_{s\ne1}i_G(s)$ for $L/K$ Galois
with separable residue extension, through the ramification groups
\cite[Ch.~IV, \S1, Prop.~4]{Ser79}, where $v_L$ is normalized and
$i_G(s)=\min_{z}v_L(sz-z)$ over the integers $z$ of $L$
(Section~\ref{sec:aux}); Hensel's lemma for a simple root
\cite[Ch.~II, \S4, Prop.~7]{Ser79}, applied after an unramified extension
whose residue field contains the residue roots
\cite[Ch.~III, \S5, Thm.~2]{Ser79}, Newton's method in the quantitative
form proved in Lemma~\ref{lem:matched}, and the roots read off from a
Newton polygon, in the form stated below (Section~\ref{sec:deflation});
the expression of the divisor of
the pullback of a differential as the conorm of its divisor plus the
different \cite[Theorem~7.15]{Ros02}, and the Riemann--Hurwitz formula
\cite[Theorem~7.16]{Ros02} (Section~\ref{sec:proofC})
(both are stated there for geometric extensions; for a finite separable
extension $F/K$ we apply them to $F/KF^0$, where $F^0$ is the constant
field of $F$, and use that the constant field extension $KF^0/K$ is
unramified); the
characterization of separating elements by $p$-independence
\cite[Prop.~3.10.2]{Sti09} (Sections~\ref{sec:typical} and~\ref{sec:proofC});
and the fact that, for a finitely generated extension $E$ of a perfect
field $E_0$ of characteristic $p$, an element $z\in E$ has $dz=0$, that is,
$Dz=0$ for every derivation $D$ of $E$ over $E_0$, if and only if $z\in E^p$
\cite[Ch.~VIII, Prop.~5.4]{Lan02} (Section~\ref{sec:proofC}).
For historical background on arithmetic inequalities on varieties, see Northcott
\cite{Nor49}.  We give the argument for the global function-field form of Northcott
finiteness here.  For fixed $D'$ and $H_0$, only finitely many points of
$\PP^n(\kbar)$ have total degree at most $D'$ over $k$ and height at most $H_0$.  (The coordinate ratios of such a point have minimal polynomials
over $k$ of degree at most $D'$ whose coefficients, being elementary
symmetric functions of the conjugates counted with multiplicity, have
height at most $D'H_0$; an element of $k$ of bounded height has a pole
divisor of bounded degree, there are finitely many effective divisors of
bounded degree on $X$, and the Riemann--Roch space of each of them is a
finite set; so the coordinate ratios are roots of finitely many
polynomials.)

For Newton polygons we use the following form.  Let $E$ be a field
complete for a rank-one non-archimedean valuation $v$, let
$f=\sum_na_nX^n\in E[X]$ be nonzero, and let $c$ be a real number such
that the minimum of $v(a_n)+nc$ over $n$ is attained at two distinct
indices; equivalently, the Newton polygon of $f$ has a side of slope
$-c$.  Then $f$ has a root of valuation $c$ in an algebraic closure of
$E$.  Indeed, let $n_0<N_0$ be the least and the largest index attaining
the minimum.  By \cite[Proposition~2]{Laz62}, $f=Pg$, where $P$ is a
$c$-extremal polynomial of degree $N_0-n_0>0$ and $g=\sum_nb_nX^n$ is a
Laurent series with $v(b_n)+nc\to+\infty$ as $|n|\to\infty$.  By
\cite[(2.7$'$)]{Laz62}, every root $x$ of $P$ in an algebraic closure of
$E$ has $v(x)=c$; the series $g$ converges at $x$ in the complete field
$E(x)$, and $f(x)=P(x)g(x)=0$.

\begin{fact}[Pink--R\"utsche {\cite[Thm.~0.1]{PR09}}]
\label{fact:PR}
Let $K$ be a finitely generated extension of $k$ and $\phi$ a Drinfeld
$A$-module of rank $r$ over $K$, with characteristic map the inclusion,
such that $\End_{\overline K}(\phi)=A$.  Then $\rho_\phi(G_K)$ is open in
$\GL_r(\Ahat)$.
\end{fact}

We use Fact~\ref{fact:PR} only for one module at a time, or for finitely
many modules fixed in advance, never for a family.  For rank one the
hypothesis on the endomorphism ring is automatic.

\begin{corollary}
\label{cor:PR}
In the situation of Fact~\ref{fact:PR}, suppose $r\ge3$ and let
$K'=K\Fbar$.  There is a finite
set $S_\phi$ of primes of $A$ such that
$\rho_\phi(G_{K'})\supseteq\prod_{\lambda\notin S_\phi}\SL_r(A_\lambda)$.
In particular, for distinct primes $\lambda_1,\dots,\lambda_m\notin
S_\phi$, the image of $G_{K'}$ in $\prod_i\GL_r(A/\lambda_i^2)$ contains
$\prod_i\SL_r(A/\lambda_i^2)$.
\end{corollary}

\begin{proof}
The open image contains $\ker(\GL_r(\Ahat)\to\GL_r(A/\fn))\supseteq
\prod_{\lambda\nmid\fn}\GL_r(A_\lambda)$ for some $\fn\ne0$.  Since
$\Gal(K'/K)$ is abelian, $\rho_\phi(G_{K'})$ contains the closure of the
commutator subgroup of $\rho_\phi(G_K)$, hence the closure of the
commutator subgroup of $\prod_{\lambda\nmid\fn}\GL_r(A_\lambda)$.  For
$r\ge3$ the commutator subgroup of $\GL_r(A_\lambda)$ contains every
elementary matrix, $E_{ij}(x)=[E_{il}(x),E_{lj}(1)]$ with $l\ne i,j$, and
these generate $\SL_r(A_\lambda)$.  Take $S_\phi$ the primes dividing
$\fn$.
\end{proof}

An isogeny $F\colon G\to G$ of a connected algebraic group over an
algebraically closed field of positive characteristic is a \emph{Frobenius
map} if some positive power of $F$ is a standard Frobenius map, that is,
the map $\mathrm{Frob}_{q'}$ attached to a model of $G$ over a finite field
$\mathbb{F}_{q'}$; $G^F$ denotes its group of fixed points.

\begin{fact}[Larsen--Pink {\cite[Thm.~0.6]{LP11}}]
\label{fact:LP}
The family $\mathbf{G}\to\Spec\mathbb{Z}$ of connected adjoint groups with a
fixed simple root system $\Phi$ possesses a representation
$\mathbf{G}\to\GL_n$ with the following property.  Consider any
algebraically closed field $\kappa$ and any finite subgroup $\Gamma$ of the
associated geometric fibre $G$ of $\mathbf{G}$.  If every $\Gamma$-invariant
subspace of $\kappa^n$ is $G$-invariant, the characteristic of $\kappa$ is
positive and there exists a Frobenius map $F\colon G\to G$ so that
$(G^F)^{\rm der}$ is simple and $(G^F)^{\rm der}\subseteq\Gamma\subseteq
G^F$.
\end{fact}

We apply Fact~\ref{fact:LP} with $\Phi=A_{r-1}$, so that $G=\PGL_r$ over
$\kappa=\Fbar$, and write $\beta_{LP}$ for the fibre of the representation.

\begin{fact}[Lang--Weil {\cite[Theorem~1, Lemma~1 and \S2, Corollary~2]{LW54}}]
\label{fact:LW}
Let $Z$ be a geometrically integral variety of dimension $n$ over
$\mathbb F_s$, and let $Y\subsetneq Z_{\overline{\mathbb F}_s}$ be a
closed subset defined over a finite extension of $\mathbb F_s$.
Regard $Z(\mathbb F_{s^a})$ as a subset of $Z(\overline{\mathbb F}_s)$.
As $a$ tends to infinity through the positive integers,
\[
\begin{aligned}
  \#Z(\mathbb F_{s^a})&=s^{an}+O(s^{a(n-1/2)}),\\
  \#\bigl(Z(\mathbb F_{s^a})\cap Y(\overline{\mathbb F}_s)\bigr)
    &=O(s^{a(n-1)}).
\end{aligned}
\]
The first implied constant may depend on $Z$ and the second on $Z$ and $Y$.
\end{fact}

\begin{proof}
If $n=0$, then $Z$ is the spectrum of a finite extension of
$\mathbb F_s$.  Geometric integrality forces this extension to be
trivial, and $Y$ is empty.  Suppose $n>0$.  Geometric integrality
also implies that $\mathbb F_s$ is algebraically closed in
$\mathbb F_s(Z)$, since a larger finite constant field would split
after extension to $\overline{\mathbb F}_s$.  Thus $Z$ is a model
to which \cite[\S2, Corollary~2]{LW54} applies.  With $Q=s^a$ its
error bound is $\gamma Q^{n-1/2}+B_Z Q^{n-1}$, giving the first estimate.

Since $Y$ is defined over a finite extension, it has only finitely
many conjugates under the $s$-power Frobenius.  Their union $D$
is defined over $\mathbb F_s$ by Galois descent and is proper
because $Z_{\overline{\mathbb F}_s}$ is irreducible.
As $Y\subseteq D$, it suffices to bound $\#D(\mathbb F_Q)$.
Cover $Z$ by finitely many affine opens over $\mathbb F_s$ and embed
each as a closed subvariety of an affine space over $\mathbb F_s$.
In each chart take the projective closure of the part of $D$ in that
chart.  For each dimension $m$ that occurs, the sum with multiplicity
one of its geometric irreducible components of dimension $m$ is a
positive cycle rational over $\mathbb F_s$, since Frobenius permutes
these components.  Its degree is fixed and $m\le n-1$.
By \cite[Lemma~1]{LW54} its support has $O(Q^m)$ points over
$\mathbb F_Q$.  Summing over the finitely many cycles and charts
gives the second estimate.
\end{proof}

We also use the fundamental theorem of projective geometry, in the
following form, and include its proof (see also Artin \cite{Art57}).  For
a vector space $V$ over a field $K$, the \emph{points} of $V$ are its
one-dimensional subspaces and the \emph{hyperplanes} its subspaces of
codimension one; for a set $S$ of points, $\langle S\rangle$ denotes the
subspace they span.

\begin{lemma}
\label{lem:ftpg}
Let $K$ be a field and $V$ a vector space of dimension $n\ge3$ over $K$.
Let $s$ be a bijection of the set of points of $V$ and $s'$ a bijection of
the set of hyperplanes of $V$ such that, for every point $P$ and every
hyperplane $H$, $P\subseteq H$ if and only if $s(P)\subseteq s'(H)$.  Then
there are a field automorphism $\mu$ of $K$ and a bijective additive map
$\lambda\colon V\to V$ with $\lambda(cv)=\mu(c)\lambda(v)$ for $c\in K$,
$v\in V$, such that $s(Kv)=K\lambda(v)$ for every $v\ne0$.
\end{lemma}

\begin{proof}
(a) \emph{Spans.}  Every subspace of $V$ is the intersection of the
hyperplanes containing it, since for $v$ outside a subspace $W$ some
linear form vanishes on $W$ and not at $v$.  Let $S$ be a set of points.
We write $H\supseteq S$ when $H$ contains every point of $S$.
A hyperplane $s'(H)$ contains $s(S)$ if and only if $H$ contains $S$, and
$s'$ is surjective; so for every point $P$,
\[
  s(P)\subseteq\langle s(S)\rangle
  \iff s(P)\subseteq s'(H)\ \text{for all}\ H\supseteq S
  \iff P\subseteq H\ \text{for all}\ H\supseteq S
  \iff P\subseteq\langle S\rangle .
\]
As $s$ is bijective, $s$ maps the points of $\langle S\rangle$ onto the
points of $\langle s(S)\rangle$.  Consequently $s$ maps the points of an
intersection $\langle S_1\rangle\cap\langle S_2\rangle$ onto those of
$\langle s(S_1)\rangle\cap\langle s(S_2)\rangle$, and $s$ preserves linear
independence of points: distinct points $P_1,\dots,P_m$ are dependent if
and only if some $P_i$ lies in $\langle P_j:j\ne i\rangle$.

(b) \emph{A frame.}  Let $e_1,\dots,e_n$ be a basis of $V$ and
$e_0=e_1+\dots+e_n$.  Choose $e'_i$ with $s(Ke_i)=Ke'_i$; by (a) they form a
basis.  Write a generator of $s(Ke_0)$ as $\sum_ic_ie'_i$.  If some $c_i$
were $0$, then $s(Ke_0)\subseteq\langle s(Ke_j):j\ne i\rangle$, and by (a)
$Ke_0\subseteq\langle Ke_j:j\ne i\rangle$, which is false.  Replacing $e'_i$
by $c_ie'_i$ we get $s(Ke_0)=K(e'_1+\dots+e'_n)$.  Let $g$ be the linear
automorphism with $g(e'_i)=e_i$.  The pair $P\mapsto g(s(P))$,
$H\mapsto g(s'(H))$ satisfies the hypothesis, and if $g\circ s$ is induced
by $\lambda$, then $s$ is induced by $g^{-1}\circ\lambda$.  So we may
assume that $s$ fixes $Ke_0,Ke_1,\dots,Ke_n$.  Then $s$ also fixes
$K(e_i+e_j)$ for $i\ne j$, the only point of
$\langle Ke_i,Ke_j\rangle\cap\langle Ke_0,Ke_l:l\ne i,j\rangle$, and
$K(e_i-e_j)$ for distinct $i,j\ge2$, the only point of
$\langle Ke_i,Ke_j\rangle\cap\langle K(e_1+e_i),K(e_1+e_j)\rangle$.

(c) \emph{Coordinates on the axes.}  For $2\le i\le n$ and $x\in K$, the
point $K(e_1+xe_i)$ lies on the line $\langle Ke_1,Ke_i\rangle$ and differs
from $Ke_i$.  By (a), $s$ maps the points of this line onto themselves and
fixes $Ke_i$, so $s(K(e_1+xe_i))=K(e_1+f_i(x)e_i)$ for a bijection
$f_i\colon K\to K$, with $f_i(0)=0$ and, by (b), $f_i(1)=1$.  For distinct
$i,j\ge2$ and $x\ne0$, the point $K(e_1+xe_j)$ is the only point of
$\langle K(e_1+xe_i),K(e_i-e_j)\rangle\cap\langle Ke_1,Ke_j\rangle$; applying
$s$ and (a) gives $f_j(x)=f_i(x)$.  Write $f=f_2=\dots=f_n$.

(d) \emph{All points off the hyperplane $\langle e_2,\dots,e_n\rangle$.}
We show $s(K(e_1+\sum_{i\ge2}x_ie_i))=K(e_1+\sum_{i\ge2}f(x_i)e_i)$ by
induction on the number of nonzero $x_i$; (c) covers at most one.  If
$x_j\ne0$ and $x_l\ne0$ with $j\ne l$, let $P_j$ and $P_l$ be the points
obtained by replacing $x_j$, respectively $x_l$, by $0$.  The point
$K(e_1+\sum_ix_ie_i)$ lies on the distinct lines $\langle Ke_j,P_j\rangle$
and $\langle Ke_l,P_l\rangle$, so it is their only common point, and the
induction hypothesis with (a) gives the claim.

(e) \emph{$f$ is a field automorphism.}  Let $x,y\in K$.  The point
$K(e_1+(x+y)e_2+ye_3)$ is the only common point of the distinct lines
$\langle K(e_1+xe_2),K(e_2+e_3)\rangle$ and
$\langle K(e_1+ye_3),Ke_2\rangle$.  Applying $s$, which fixes $K(e_2+e_3)$
and $Ke_2$, and using (d), gives
$K(e_1+f(x+y)e_2+f(y)e_3)=K(e_1+(f(x)+f(y))e_2+f(y)e_3)$, so
$f(x+y)=f(x)+f(y)$.  Similarly $K(e_1+xye_2+ye_3)$ is the only common point
of the distinct lines $\langle Ke_1,K(e_1+xe_2+e_3)\rangle$ and
$\langle K(e_1+ye_3),Ke_2\rangle$, and applying $s$ gives $f(xy)=f(x)f(y)$.
With $f(1)=1$ and bijectivity, $\mu=f$ is a field automorphism.

(f) \emph{The remaining points.}  A point $Q=K(\sum_{i\ge2}y_ie_i)$ is the
only common point of the line
$\langle Ke_1,K(e_1+\sum_{i\ge2}y_ie_i)\rangle$ and
the hyperplane $\langle Ke_2,\dots,Ke_n\rangle$, which $s$ maps onto
itself; by (d), $s(Q)=K(\sum_{i\ge2}\mu(y_i)e_i)$.  Put
$\lambda(\sum_{i=1}^nx_ie_i)=\sum_{i=1}^n\mu(x_i)e_i$.  For
$v=\sum_{i=1}^nx_ie_i\ne0$ with
$x_1\ne0$, (d) gives $s(Kv)=K(e_1+\sum_{i\ge2}\mu(x_i/x_1)e_i)
=K\lambda(v)$, and for $x_1=0$ this is the previous sentence.
\end{proof}

Beyond standard facts, the only results from the literature we use in
the proofs of our numbered results are those of Pink and R\"utsche, Larsen
and Pink, and Lang and Weil in Facts~\ref{fact:PR}, \ref{fact:LP}
and~\ref{fact:LW}; the closing remark of Section~\ref{sec:proofA} also uses
Ray's theorem \cite[Theorem~A]{Ray26} to exhibit an example.  The fundamental
theorem of projective geometry, which Lemma~\ref{lem:typeA} uses, is
proved in the form we need in Lemma~\ref{lem:ftpg}.
In particular we do not use Pink's theorem on compact subgroups of linear
algebraic groups \cite{Pin98}, the classification of automorphisms and
isogenies of groups of type $A$, or the class field theory of rank-one
Drinfeld modules as inputs: the special cases needed are proved in
Sections~\ref{sec:large} and~\ref{sec:compact}.

\section{Coefficient data and projective packets}
\label{sec:packets}

\subsection{Local quantities}
\label{subsec:local}

Let $\phi$ be normalized over a finite extension $F$ of $k_0$.  At a place
$w$ of $F$ put
\begin{equation}\label{eq:localq}
  m=m_w=\max_j\{0,-v(g_j)\},\qquad e=e_w=\max(0,-v(\theta)),\qquad
  \varrho=\varrho_w=\max_{1\le j<R}\frac{(-v(g_j))^+}{q^j-1}.
\end{equation}
Taking for $j$ an index with $-v(g_j)=m$ gives
\begin{equation}\label{eq:rhom}
  \frac{m}{q^{R-1}-1}\le\varrho\le\frac{m}{q-1}.
\end{equation}
Note that $\wsum_we_w=h(\theta)$ is a constant and $\wsum_wm_w=H(\phi)$.

\subsection{Coefficient data}

Write $X^\circ=\Spec A$.

\begin{definition}
\label{def:data}
\emph{Coefficient data} $\mathfrak{D}$ consist of:
\begin{enumerate}[label=\textup{(\roman*)}]
\item a finite field $F_c=\mathbb{F}_s$, $s$ a power of $q$;
\item a geometrically integral affine variety $Z$ over $F_c$;
\item one or two nonconstant morphisms $t_i\colon Z\to X^\circ$; in the
two-map case, for no $j\ge0$ is $t_2=\mathrm{Fr}^j\circ t_1$ or
$t_1=\mathrm{Fr}^j\circ t_2$, where $\mathrm{Fr}$ is the $q$-power Frobenius
of $X^\circ$ over $\Fq$;
\item a group $\Pi$, namely $\PGL_r$ (one map), $\PGL_r\times\PGL_r$ (two
maps), or $J^1\PGL_r$ (one map, together with its first jet at the
coefficient place; used only when $p\nmid r$), where
$J^1\PGL_r(B)=\PGL_r(B[\epsilon]/\epsilon^2)$;
\item a finite-dimensional representation $\beta$ of $\Pi$ over $F_c(Z)$
and a nonzero vector $x$ whose line is not fixed by $\Pi$.
\end{enumerate}
We replace the representation by the span of the orbit of $x$:
\begin{equation}\label{eq:orbitspan}
  V=\spann(\Pi x),\qquad M=\dim V .
\end{equation}
A factor of $\Pi$ acting nontrivially on the projective orbit is called
\emph{active}.  The representation and $x$ are taken in coordinates
regular at the points where they are evaluated, with $x$ unimodular there.
\end{definition}

\begin{definition}
\label{def:evaluations}
Let $\mathfrak{D}$ be coefficient data.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item A sequence of \emph{reduced evaluations} is a sequence of finite field
extensions $B_n$ of $F_c$ with $[B_n:F_c]\to\infty$ and points $z_n\in
Z(B_n)$ that escape every fixed proper closed subvariety: every fixed
nonzero regular function on $Z$ is nonzero at $z_n$ for all large $n$.
\item A sequence of \emph{thick evaluations} is a sequence
$B_n=F_c[u]/u^{N_n}$ with $N_n\to\infty$ and points $z_n\in Z(B_n)$ that
are the reductions of one fixed formal arc $\hat z\in Z(F_c[[u]])$ whose
generic point is the generic point of $Z$ (that is,
$F_c[Z]\to F_c[[u]]$ is injective).
\end{enumerate}
A fixed finite extension of the coefficient field can always be included in
$F_c$.  The algebra $B_n$ is a \emph{constant} algebra: the numerical
Frobenius $\sigma\colon c\otimes b\mapsto c^s\otimes b$ acts on
$\kbar\otimes_{F_c}B_n$ through the first factor and fixes $B_n$.
\end{definition}

\subsection{Motives and fundamental matrices}
\label{subsec:fund}

Let $\phi$ be a normalized Drinfeld $A$-module over a field $F\supseteq k$.
Its motive is $\cA(\phi)=F\{\tau\}$, with $F$ acting on the left, $A$ acting
on the right through $m\cdot a=m\phi_a$, and $\tau$ acting semilinearly by
left multiplication.  By right division by the monic $\phi_T$, $\cA(\phi)$ is
free over $F[t]$, where $t$ acts as right multiplication by $\phi_T$, on the
$R$ rows $1,\tau,\dots,\tau^{R-1}$.  In this basis $\tau$ acts by the
companion matrix
\begin{equation}\label{eq:companion}
  A_\phi(t)=
  \begin{pmatrix}
  0&1&0&\cdots&0\\
  \vdots&&\ddots&&\vdots\\
  0&0&0&\cdots&1\\
  t-\theta&-g_1&-g_2&\cdots&-g_{R-1}
  \end{pmatrix},
\end{equation}
and for $a\in A$ right multiplication by $\phi_a$ is given by a matrix
$C_a(t)$ over $F[t]$ with
\begin{equation}\label{eq:Ca}
  \sigma_q(C_a)\,A_\phi=A_\phi\,C_a ,
\end{equation}
where $\sigma_q$ is the $q$-power map on the coefficients in $F$.  The
module over $F\otimes_{\Fq}A$ is torsion-free of rank $r$, hence locally
free: its generic fibre is a vector space over the field obtained from
$k/k_0$ by extension of the coefficient variable, and its rank over
$F\otimes_{\Fq}A_0=F[t]$ is $R$.  Here $F\otimes_{\Fq}A$ is a Dedekind
domain, being the coordinate ring of the curve obtained from the smooth
affine curve $X\smallsetminus\{\infty\}$ by extending scalars to $F$, which
is smooth, and integral because $X$ is geometrically irreducible.  The
module is torsion-free because it is free over $F[t]$ and every nonzero
$a\in F\otimes_{\Fq}A$ divides a nonzero element of $F[t]$, namely the
determinant of multiplication by $a$ on the free $F[t]$-module
$F\otimes_{\Fq}A$ of rank $d_A$, by the Cayley--Hamilton theorem.

\begin{lemma}
\label{lem:fund}
Let $B$ be a finite commutative ring (for instance a finite field, a
truncated algebra $F_c[u]/u^N$, or $B'[\epsilon]$ for such a $B'$), and let
$x\colon A\to B$ be a ring homomorphism with kernel $\fa\ne0$, through which
we regard $B$ as an $\Fq$-algebra.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The pairing $(m,\omega)\mapsto m(\omega)$ identifies
$\cA(\phi)/\fa\cA(\phi)\otimes_FF^{\rm sep}$ with
$\mathrm{Hom}_{\Fq}(\phi[\fa],F^{\rm sep})$, compatibly with $\tau$, with
the $A$-actions and with $G_F$.
\item $\cA(\phi)\otimes_AB$ is free of rank $r$ over $F\otimes_{\Fq}B$.
\item Fix a frame of $\cA(\phi)\otimes_AB$ over $F\otimes B$ and an
$A/\fa$-basis of $\phi[\fa]$.  Take the rows of the matrix
$\cU\in\GL_r(F^{\rm sep}\otimes B)$ to be the evaluations of the motive
frame in the torsion basis, using a perfect $\Fq$-linear multiplication
pairing on $A/\fa$.  This \emph{fundamental matrix} satisfies
$\sigma_q(\cU)=A_x\cU$, where $A_x$ is the matrix of $\tau$ in the frame, and
$\gamma(\cU)=\cU\,\bar\rho_x(\gamma)$ for $\gamma\in G_F$, where
$\bar\rho_x$ is the usual column action $\bar\rho_{\phi,\fa}$ on torsion
transported to $\GL_r(B)$ by $x$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let first $\fa=aA$ be principal.  Right division of
$m\in F^{\rm sep}\{\tau\}$ by $\phi_a$ leaves a remainder of $\tau$-degree
less than $r\deg a$.  If $m$ kills $\phi[a]$, the remainder vanishes on all
$q^{r\deg a}$ distinct torsion points and is zero.  Thus the pairing on
$(\cA(\phi)/a\cA(\phi))\otimes_F F^{\rm sep}$ is injective.  Both sides
have dimension $r\deg a$ over $F^{\rm sep}$, giving (a) for $(a)$.
The compatibilities follow from $(\tau m)(\omega)=m(\omega)^q$,
$(m\cdot b)(\omega)=m(\phi_b\omega)$ and the Galois action on evaluation.
For a general $\fa$ choose $0\ne a\in\fa$.  The motive quotient is the
quotient of $\cA(\phi)/a\cA(\phi)$ by $\fa(\cA(\phi)/a\cA(\phi))$.
On the torsion dual $D_a=\mathrm{Hom}_{\Fq}(\phi[a],F^{\rm sep})$ the
corresponding map is restriction to $\phi[a][\fa]=\phi[\fa]$.
Restriction is surjective by extension of linear maps.  Under the
pairing with $\phi[a]\otimes_{\Fq}F^{\rm sep}$, the annihilator of
$\fa D_a$ is the common kernel of the actions of $b\in\fa$, namely
$\phi[\fa]\otimes_{\Fq}F^{\rm sep}$.  Thus the kernel of restriction is
$\fa D_a$.  Restriction commutes with all three actions, yielding (a).
The algebra $A/\fa$ is a
product of principal Artin algebras and carries a perfect
$\Fq$-linear multiplication pairing, so
$\mathrm{Hom}_{\Fq}(\phi[\fa],\Fq)\cong\mathrm{Hom}_{A/\fa}(\phi[\fa],A/\fa)$
is free of rank $r$ over $A/\fa$.  Hence, by (a),
$\cA(\phi)/\fa\cA(\phi)\otimes_FF^{\rm sep}$ is free of rank $r$ over
$F^{\rm sep}\otimes_{\Fq}A/\fa$.  The ring $R_F=F\otimes_{\Fq}A/\fa$ is a
finite product of local Artinian rings, and $R_F\to R_F\otimes_FF^{\rm sep}$
is faithfully flat, so the finitely generated $R_F$-module
$\cA(\phi)/\fa\cA(\phi)$ is flat, hence projective, of constant rank $r$ on
every factor, hence free of rank $r$ over $F\otimes_{\Fq}A/\fa$.
Tensoring over $A/\fa$ with $B$ gives (b).
For (c), write $S=A/\fa$ and choose $\ell\colon S\to\Fq$ such that
$(a,b)\mapsto\ell(ab)$ is the perfect pairing used above.  Before extending
to $B$, the evaluation row of a frame element $m_i$ has entries $U_{ij}$
characterized by
\[
  m_i(\phi_a\omega_j)=(1\otimes\ell)(aU_{ij})\qquad(a\in S),
\]
where $(\omega_j)_j$ is the torsion basis.  Substituting
$\gamma\omega_j=\sum_k\bar\rho_{\phi,\fa}(\gamma)_{kj}\omega_k$, with
coefficients acting through $\phi$, gives
$\gamma U=U\bar\rho_{\phi,\fa}(\gamma)$ by the perfect pairing.  The
semilinear equation follows from $(\tau m)(\omega)=m(\omega)^q$ and
$\ell(S)\subseteq\Fq$.  Both equations extend to $B$ and to the chosen
$F\otimes B$-frame.  The action on the dual basis itself is
contragredient.
\end{proof}

For a power $s$ of $q$ the
numerical $s$-Frobenius $\sigma=\sigma_q^{\log_q s}$ satisfies
$\sigma(\cU)=\cB^o_x\,\cU$, where $\cB^o_x$ is the corresponding product of
coefficient-Frobenius twists of $A_x$.

\subsection{Packets and the packet theorem}

Let $\mathfrak D$ be coefficient data and $z\in Z(B)$ an evaluation.
Here take $F\supseteq kF_c$.  The coefficient maps give $\Fq$-algebra
homomorphisms $x_i=t_i(z)\colon A\to B$.  In the jet case differentiate in
the fixed separating coefficient parameter before evaluation and use
$a\mapsto x_1(a)+\epsilon\,\partial x_1(a)$ with values in $B[\epsilon]$.
In the reduced jet case this parameter is $T$ at the unramified primes
used below.  In the thick case it is chosen as in
Section~\ref{subsec:thickfam}.  Fix the frames, torsion bases and
multiplication pairings of Lemma~\ref{lem:fund}(c).  Form the fundamental
matrices and their equations in the tensor products over $\Fq$ and
iterate the numerical $q$-Frobenius equation to the $s$-Frobenius
equation there.  Now project to the tensor products over $F_c$.  Both
$G_F$ and the numerical $s$-Frobenius fix $F_c$, so their equations descend
to these projected matrices, denoted again by $\cU_i$.

\begin{definition}
\label{def:packet}
The \emph{packet} of $\phi$ at $z$ for these choices is the line
\begin{equation}\label{eq:packet}
  P=\bigl[\beta(\cU_1,\cU_2)x\bigr]\subseteq(F^{\rm sep}\otimes_{F_c}B)^M,
\end{equation}
in the two-map case; in the one-map case $P=[\beta(\cU_1)x]$, and in the jet
case $P=[\beta(\cU_1^{(1)})x]$, where
$\cU_1^{(1)}\in\GL_r(F^{\rm sep}\otimes_{F_c}B[\epsilon])$ is the fundamental
matrix of Lemma~\ref{lem:fund} for the jet coefficient map
$a\mapsto x_1(a)+\epsilon\,\partial x_1(a)$ and $\beta$ is a representation
of $J^1\PGL_r$, whose $B$-points are $\PGL_r(B[\epsilon])$.
It is a free rank-one direct
summand over $F^{\rm sep}\otimes_{F_c}B$.  It is \emph{invariant over $F$} if it
is stable under $G_F$.
\end{definition}

By the right action on the evaluation matrices in
Lemma~\ref{lem:fund}(c), $P$ is invariant over $F$ if and only if the image
of $G_F$ under $\beta\circ(\bar\rho_{x_1},\bar\rho_{x_2})$ stabilizes the
line through $x$ at $z$, with the corresponding single or first-jet action
in those cases.  By Galois descent the packet is then a rank-one submodule
defined over $F\otimes_{F_c}B$.  In all cases
\begin{equation}\label{eq:packetfrob}
  \sigma P=\cB P,
\end{equation}
where $\cB$ is the action of the numerical $s$-Frobenius on the chosen
frames in the representation $\beta$.  Here $\sigma P$ is the span of
the Frobenius transform of a generator.  A scalar denominator may be
cleared in $\cB$ when it evaluates to a unit, preserving
\eqref{eq:packetfrob} on lines.

\begin{theorem}[Theorem~\ref{thm:C}]
\label{thm:packets}
Let $A$ be as in Section~\ref{sec:intro}, $r\ge3$ and $D_0\ge1$, and fix
coefficient data $\mathfrak D$.  There is no sequence $(\phi_n,z_n)$, where
$\phi_n$ is a normalized Drinfeld $A$-module of rank $r$ over $\kbar$ with
characteristic map the inclusion, $\End_{\kbar}(\phi_n)=A$,
$[F_{\phi_n}:k]\le D_0$, where $F_{\phi_n}=k'(g_1,\dots,g_{R-1})$ with
$k'=kF_c$ for the constant field $F_c$ of $\mathfrak D$
(Section~\ref{subsec:normal}), and
\begin{equation}\label{eq:Hinfty}
  H(\phi_n)\longrightarrow\infty ,
\end{equation}
and $(z_n)$ is a sequence of reduced evaluations or of thick evaluations of
$Z$, together with choices as in Lemma~\ref{lem:fund}(c) for each
evaluation, such that the resulting packet of $\phi_n$ at $z_n$ is
invariant over $F_{\phi_n}$ for every $n$.
\end{theorem}

The theorem concerns heights tending to infinity.  It does not assert that
an individual Drinfeld module has large Galois image; that is
Fact~\ref{fact:PR}, which is used at the end of the argument for the
finitely many modules of bounded height.  The proof occupies
Sections~\ref{sec:frames}--\ref{sec:proofC}.  Throughout these sections we
argue by contradiction and fix a sequence as in the theorem; we write
$F=F_{\phi_n}$, $H=H(\phi_n)$, and let constants $C,C',\dots$ depend only on
$A$, $r$, $D_0$ and $\mathfrak D$ unless other dependence is indicated.

\section{Frames and degree bounds}
\label{sec:frames}

\subsection{The polynomial ring}
For $A=A_0$ the first $R$ rows give the standard frame, and its fundamental
matrix satisfies the $q$-Frobenius equation with matrix \eqref{eq:companion}.
The entries of $A_\phi$ and of $A_\phi^{-1}$ have heights $O(H+1)$ and Gauss
valuations at least $-C(m+e)$, and the same holds, with another constant,
for the $s$-Frobenius matrix, a fixed product of coefficient-Frobenius
twists of $A_\phi$.

\subsection{\texorpdfstring{General $A$}{General A}}
We do not treat the restriction $\phi|_{A_0}$ as a module of rank $R$
without endomorphisms; the matrices $C_a$ of \eqref{eq:Ca} are kept.

\begin{lemma}
\label{lem:phia}
For a fixed $a\in A$ the coefficients of $\phi_a$ satisfy, at every place,
\begin{equation}\label{eq:phia}
  v\bigl((\phi_a)_i\bigr)\ge-(q^i-1)\varrho-C_ae .
\end{equation}
Consequently, for a fixed $A_0$-basis of $A$, the matrices $C_a$ have
bounded $t$-degrees and coefficient heights $O(H+1)$.
\end{lemma}

\begin{proof}
Work over the completion of an algebraic closure, and for an additive
polynomial $g=\sum g_i\tau^i$ and a real number $c$ put
$V_c(g)=\min_i(v(g_i)+q^ic)$, the Gauss infimum on the zero-centred disc
of elements of valuation at least $c$.  For nonzero additive $g'$,
$V_c(g\circ g')=V_{V_c(g')}(g)$ by the Gauss composition identity in
Proposition~\ref{prop:composite}.  The composition is zero if either
additive polynomial is zero.  The coefficient bound is immediate for
$a=0$.  For $a\ne0$ choose $z$ of valuation $\varrho$ and
put $\phi'=z^{-1}\phi z$.  The nonlinear coefficients of $\phi'_T$ are
integral, and one of them, of some index $j\ge1$, is a unit (if
$\varrho=0$, the top one).  Let $b=V_0(\phi'_a)$ and suppose $b<0$.  Since
$V_0(\phi'_T)\ge-e$,
\[
  V_b(\phi'_T)=V_0(\phi'_T\circ\phi'_a)=V_0(\phi'_a\circ\phi'_T)
  =V_{V_0(\phi'_T)}(\phi'_a)\ge b-q^{\deg_\tau\phi_a}e,
\]
while $V_b(\phi'_T)\le q^jb$ by the unit coefficient.  Hence
$(q^j-1)b\ge-q^{\deg_\tau\phi_a}e$, so the coefficients of $\phi'_a$ have
valuation at least $-C_ae$, and \eqref{eq:phia} follows on undoing the
scaling.  The second assertion follows by right division by $\phi_T$ and
the product formula, since $\wsum_w\varrho_w\le H/(q-1)$ and
$\wsum_we_w=O(1)$.
\end{proof}

\subsection{Frames without a bad local denominator}
\label{subsec:frames}

Fix an $A_0$-basis $a_1,\dots,a_{d_A}$ of $A$ and its trace-dual basis
$a_i^\dagger$ of $k/k_0$.  At the generic coefficient point $x$ over
$t=T(x)$ the separability idempotent is
\begin{equation}\label{eq:idempotent}
  \pi_x=\sum_ia_i^\dagger(x)\,C_{a_i}(t).
\end{equation}
It has rank $r$, satisfies $C_a\pi_x=a(x)\pi_x$, and $\nuG(\pi_x)\ge-C(m+e)$:
the trace-dual identity gives the separability idempotent of
$k\otimes_{k_0}k$, and the functions $a_i^\dagger$ are constant-field rational
functions, of Gauss valuation zero when nonzero.

\begin{lemma}
\label{lem:frames}
After enlarging $F_c$ by a fixed finite extension there is a finite list
of frames with the following property.  At each place and for each module,
one of them is a frame at the evaluated coefficient points, is given by a
constant $r\times R$ matrix $S$ for which $S\pi_x$ has a right inverse of
Gauss valuation at least $-C(m+e)$, and has Frobenius matrices
$B_{\phi,q}$, $B_{\phi,s}$ such that
\begin{equation}\label{eq:framebounds}
  \deg_{\rm coeff}B^{\pm1}\le C,\qquad
  h(\text{coefficients of }B^{\pm1})\le C(H+1),\qquad
  \nuG(B^{\pm1})\ge-C(m+e)
\end{equation}
for $B=B_{\phi,q},B_{\phi,s}$.  The constants do not depend on the place,
the module or the length of the evaluation.
\end{lemma}

\begin{proof}
Throughout the proof $w$ is a fixed place of the numerical field $F$ of the
module, and $L_c$ is a constant-field splitting field of $k/k_0$ on the
coefficient side, whose constant field we include in $F_c$.  We write
$\nuG$ for the Gauss valuation at $w$ on the fraction field $\cK$ of
$F_w\otimes_{F_c}L_c$ (the minimum of the valuations of the coefficients in
an $F_c$-basis of $L_c$); it is a valuation because $L_c$ is geometrically
integral over $F_c$.  Let $\kappa_{\rm G}$ be its residue field, which
contains $F_c$.  Matrices act on row vectors.  The entries of the matrices
$C_{a_i}(t)$ have $\nuG\ge-C(m+e)$ by Lemma~\ref{lem:phia}, and the
$a_i(x)$ and $a_i^\dagger(x)$ have Gauss valuation $0$ (when nonzero),
being constant-field functions; so $\nuG(\pi_x)\ge-C(m+e)$, and the
$(d_AR)\times R$ matrix $\mathrm{Rel}(x)$ whose rows are the rows of the
matrices \eqref{eq:relrows} below has $\nuG(\mathrm{Rel}(x))\ge-C(m+e)$.
The letter $S$ denotes an $r\times R$ matrix and $\Lambda$ an
$(R-r)\times d_AR$ matrix, either with entries in $F_c$ (embedded in the
numerical field) or with indeterminate entries.

\emph{Claim 1: a maximal minor of $S\pi_x$.}  Since $\pi_x$ is an
idempotent of rank $r$, its characteristic polynomial is
$X^{R-r}(X-1)^r$; the coefficient of $X^{R-r}$ is, up to sign, the sum of
the principal $r\times r$ minors of $\pi_x$, which is therefore $1$.  Hence
there is an $r$-subset $I\subseteq\{1,\dots,R\}$ with
$\nuG(\det(\pi_x)_{I,I})\le0$.  By the Cauchy--Binet formula,
\begin{equation}\label{eq:PhiI}
  \Phi_I(S):=\det\bigl((S\pi_x)_{\cdot,I}\bigr)
  =\sum_{|I'|=r}\det(S_{\cdot,I'})\,\det\bigl((\pi_x)_{I',I}\bigr).
\end{equation}
As a polynomial in the entries of $S$, the minors $\det(S_{\cdot,I'})$
have disjoint sets of monomials with coefficients $\pm1$, so the minimum
Gauss valuation of the coefficients of $\Phi_I$ is
$\mu_I=\min_{I'}\nuG(\det(\pi_x)_{I',I})$, and
$-rC(m+e)\le\mu_I\le0$.  Let $\bar\Phi_I\in\kappa_{\rm G}[S]$ be the
reduction of $c\,\Phi_I$, where $c\in\cK$ has $\nuG(c)=-\mu_I$; it is a
nonzero polynomial of degree $r$.  If $S$ has entries in $F_c$ and
$\bar\Phi_I(S)\ne0$, then $\nuG(\Phi_I(S))=\mu_I\le0$.  For such $S$ let
$\varsigma$ be the $R\times r$ matrix whose rows indexed by $I$ form
$\operatorname{adj}((S\pi_x)_{\cdot,I})/\Phi_I(S)$ and whose other rows
are zero.  Then $(S\pi_x)\varsigma=I_r$ and
$\nuG(\varsigma)\ge-(r-1)C(m+e)-\mu_I\ge-(r-1)C(m+e)$.  Replacing
$\varsigma$ by $\pi_x\varsigma$, which is again a right inverse because
$\pi_x^2=\pi_x$, we may assume $\varsigma=\pi_x\varsigma$ and
$\nuG(\varsigma)\ge-rC(m+e)$.  This is the right inverse of the statement.
The same index set $I$ and the same $S$ serve at every conjugate point
$x_j$ of $x$ over $t$, because the conjugations of $L_c$ over $F_c(t)$ fix
$F_w$ and the constants and preserve $\nuG$.  The only property of $S$
used in Claim~2 is the existence of such a $\varsigma$; it holds in
particular for $S=E_I$, the matrix with the rows $e_i$, $i\in I$, since
$\Phi_I(E_I)=\det(\pi_x)_{I,I}$ has valuation at most $0$.

\emph{Claim 2: a stacked determinant.}  At a coefficient point the
quotient of the row space by the span of the relation rows
\begin{equation}\label{eq:relrows}
  C_{a_i}(t)-a_i(x)I\qquad(1\le i\le d_A)
\end{equation}
is $\cA(\phi)\otimes_A B$, of rank $r$ (Lemma~\ref{lem:fund}(b)): the
$a_i$ form an $A_0$-basis of $A$, and $T$ acts on $F[t]^R$ through $t$.
Put
\begin{equation}\label{eq:DSL}
  D_{S,\Lambda}(x)=\det\begin{pmatrix}S\\ \Lambda\,\mathrm{Rel}(x)
  \end{pmatrix},
\end{equation}
a polynomial of degree $R$ in the entries of $(S,\Lambda)$ whose
coefficients are regular functions of the coefficient point.  We show:
if $S$ admits a right inverse $\varsigma=\pi_x\varsigma$ of $S\pi_x$ with
$\nuG(\varsigma)\ge-rC(m+e)$, then for some matrix $\Lambda_0$ with entries
$0$ and $1$ that selects $R-r$ rows of $\mathrm{Rel}(x)$,
\begin{equation}\label{eq:DSbound}
  -RC(m+e)\le\nuG\bigl(D_{S,\Lambda_0}(x)\bigr)\le C'(m+e).
\end{equation}
The lower bound holds for every constant $\Lambda$, by the bound on the
entries.  For the upper bound, the trace-dual identity
$\sum_ia_i^\dagger(x)a_i(x)=1$ and \eqref{eq:idempotent} give
\begin{equation}\label{eq:Ipirel}
  I-\pi_x=-\sum_ia_i^\dagger(x)\bigl(C_{a_i}(t)-a_i(x)I\bigr),
\end{equation}
so every row of $I-\pi_x$ is a combination of rows of $\mathrm{Rel}(x)$
with coefficients of Gauss valuation $0$.  For a row vector $v$, the
vector $v\pi_x$ lies in the row space of $\pi_x$, which has dimension $r$
and is spanned by the rows of $S\pi_x$; writing $v\pi_x=c\,S\pi_x$ and
multiplying by $\varsigma$ gives $c=v\pi_x\varsigma$.  Hence
$(v-v\pi_x\varsigma S)\pi_x=0$, so
$v-v\pi_x\varsigma S=(v-v\pi_x\varsigma S)(I-\pi_x)$, and
\[
  I_R=\pi_x\varsigma S+(I_R-\pi_x\varsigma S)(I-\pi_x).
\]
Apply this to the standard basis rows: $e_j=c_jS+y_j(I-\pi_x)$ with
$c_j=e_j\pi_x\varsigma$ and $y_j=e_j-c_jS$, all of Gauss valuation at least
$-C''(m+e)$.  The row space of $S$ has dimension $r$, the row space $Q$ of
$I-\pi_x$ has dimension $R-r$, and a wedge of more than $r$ vectors from
the first or more than $R-r$ vectors from $Q$ is zero.  Expanding
$1=e_1\wedge\dots\wedge e_R$ multilinearly, and then the wedge of the
$y_j(I-\pi_x)$ by the Cauchy--Binet formula, we obtain
\[
  1=\sum_{|J|=r}\ \sum_{|K|=R-r}\pm\det(c_J)\,\det\bigl(y_{J^c,K}\bigr)\,
  \det\begin{pmatrix}S\\ (I-\pi_x)_K\end{pmatrix},
\]
where $c_J$ is the matrix with rows $c_j$, $j\in J$, and $y_{J^c,K}$ the
matrix of the coordinates in $K$ of the $y_j$, $j\notin J$.  The
coefficients have Gauss valuation at least $-RC''(m+e)$, so some $K$ has
$\nuG(\det[S;(I-\pi_x)_K])\le RC''(m+e)$.  Expanding each row of
$(I-\pi_x)_K$ by \eqref{eq:Ipirel} in the rows of $\mathrm{Rel}(x)$ writes
this determinant as a sum of terms $\pm\prod a_i^\dagger(x)\,
D_{S,\Lambda}(x)$ with $0/1$ selections $\Lambda$, so one selection
$\Lambda_0$ satisfies \eqref{eq:DSbound} with $C'=RC''$.

\emph{Claim 3: the frame property at the evaluated points.}  Let
$x_n\colon A\to B_n$ be an evaluated coefficient point and let $N_n$ be the
submodule of $(F\otimes_{\Fq}B_n)^R$ spanned by the rows of
$\mathrm{Rel}(x_n)$, so that $\cA(\phi)\otimes_AB_n$ is the quotient by
$N_n$, free of rank $r$.  If $D_{S,\Lambda}(x_n)$ is a unit of
$F\otimes_{\Fq}B_n$, the stacked matrix is invertible, so the classes of
the rows of $S$ generate the quotient; $r$ generators of a free module of
rank $r$ over a commutative ring form a basis, so $S$ is a frame at $x_n$.

\emph{Thick evaluations.}  Here $x_n$ is the reduction modulo $u^{N_n}$ of a
fixed map $\hat x\colon A\to F_c[[u]]$, with reduction
$\bar x\colon A\to F_{c,0}$ modulo $u$, where $F_{c,0}\subseteq F_c$ is the
residue field of the centre.  An element of $(F\otimes F_c)[u]/u^{N_n}$ is a
unit if and only if its constant term is a unit of $F\otimes_{\Fq}F_c$, and
since $F\supseteq F_c$, this ring is the product of the fields
$F\otimes_{F_c,\sigma}F_c\cong F$ over the $\Fq$-embeddings $\sigma$ of
$F_c$ into $F$; the image of $D_{S,\Lambda}(\bar x)$ in the factor of
$\sigma$ is $D_{S,\Lambda}(\sigma\circ\bar x)$.  The points
$\sigma\circ\bar x$ are the at most $[F_{c,0}:\Fq]$ Frobenius conjugates of
$\bar x$.  At each of them the relation rows span a subspace of dimension
$R-r$ (Lemma~\ref{lem:fund}(b) with $B$ the residue field), so some choice
of $r$ standard rows for $S$ and of $R-r$ relation rows for $\Lambda$ gives
a nonzero determinant; thus each $D_{S,\Lambda}(\sigma\circ\bar x)$ is a
nonzero polynomial of degree $R$ in the entries of $(S,\Lambda)$, with
coefficients in $F$.  The frame property at all thick evaluations is the
nonvanishing of these at most $[F_{c,0}:\Fq]$ polynomials, for each of the
at most two coefficient maps.

\emph{Reduced evaluations.}  Let $\lambda_n=\ker x_n$.  First,
$\deg\lambda_n\to\infty$: the closed points of $X^\circ$ of degree at most
$N$ are the zeros of a nonzero $f_N\in A$, its pullback $t_1^*f_N$ is a
nonzero regular function on $Z$ because the nonconstant map $t_1$ from the
irreducible $Z$ to the curve $X^\circ$ is dominant, and by
Definition~\ref{def:evaluations}(1) it is nonzero at $z_n$ for large $n$.
Now let $(S,\Lambda)$ be constant with $D_{S,\Lambda}\ne0$ as an element of
$F\otimes_{\Fq}A$, the coordinate ring of the integral curve
$X^\circ_F=X^\circ\times_{\Fq}F$.  The ring $F\otimes_{\Fq}B_n$ is a finite
product of fields, and the image of $D_{S,\Lambda}(x_n)$ in each factor is
the value of $D_{S,\Lambda}$ at a geometric point $y\in X^\circ(\Fbar)$ of
$X^\circ_F$ lying over $\lambda_n$.  If it vanishes at $y$, it vanishes at
every conjugate of $y$ under $\Gal(\overline F/F)$, which acts on $\Fbar$
through the Galois group over the constant field of $F$; that constant
field has degree at most $[F:k]\le D_0$ over $\Fq$, so $D_{S,\Lambda}$ has
at least $\deg\lambda_n/D_0$ zeros on $X^\circ_F$.  But $D_{S,\Lambda}$ is a
polynomial of degree at most $C$ in $t$ and the $a_i$ (Lemma~\ref{lem:phia}
bounds the $t$-degrees of the $C_{a_i}$), so its pole divisor, supported
over $\infty$, has degree at most $C'''$, which bounds its number of zeros.
Hence, once $\deg\lambda_n>C'''D_0$, every constant $(S,\Lambda)$ with
$D_{S,\Lambda}\ne0$ is a frame at $x_n$, with the bound $C'''D_0$
independent of the module, the place and $(S,\Lambda)$.  We discard the
finitely many earlier terms of the sequence, which does not affect
Theorem~\ref{thm:packets}.

\emph{Claim 4: one grid for all conditions.}  At the given place and for
the given module, consider the following polynomial conditions on the
entries of $(S,\Lambda)$, for each of the at most two coefficient maps:
$\bar\Phi_I(S)\ne0$ (degree $r$, over $\kappa_{\rm G}$); $\bar
D(S,\Lambda)\ne0$, where $\bar D$ is the reduction of $c'D_{S,\Lambda}(x)$
with $\nuG(c')$ equal to minus the minimum $\mu_D$ of the Gauss valuations
of the coefficients of $D_{S,\Lambda}(x)$ (degree $R$, over
$\kappa_{\rm G}$); and, for thick evaluations, the nonvanishing of the
polynomials of Claim~3 (degree $R$ each, over $F$).  By Claim~2 applied to
$S=E_I$, the value $D_{E_I,\Lambda_0}(x)$ at a point with entries $0$ and
$1$ has valuation at most $C'(m+e)$, and such a value has valuation at
least $\mu_D$; so $-RC(m+e)\le\mu_D\le C'(m+e)$, and $\bar D\ne0$.  If
$\bar D(S,\Lambda)\ne0$ for constant $(S,\Lambda)$, then
$\nuG(D_{S,\Lambda}(x))=\mu_D$, so $|\nuG(D_{S,\Lambda}(x))|\le C(m+e)$
and $D_{S,\Lambda}\ne0$.  The total degree $N_{\rm tot}$ of all these
conditions is at most $2(r+R+R[F_{c,0}:\Fq])$, independently of the place,
the module and the length.  A nonzero polynomial of degree at most $d$ in
$m$ variables over a field containing a finite set $G$ vanishes at no more
than $d\,|G|^{m-1}$ points of $G^m$ (induction on $m$, interpolating in one
variable at a time).  So if $\#F_c>N_{\rm tot}$, some $(S,\Lambda)$ with
entries in $F_c$ satisfies all the conditions.  We enlarge $F_c$ once so
that $\#F_c>N_{\rm tot}$, and take as the finite list all the pairs
$(S,\Lambda)$ with entries in $F_c$ for which $D_{S,\Lambda}\ne0$.

\emph{The Frobenius matrices.}  Let $(S,\Lambda)$ be the pair chosen at the
place, $N_S=[S;\Lambda\,\mathrm{Rel}(x)]$ and $D=\det N_S$.  The rows of
$\Lambda\,\mathrm{Rel}(x)$ lie in the relation module, which $\tau$
preserves since $\tau$ commutes with the action of $A$.  Write
$(\sigma_qS)A_\phi=[B_{\phi,q},B']\,N_S$ with $B_{\phi,q}$ of size
$r\times r$; then $B_{\phi,q}$ is the matrix of $\tau$ in the frame, and
$[B_{\phi,q},B']=(\sigma_qS)A_\phi\operatorname{adj}(N_S)/D$.  Since
$\nuG(A_\phi)\ge-\max(m,e)$, $\nuG(\operatorname{adj}N_S)\ge-(R-1)C(m+e)$
and $\nuG(1/D)=-\nuG(D)\ge-C(m+e)$, we get $\nuG(B_{\phi,q})\ge-C(m+e)$.
For the inverse, \eqref{eq:Ca} gives
$C_aA_\phi^{-1}=A_\phi^{-1}\sigma_q(C_a)$, so right multiplication by
$A_\phi^{-1}$ carries the relation rows at $x$ to the rows of
$\sigma_q(\mathrm{Rel}(x))$, and $S A_\phi^{-1}\equiv
B_{\phi,q}^{-1}\,\sigma_q(S)$ modulo the span of the latter; so
$B_{\phi,q}^{-1}$ is obtained by reducing $SA_\phi^{-1}$ against the twisted
stack $\sigma_q(N_S)$, whose determinant $\sigma_q(D)$ has
$|\nuG(\sigma_q(D))|=q|\nuG(D)|\le qC(m+e)$.  As
$A_\phi^{-1}=\operatorname{adj}(A_\phi)/(\pm(t-\theta))$ and
$\nuG((t-\theta)^{-1})=e\ge0$, this gives $\nuG(B_{\phi,q}^{-1})\ge-C(m+e)$.
The entries of $B_{\phi,q}^{\pm1}$ are rational functions of bounded degree
in $t$ and the $a_i(x)$, with denominators $D$, and $(t-\theta)\,\sigma_q(D)$
for the inverse; their
coefficients are polynomials of bounded degree in $\theta$, the $g_j$ and
the coefficients of the $C_{a_i}$, so by Lemma~\ref{lem:phia} their
projective height is at most $C(H+1)$.  The $s$-Frobenius matrix
$B_{\phi,s}=\sigma_q^{f'-1}(B_{\phi,q})\cdots\sigma_q(B_{\phi,q})B_{\phi,q}$,
$s=q^{f'}$, satisfies the same bounds with $C$ multiplied by
$1+q+\dots+q^{f'-1}$; this proves \eqref{eq:framebounds}.  For jets one
differentiates in a fixed separating coefficient parameter; this derivation
does not lower the Gauss valuation of a polynomial in the coefficient
variables, so the bounds change by a fixed factor.  Finally, a pair
$(S,\Lambda)$ selected for a system serves also for a numerical conjugate
of the system at the same place, since conjugation is isometric, fixes the
constants and carries each of the conditions above to the corresponding
condition for the conjugate.
\end{proof}

When the frame is used along a sequence of selected places, the pair
$(S,\Lambda)$ chosen at $w_n$ ranges over the finite list, and we pass to
an ultrafilter-large set on which it is constant; the selection of
Section~\ref{subsec:selection} is made for all frames of the list at once.

Over a constant-field splitting field of $k/k_0$ on the coefficient side,
let $x_1,\dots,x_{d_A}$ be the points over generic $t$.  The \emph{splitting
matrix}
\begin{equation}\label{eq:splitting}
  P_\phi=\begin{pmatrix}S\pi_{x_1}\\ \vdots\\ S\pi_{x_{d_A}}\end{pmatrix}
\end{equation}
is invertible: if $\varsigma_i$ is a right inverse of $S\pi_{x_i}$ with
$\varsigma_i=\pi_{x_i}\varsigma_i$, then
$P_\phi(\varsigma_1,\dots,\varsigma_{d_A})=I$ because the $\pi_{x_i}$ are
orthogonal idempotents.  Hence $P_\phi$ and
$P_\phi^{-1}$ have Gauss valuations at least $-C(m+e)$.  All conjugates
under $k/k_0$ of a coefficient rational function have the same Gauss
valuation, since these conjugations are isometric embeddings of
constant-field function fields.

\subsection{Bounds in the observed representation}
Applying the fixed representation of Definition~\ref{def:data} to the
matrices of Lemma~\ref{lem:frames} and clearing scalar denominators gives a polynomial matrix $\cB$
over a fixed coordinate ring of $Z$ with
\begin{equation}\label{eq:Bbounds}
  \deg\cB\le C,\qquad h(\cB)\le C(H+1),\qquad
  \nuG(\cB),\ \nuG(\cB^{-1})\ge-C(m+e),
\end{equation}
and the scalar denominator used has the same two-sided Gauss bound.  The
degree on the coordinate ring of $Z$ is the filtration by a fixed finite set
of affine generators; its piece of degree at most $l$ has dimension at most
a fixed polynomial in $1+l$.  The matrix before scalar clearing is denoted
$\cB^o$.

\section{Volumes and detectors}
\label{sec:volume}

Let $b=\dim_{F_c}B_n$.  Since the packet $P$ is invariant over $F$, it
descends to $F\otimes_{F_c}B_n$, and its numerical realization is an
$F$-subspace of dimension $b$ of $F^{Mb}$.  Its Pl\"ucker height is denoted
$h_{\rm vol}(P)$.  For a thick packet and $l\le N_n$, the \emph{prefix} of
length $l$ is the packet modulo $u^l$.

\begin{lemma}[Volume plateau]
\label{lem:plateau}
For the packets of Theorem~\ref{thm:packets}, and for every prefix of a
thick packet,
\begin{equation}\label{eq:plateau}
  h_{\rm vol}(P)\le Cb(H+1).
\end{equation}
\end{lemma}

\begin{proof}
In numerical coordinates $\cB$ acts on $F^{Mb}$ by a matrix whose entries
are $F_c$-linear combinations of the boundedly many coefficients of $\cB$,
since the multiplication table of $B_n$ and the coordinates of $z_n$ are
constants; by \eqref{eq:Bbounds} this matrix has projective height at most
$C(H+1)$, independently of $b$.  The packet is a $B_n$-submodule, so
clearing an invertible scalar denominator does not change its numerical
subspace.  The Frobenius $\sigma$ multiplies Pl\"ucker heights by $s$, and
applying a matrix of height $h$ to a $b$-dimensional subspace raises its
Pl\"ucker height by at most $bh$ (compare local valuations of the $b$-th
exterior power).  Hence \eqref{eq:packetfrob} gives
$s\,h_{\rm vol}(P)\le h_{\rm vol}(P)+Cb(H+1)$.  The argument commutes with
passing to a prefix.
\end{proof}

\begin{lemma}[Almost full rank short vectors]
\label{lem:siegel}
Let $F$ be a finite extension of $k_0$ and $W\subseteq F^n$ a subspace of
dimension $b$ with $h_{\rm vol}(W)\le bH_1$.  For every $0<\varepsilon<1$
there are vectors in $W\otimes_FF^{1/P_0}$, for some power $P_0$ of $p$,
spanning a subspace of dimension at least $(1-\varepsilon)b$, each of
projective height at most
\begin{equation}\label{eq:siegel}
  3\varepsilon^{-1}(H_1+1).
\end{equation}
\end{lemma}

\begin{proof}
Let $d_F=[F:k_0]$, let $f$ be the degree over $\Fq$ of the constant field of
$F$ and $g$ the genus of $F$, and let $\cE\subseteq\cO^n$ be the saturated
subbundle with generic fibre $W$ on the curve of $F$; it has rank $b$ and
degree $-d_Fh_{\rm vol}(W)$, degrees being taken over $\Fq$.  Pulling back by
the $P_0$-th power Frobenius gives a subbundle $\cE^{(P_0)}\subseteq\cO^n$ of
rank $b$ and degree $-P_0d_Fh_{\rm vol}(W)$, with generic fibre spanned by
the $P_0$-th powers of the vectors of $W$.  Let $\cD$ be an effective divisor
of degree $L'$ with $L\le L'\le L+\delta$, where $L=\lceil 2P_0d_F(H_1+1)/
\varepsilon\rceil$ and $\delta$ is the degree of a fixed place.  By
Riemann--Roch, $\dim_{\Fq}H^0(\cE^{(P_0)}(\cD))\ge bL'+fb(1-g)-P_0d_FbH_1$.
If the global sections spanned a subspace of rank $a$, then after choosing
$a$ coordinates injective on that span the sections would inject into
$H^0(\cO(\cD))^a$, of dimension at most $a(L'+f)$.  Hence
\[
  \frac ab\ge1-\frac{fg+P_0d_FH_1}{L'+f}\ge1-\frac\varepsilon2-
  \frac{fg}{L},
\]
which exceeds $1-\varepsilon$ once $P_0$ is large.  A section has
coordinates in $H^0(\cO(\cD))$, hence projective height at most
$L'/d_F$.  Taking $P_0$-th roots of an independent set of sections gives
vectors in $W\otimes F^{1/P_0}$ of height at most $L'/(P_0d_F)$, which is at
most $3(H_1+1)/\varepsilon$ for $P_0$ large.  The genus has disappeared in
the limit, and the places of $F^{1/P_0}$ correspond bijectively to those of
$F$.
\end{proof}

\subsection{Evaluation detectors}
\label{subsec:detectors}

A \emph{row} of degree at most $l$ is a linear form on $V$, or a bilinear
form on $V\times V$, whose coefficients are polynomials of degree at most
$l$ on $Z$ with numerical coefficients; the two vectors of a bilinear row
may belong to the same packet.  Rows of degree at most $l$ form a space of
dimension $L_l\le C(1+l)^C$.  We test a row on numerical vectors of $P$, or
of $P\times P'$.  For thick packets the inputs may be taken at length
$\alpha N_n$ and the outputs read at length $\alpha'N_n$, for fixed
$0<\alpha'\le\alpha\le1$ (integer parts understood).

The loss from shortening and from short vectors is controlled by two rank
observations.  Let $E_1$ be a field over which the packets $P$ (and $P'$)
are defined, so that $P=(E_1\otimes_{F_c}B)p$ for a generator $p$ with
coordinates in $E_1\otimes_{F_c}B$ (and similarly for $P'$), and let $D_1$
be a bound for the degree over $F_c$ of the constant field of $E_1$; for
the packets of Theorem~\ref{thm:packets} we may take $E_1=F$ and $D_1=D_0$.
In the thick case let $N_1=\lfloor\alpha N_n\rfloor$ and
$N_2=\lfloor\alpha'N_n\rfloor$ be the input and output lengths, and let
$\lambda_{N_2}$ be the functional ``coefficient of $u^{N_2-1}$''; in the
reduced case put $b=[B:F_c]$ and let $\lambda$ be the functional on
$E'\otimes_{F_c}B\cong(E')^b$, for a field $E'$ containing $E_1$ and a
copy of $B$, given by the sum of the coordinates.

\begin{lemma}[Rank observations]
\label{lem:rank}
\textup{(a)} In the thick case, let $f$ be a linear row with
$f(p)\not\equiv0\bmod u^{\lceil N_2/2\rceil}$.  Then the $E_1$-linear map
$y\mapsto f(y)\bmod u^{N_2}$ on the prefix of length $N_1$ of $P$ has rank
at least $N_2/2$.  If $f$ is bilinear with
$f(p,p')\not\equiv0\bmod u^{\lceil N_2/2\rceil}$, the scalar bilinear form
$(y,y')\mapsto\lambda_{N_2}(f(y,y'))$ on the prefixes of length $N_1$ has
rank at least $N_2/2$.

\textup{(b)} In the reduced case, let $f$ be a row of degree at most $l$
with coefficients in a finite Galois extension $E'$ of $E_1^{1/P_0}$, for
some power $P_0$ of the characteristic, containing a copy of $B$.  If
$f(p)\ne0$, the $E'$-linear map $y\mapsto f(y)$ on
$P\otimes_{E_1}E'$ has rank at least $b/(D_1L_l)$; if $f$ is bilinear and
$f(p,p')\ne0$, the scalar form $(y,y')\mapsto\lambda(f(y,y'))$ has rank at
least $b/(D_1L_l)$.
\end{lemma}

\begin{proof}
Rows are linear over the coefficient algebra, since their coefficients are
functions on $Z$ evaluated at $z_n$: $f(hy)=hf(y)$ and
$f(hy,h'y')=hh'f(y,y')$.

The field $E_1^{1/P_0}$ has the same constant field as $E_1$, and $p$ is
defined over it; so we may and do replace $E_1$ by $E_1^{1/P_0}$.  In (a)
the coefficients of $f$ may lie in any extension $\Omega$ of $E_1$, and the
maps are then $\Omega$-linear; we write the proof for $\Omega=E_1$.

(a) Here $E_1\otimes_{F_c}B=E_1[u]/u^{N_n}$.  Write
$f(p)\equiv u^j\epsilon\bmod u^{N_2}$ with $j<\lceil N_2/2\rceil$ and
$\epsilon$ a unit of $E_1[u]/u^{N_2}$.  The prefix of length $N_1$ is
$\{hp:h\in E_1[u]/u^{N_1}\}$, and, as $N_2\le N_1$,
$hp\mapsto hu^j\epsilon\bmod u^{N_2}$ is well defined with image
$u^jE_1[u]/u^{N_2}$, of dimension $N_2-j\ge N_2/2$.  In the bilinear
case write $f(p,p')\equiv u^j\epsilon\bmod u^{N_2}$ in the same way and put
$m=N_2-j\le N_1$.  The form is
$(hp,h'p')\mapsto\lambda_{N_2}(hh'u^j\epsilon)$, the coefficient of
$u^{m-1}$ in $hh'\epsilon$; it depends only on $h,h'$ modulo $u^m$, and on
$(E_1[u]/u^m)^2$, after replacing $h$ by $h\epsilon^{-1}$, its Gram matrix
in the bases $1,u,\dots,u^{m-1}$ has entries $1$ on the antidiagonal and
$0$ above it, so it is invertible.  Hence the form has rank $m\ge N_2/2$.

(b) Since $E_1\supseteq F_c$ and $E'$ contains a copy of $B$,
$E'\otimes_{F_c}B\cong\prod_\iota E'$ over the $F_c$-embeddings
$\iota\colon B\to E'$, by $c\otimes\beta\mapsto(c\,\iota(\beta))_\iota$.
The group $\Gamma=\Gal(E'/E_1)$ acts on $E'\otimes B$ through the first
factor, and $(\gamma\xi)_{\gamma\circ\iota}=\gamma(\xi_\iota)$.  Its orbits
on the set of $\iota$ correspond to the factors of the product of fields
$E_1\otimes_{F_c}B$; their number is the degree over $F_c$ of the
intersection of $B$ with the constant field of $E_1$, at most $D_1$, and the
orbits have equal size, so each has at least $b/D_1$ elements.  For a row
$f$ let ${\rm supp}f(p)=\{\iota:f(p)_\iota\ne0\}$.  On
$P\otimes_{E_1}E'=\{hp:h\in(E')^b\}$ the map $y\mapsto f(y)$ has image
$\prod_{\iota\in{\rm supp}f(p)}E'$, so its rank is $\#{\rm supp}f(p)$.  For
$\gamma\in\Gamma$ let $\gamma f$ be the row obtained by applying $\gamma$ to
the coefficients of $f$ in the fixed basis of rows, whose elements have
coefficients in $F_c$; since $p$ is defined over $E_1$,
$(\gamma f)(p)=\gamma(f(p))$, so ${\rm supp}(\gamma f)(p)=\gamma\,{\rm supp}f(p)$
and all conjugates have supports of the same size.  The rows $\gamma f$ lie
in the space of rows of degree at most $l$ over $E'$, of dimension $L_l$;
choose $\gamma_1f,\dots,\gamma_tf$, $t\le L_l$, forming a basis of their
span.  Each $\gamma f$ is a combination of them, so
${\rm supp}(\gamma f)(p)\subseteq\bigcup_i{\rm supp}(\gamma_if)(p)$.  If
$\iota_0\in{\rm supp}f(p)$, then $\gamma\iota_0\in{\rm supp}(\gamma f)(p)$
for every $\gamma$, so the orbit of $\iota_0$ lies in
$\bigcup_i\gamma_i{\rm supp}f(p)$, and $b/D_1\le t\,\#{\rm supp}f(p)$.
This proves the linear case.  In the bilinear case, choose $E_1$ so that
both $p$ and $p'$ are defined over it; then
$\lambda(f(hp,h'p'))=\sum_{\iota\in{\rm supp}}h_\iota h'_\iota
f(p,p')_\iota$ is a diagonal form of rank $\#{\rm supp}f(p,p')$, and the
same support argument applies.
\end{proof}

For a row of degree at most $l$ put
\begin{equation}\label{eq:epsl}
  \varepsilon(l)=\min\Bigl(\frac{\alpha'}{8\alpha},\
  \frac1{4D_1L_l}\Bigr),
\end{equation}
so that $\varepsilon(l)^{-1}\le C(1+l)^C$.  Apply Lemma~\ref{lem:siegel}
with $\varepsilon=\varepsilon(l)$ to the numerical subspace of the packet
at the input length (of dimension $b_1=N_1$ in the thick case and $b$ in the
reduced case; by Lemma~\ref{lem:plateau} its Pl\"ucker height is at most
$b_1H_1$ with $H_1=C(H+1)$), and to that of $P'$ in the bilinear case.  We
obtain short vectors spanning subspaces $Y$ (and $Y'$) of codimension at
most $\varepsilon(l)b_1$, of heights at most $3\varepsilon(l)^{-1}(H_1+1)
\le C(1+l)^C(H+1)$.  The \emph{test matrix} has a row for each element of
the fixed basis of the row space of degree at most $l$, and a column for
each pair (short vector, output coordinate), or each triple (short vector
of $P$, short vector of $P'$, output coordinate) in the bilinear case; the
entry is the output coordinate of the value of the basis row.  It has $L_l$
rows.  A combination $f$ of the rows in its left kernel vanishes on $Y$ (on
$Y\times Y'$), so $y\mapsto f(y)$ has rank at most $\varepsilon(l)b_1$, and
the scalar form of Lemma~\ref{lem:rank} has rank at most
$2\varepsilon(l)b_1$.  For $n$ large, $2\varepsilon(l)N_1<N_2/2$ and
$2\varepsilon(l)b<b/(D_1L_l)$, so by Lemma~\ref{lem:rank} the row $f$ is an
\emph{exact relation}: it vanishes on the packet (on the pair of packets)
modulo $u^{\lceil N_2/2\rceil}$ in the thick case, and on the whole
evaluation in the reduced case.  The same holds for combinations with
coefficients in any extension field, the left kernel being defined over the
field of the short vectors.  In the thick case only the first term of
\eqref{eq:epsl} is used, so there $\varepsilon$ may be taken independent of
$l$; in the reduced case $\varepsilon(l)$ depends on $l$ through $L_l$, and
this is why the loss in Proposition~\ref{prop:detector} is polynomial in
$l$.

\begin{proposition}
\label{prop:detector}
Fix the kind of row and the fractions $\alpha,\alpha'$.  For every $l$ and
every place $v$ there is a local loss $\delta_{l,v}\ge0$ with
\begin{equation}\label{eq:loss}
  \wsum_v\delta_{l,v}\le C(1+l)^C(H+H'+1),
\end{equation}
where $H'$ is the height of the second module in the bilinear case, such
that the following holds.  If a row $f$ of degree at most $l$ takes values
of valuation at least $a_0$ on all the short test vectors, each normalized
at $v$ to minimum coordinate valuation zero, then
\begin{equation}\label{eq:split}
  f=f_0+f_1,\qquad f_0\ \text{an exact relation},\qquad
  \nu(f_1)\ge a_0-\delta_{l,v},
\end{equation}
where $\nu$ of a row is the minimum valuation of its numerical
coefficients in the fixed basis.  The constant in \eqref{eq:loss} depends
on the kind of row and on $\alpha,\alpha'$, but not on the length.
\end{proposition}

\begin{proof}
Let $T$ be the test matrix, $J$ a maximal set of linearly independent
columns and $I$ a set of rows with $\det T_{IJ}\ne0$.  Write $f$ in the
basis of rows.  Let $f_1$ be the unique combination of the rows in $I$
with $f_1T_J=fT_J$; then $f_0=f-f_1$ satisfies $f_0T_J=0$, hence $f_0T=0$
because the columns outside $J$ are combinations of those in $J$, so $f_0$
is an exact relation.  By Cramer's rule the coefficients of $f_1$ are
$(fT_J)\,{\rm adj}(T_{IJ})/\det T_{IJ}$.  With the columns normalized at
$v$, the entries of $T$ are integral, so the coefficients of $f_1$ have
valuation at least $a_0-\delta_{l,v}$, where $\delta_{l,v}$ is the
valuation at $v$ of the normalized minor.  By the product formula,
$\wsum_v\delta_{l,v}$ equals the sum, over the columns of $J$, of the
heights of the corresponding short vectors (counted once for each column
of $J$ in which they occur), since normalizing a vector at $v$ shifts the
valuation of the minor by its minimum coordinate valuation times the number
of columns in which it occurs.  As $\#J\le L_l$, this sum is at most
$L_l\cdot3\varepsilon(l)^{-1}(H_1+H'_1+2)\le C(1+l)^C(H+H'+1)$ by
Lemmas~\ref{lem:plateau} and~\ref{lem:siegel} and \eqref{eq:epsl}.  The
entries of $T$ are $F_c$-linear combinations of the coordinates of the
short vectors, because the coordinates of $z_n$ and the multiplication
table of $B_n$ lie in $F_c$; this is why they are integral after
normalization.  The row $f$ may have coefficients in a completion or an
algebraic extension of the local field, and then $f_0$ is a combination of
exact relations with such coefficients, hence again an exact relation.
The purely inseparable extensions used for the short vectors do not
multiply the number of places.
\end{proof}

The bound \eqref{eq:loss} is polynomial, not exponential, in the degree of
the row.

\section{Typical places and algebraic genericity}
\label{sec:typical}

\subsection{Numerical fields and local scales}

For a finite extension $F/k_0$ let $p^a$ be the largest power of $p$ with
$\theta^{1/p^a}\in F$, and put
\begin{equation}\label{eq:sepbase}
  K=(k')^{1/p^a}=k'(\theta^{1/p^a})\subseteq F .
\end{equation}
Since $\theta^{1/p^a}\notin F^p$, it is a separating element of $F$, so
$F/K$ is separable.  As $p^a\le[F:k']$ is bounded, there are only finitely
many possible $K$, with bounded genera and degrees over $k_0$.

For a place $w$ of $F$, with uniformizer $\varpi$, put
\begin{equation}\label{eq:cw}
  c_w=\max_\iota v_w(\iota\varpi-\varpi),
\end{equation}
the maximum over the local $K$-embeddings $\iota\ne{\rm id}$ of $F_w$ into
an algebraic closure that induce the identity on the residue field, and
$c_w=0$ if there is none.  Since the local different of $F_w/K$ is the
valuation of $\prod_\iota(\varpi-\iota\varpi)$ over these embeddings,
\begin{equation}\label{eq:diffcw}
  \fD(F/K):=\wsum_w(\text{different exponent at }w)\le C_{D_0}\wsum_wc_w .
\end{equation}
For an embedding $\gamma$ attaining the maximum,
\begin{equation}\label{eq:contactgamma}
  v(\gamma z-z)\ge v(z)+c_w-1\quad(z\ne0),\qquad
  v(\gamma z-z)\ge c_w\quad(z\ \text{integral}),
\end{equation}
as one sees by expanding $z=\sum_ia_i\varpi^i$ with constant residue
representatives $a_i$: $(\gamma\varpi)^i-\varpi^i$ has valuation at least
$c_w+i-1$ for $i\ge1$, and $\varpi^i((\gamma\varpi/\varpi)^i-1)$ has
valuation at least $i+c_w-1$ for $i<0$.

We use either of the local scales
\begin{equation}\label{eq:scales}
  b_w=m_w\qquad\text{or}\qquad b_w=m_w+c_w,
\end{equation}
and only places where the scale is positive.  Since
$\wsum_wb_w\ge\wsum_wm_w=H$, the total scale tends to infinity.

\subsection{Selection of typical places}
\label{subsec:selection}

For a sequence as in Theorem~\ref{thm:packets}, let $\mu_n$ be the
probability measure on the places of $F=F_{\phi_n}$ of positive scale, with
$\mu_n(w)$ proportional to $b_w\deg w$.  For a nonnegative function
$\lambda$ on the places,
\begin{equation}\label{eq:expect}
  \int\frac{\lambda_w}{b_w}\,d\mu_n(w)
  =\frac{\sum_{w:\,b_w>0}(\deg w)\lambda_w}{\sum_w(\deg w)b_w}
  \le\frac{\sum_w(\deg w)\lambda_w}{\sum_w(\deg w)b_w}
  =\frac{\wsum_w\lambda_w}{\wsum_wb_w}.
\end{equation}
We call a nonnegative function $\lambda=\lambda_n$ on the places of $F_n$ a
\emph{local loss of size $\kappa$} if $\wsum_w\lambda_{n,w}\le
\kappa(\wsum_wb_w+1)$ for all $n$.

\begin{lemma}[Selection]
\label{lem:selection}
Let $Y_n$ be sets of places of $F_n$ with $\mu_n(Y_n)\ge c>0$ for all large
$n$, and let $(\lambda^{(i)})_{i\in\mathbb{N}}$ be local losses of sizes
$\kappa_i$, and $(\lambda'^{(i)})_{i\in\mathbb{N}}$ nonnegative functions
on the places with $\wsum_w\lambda'^{(i)}_{n,w}\le\kappa'_i$ for all $n$.  Let $\epsilon_i>0$
with $\sum_i\epsilon_i\le c/4$.  Then for all large $n$ there is $w_n\in
Y_n$ with
\[
  \lambda^{(i)}_{n,w_n}\le\frac{2\kappa_i}{\epsilon_i}\,b_{w_n}
  \quad\text{and}\quad
  \lambda'^{(i)}_{n,w_n}\le\frac{2^i\kappa'_i}{(\wsum_wb_w)^{1/2}}\,b_{w_n}
  \qquad\text{for all }i.
\]
For \textup{(S2)}--\textup{(S4)}, prescribe a countable family of tests
containing all rational fraction pairs needed below.  The tests specify
the detector kind, frame and fraction pair, with auxiliary degree fixed
where applicable.  The following conditions can be imposed at once,
inside any such $Y_n$.
\begin{enumerate}[label=\textup{(S\arabic*)}]
\item $e_w/b_w\to0$, and $v^+(\theta-\xi)/b_w\to0$ for each fixed
$\xi\in\Fbar$, the valuation being taken at the prolongations of $w$ to
$F(\xi)$;
\item for each detector of Proposition~\ref{prop:detector}, frame of
Lemma~\ref{lem:frames} and fraction pair in the prescribed family of tests,
\begin{equation}\label{eq:sel}
  \delta_{l,w}/b_w\le C_*(1+l)^{C_*}\qquad\text{for all }l;
\end{equation}
\item for each fixed auxiliary degree $d$, condition \eqref{eq:sel}, with a
constant $C_{*,d}$, for the detectors of the finitely many auxiliary
isogenous modules of degree $d$ used below, and of the pairs formed from
them, the loss at $w$ being the maximum over the prolongations of $w$;
\item condition \eqref{eq:sel} for each of the at most $[F:K]$ pairs
$(\psi,\gamma_i\psi)$ formed by a system $\psi$ and a global conjugate
$\gamma_i\psi$ used in Sections~\ref{sec:two}--\ref{sec:contact}, and, with
a constant $C_{*,d}$, for their auxiliary versions of degree $d$;
\item for each choice of distinguished coordinate in
Section~\ref{sec:thick}, the local Pl\"ucker increment of
Section~\ref{sec:thick} satisfies $w_{N_n}/(N_nb_w)\le C_*$.
\end{enumerate}
The constants $C_*$ and $C_{*,d}$ depend only on $c$ and on the fixed data,
with a loss constant per fixed test in \textup{(S2)}--\textup{(S4)} and
per fixed auxiliary degree where applicable.
\end{lemma}

\begin{proof}
By \eqref{eq:expect}, once $\wsum_wb_w\ge1$ (which holds for large $n$,
independently of $i$, as $\wsum_wb_w\ge H$),
$\int\lambda^{(i)}/b\,d\mu_n\le2\kappa_i$ and
$\int\lambda'^{(i)}/b\,d\mu_n\le\kappa'_i/\wsum_wb_w$.  By Markov's
inequality the set where $\lambda^{(i)}/b_w>2\kappa_i/\epsilon_i$ has
measure at most $\epsilon_i$, and the set where $\lambda'^{(i)}/b_w$
exceeds $2^i\kappa'_i(\wsum b)^{-1/2}$ has measure at most
$2^{-i}(\wsum b)^{-1/2}$.  The total exceptional measure is at most
$c/4+(\wsum b)^{-1/2}<c$ once $\wsum_wb_w\ge H$ is large, so $Y_n$ contains
a place outside all the exceptional sets.

For (S1), $\lambda'=e_w$ has $\wsum_we_w=h(\theta)$, and for the $i$-th
element $\xi_i$ of an enumeration of $\Fbar$ the function
$\lambda'_w=\max_{w'\mid w}v^+_{w'}(\theta-\xi_i)$ has
$\wsum_w\lambda'_w\le[\Fq(\xi_i):\Fq]\,h(\theta-\xi_i)=[\Fq(\xi_i):\Fq]
\,h(\theta)$, since for a place $w'$ of $F(\xi_i)$ above $w$ the weight
$\deg w/[F:k_0]$ is at most $[F(\xi_i):F]$ times the weight of $w'$.  The
second family of bounds then gives $\lambda'_{w_n}/b_{w_n}\to0$ for each
fixed $i$, since $\wsum b\ge H\to\infty$.

For (S2), Proposition~\ref{prop:detector} with $H'=H$ (or $H'=0$) gives
$\wsum_w\delta_{l,w}\le C(1+l)^C(2H+1)\le2C(1+l)^C(\wsum_wb_w+1)$, a
local loss of size $2C(1+l)^C$.  There are finitely many kinds of
detector, frames and pairs of rational fractions in use at any one stage,
and countably many in all; enumerate the triples (kind, frame, fractions)
as $t=1,2,\dots$ and take $\epsilon_{t,l}=c\,2^{-t-5}(1+l)^{-2}$, whose sum
over $t$ and $l$ is less than $c/16$.  The threshold
$4C(1+l)^C/\epsilon_{t,l}$ is of the form \eqref{eq:sel}, with $C_*$
depending on $t$ only through the finitely many triples used in a given
argument.

For (S3), fix $d$ and a monic prime $\mu\in A_0$ of degree $d$.  The
polynomial $\phi_\mu=\mu(\phi_T)$ has $\tau$-degree $Rd$, linear coefficient
$\mu(\theta)\ne0$ and top coefficient $1$, and its coefficients are
polynomials of degree at most $C_d$ in $\theta$ and the $g_j$ with
coefficients in $\Fq$, so their projective height is at most $C_d(H+1)$.
At every place a nonzero root $z$ satisfies
$\max(0,-v(z))\le\max_i\max(0,-v(c_i))$ over the coefficients $c_i$, because
$\phi_\mu$ is monic; hence $h(z)\le C_d(H+1)$.  The monic additive
polynomial $g$ with a given kernel $V_\mu\subseteq\phi[\mu]$ has as
coefficients the elementary symmetric functions of the elements of $V_\mu$,
so its height is at most $q^{Rd}C_d(H+1)$.  Comparing coefficients from the
top in $g\phi_T=\psi_Tg$ with $g$ monic expresses the coefficients of
$\psi_T$ as polynomials in those of $g$ and $\phi_T$, and the same holds for
the reverse isogeny $f$ and for $\psi_a$; so all auxiliary modules and
isogenies of degree $d$ have height $O_d(H+1)$.  Their packets at the
evaluations $z_n$ are invariant over $E$ for all large $n$
(Lemma~\ref{lem:transport}; the observed levels are eventually prime to
$\mu$), so Proposition~\ref{prop:detector} applies to them.  They are at most
$2^{q^{Rd}}$ in number, defined over $E=F(\phi[\mu])$ of degree at most
$q^{dR^2}$ over $F$.  For the loss $\lambda_w=\max_\psi\max_{u\mid w}
\delta^\psi_{l,u}$ we have
$\wsum_w\lambda_w\le\sum_\psi\sum_w\frac{\deg w}{[F:k_0]}\sum_{u\mid
w}\delta^\psi_{l,u}\le[E:F]\sum_\psi\wsum_u\delta^\psi_{l,u}$, where the
last sum is over the places of $E$ with their normalized weights.  By
Proposition~\ref{prop:detector} for each $\psi$ this is a local loss of
size $C_d(1+l)^{C}$ (the constant $D_1$ of Lemma~\ref{lem:rank} is now
bounded in terms of $d$), and we proceed as for (S2), with exceptional
probabilities $c\,2^{-d-t-5}(1+l)^{-2}$, whose sum is less than $c/16$.  The extensions of
Lemma~\ref{lem:siegel} are purely inseparable and add no prolongations.

(S4) is the same, with total exceptional probability less than $c/16$,
the conjugate $\gamma_i\psi$ having the same height as $\psi$, and there
being at most $[F:K]\le D_0$ global conjugates.  For (S5), the increments
are nonnegative and $\wsum_ww_{N_n}=h_{\rm vol}(P_{N_n})\le CN_n(H+1)$ by
Lemma~\ref{lem:plateau}, so $w_{N_n}/N_n$ is a local loss of size $C$;
there are finitely many choices of distinguished coordinate, and we give
them a total exceptional probability of $c/16$.  Altogether the budget
$\sum_i\epsilon_i\le c/4$ is respected.
\end{proof}

A countable family of such requirements, each with its own summable
exceptional probability, is imposed at once in this way.  We fix a
nonprincipal ultrafilter $\cU$ on the selected sequence and express the
resulting limits through it; only inequalities on finite-dimensional spaces
of fixed complexity are used.

\subsection{The limiting field and the relation space}

Let $\cC=\prod_\cU\kbar$, an algebraically closed field with numerical
Frobenius $c\mapsto c^s$; it contains $\kbar$ diagonally, and $\theta$ is
transcendental over $\Fq$ in it.  The valuations $v_{w_n}/b_{w_n}$ define an
ultraproduct valuation; dividing its value group by the infinitesimals gives
a valuation $\nu$ on $\cC$ whose value group contains $\mathbb{R}$.  A bound
$\nu(a)\ge\alpha$ with $\alpha$ real means a lower bound in the normalized
valuations up to an error tending to zero.  The Gauss valuation on
$\cC(Z)=\Frac(\cC\otimes_{F_c}F_c[Z])$ is the coefficient minimum in an
$F_c$-basis of $F_c[Z]$; it is multiplicative because $Z$ is geometrically
integral, and trivial on $F_c(Z)$.

In the thick case fix a retained length $R_n$ equal, up to integer
rounding, to a fixed positive fraction of $N_n$.  Reduce the packets
and the coefficient algebra modulo $u^{R_n}$ before forming the
ultraproduct.  Write $\mathfrak B[R]$ for this ultraproduct of
numerical coefficient algebras localized by the nonzero elements of
$\cC[Z]$, and $W[R]$ for the space defined below using this algebra.
We omit $[R]$ when the length is understood.  In the reduced case
use the whole evaluation throughout.  This localization is nonzero
and contains
$\cC(Z)$.  In the thick case, a nonzero $f=\sum_ic_if_i$ with $(f_i)$ an
$F_c$-basis of a finite-dimensional space of functions is, along the arc,
$u^j$ times a unit with $j$ bounded, because the expansions of the $f_i$
are independent on a fixed finite prefix; in the reduced case $f(z_n)\ne0$
in $\kbar\otimes B_n$ because the $f_i(z_n)$ are eventually linearly
independent over $F_c$, hence over $\kbar$.  Every nonzero polynomial thus
becomes a unit after localization, though not before.

Let $W$ be the smallest $\cC(Z)$-subspace of $\cC(Z)^M$ (or of
$\cC(Z)^M\otimes\cC(Z)^M$ for pairs) such that the ultraproduct packet lies in
$W\otimes\mathfrak{B}$; equivalently, $W^\perp$ consists of the rows over
$\cC(Z)$ that vanish on the packet in $\mathfrak{B}$.  It has finite
dimension, and:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item membership in $W^\perp$ is expressed by polynomial rows of some fixed
finite degree vanishing on the retained packet after multiplication by a
nonzero polynomial;
\item the space $W$ satisfies
\begin{equation}\label{eq:Wfrob}
  \sigma W=\cB W\qquad\text{or}\qquad \sigma W=(\cB\otimes\cB')W .
\end{equation}
\end{enumerate}
For (2): if $f\in W^\perp$ then $(\sigma f)(\sigma P)=\sigma(f(P))=0$, so
$(\sigma f)\cB\in W^\perp$ by \eqref{eq:packetfrob}; thus
$\sigma(W^\perp)\subseteq(\cB W)^\perp$, and comparing dimensions gives
\eqref{eq:Wfrob}.  No bound, uniform over all possible relation spaces, on
the degrees of generators of their annihilators is assumed; each fixed
limiting space is finite-dimensional.

These two properties hold separately for each such $R$, as does
Lemma~\ref{lem:generic} below.  Indeed, $R_n\to\infty$, the arc is
unchanged, and reduction preserves a split line, invertibility and
\eqref{eq:packetfrob} since $\sigma$ fixes $u$.  In particular a
polynomial row vanishing modulo $u^{R_n}$ on the packet generators
for $\cU$-almost all $n$ belongs to $W[R]^\perp$ by linearity over
the coefficient algebra (bilinearity for a pair) and localization.

\subsection{Algebraic genericity}

\begin{lemma}
\label{lem:generic}
In the single-line case $W=V$.  In the same-line tensor-square case $W$
contains
\begin{equation}\label{eq:tensorsq}
  \spann\{y\otimes y:\ y\in\Pi x\}.
\end{equation}
For two possibly different numerical systems, the algebraic stabilizer of
their relation space $W$ in $\Pi\times\Pi$ projects onto each factor.
\end{lemma}

\begin{proof}
(i) \emph{The limiting module.}  The coordinatewise ultraproduct $\phi_\cC$
of the modules is a Drinfeld module of rank $r$ over $\cC$, with
characteristic map the diagonal inclusion.  An endomorphism of $\phi_\cC$ of
$\tau$-degree at most $d$ not in $A$ is a solution of finitely many
polynomial equations together with the condition of not being one of the
finitely many $\phi_b$ of degree at most $d$; by \L{}o\'s's theorem such a
solution would exist for $\cU$-almost all $n$, contrary to
$\End_{\kbar}(\phi_n)=A$.  So $\End_\cC(\phi_\cC)=A$, and the same holds for
a fixed auxiliary isogenous module.  The coefficients of $\phi_\cC$ (of both
systems, in the pair case) and of a basis of $W$ lie in a finitely generated
extension $K_1$ of $k$ inside $\cC$, and Fact~\ref{fact:PR} and
Corollary~\ref{cor:PR} apply to $\phi_\cC$ over $K_1$ and over
$K_1'=K_1\Fbar$.

(ii) \emph{Stabilizer equations.}  Let $Z_\cC=Z\times_{F_c}\cC$ and let
$w_1,\dots,w_d$ be a basis of $W$ with coordinates in $\cC[Z][1/h_0]$ for a
nonzero $h_0$.  The stabilizer $\cS=\Stab_\Pi(W)$ is cut out in $\Pi$ over
$\cC(Z)$ by the equations $e_1,\dots,e_N$ expressing that the
$(d+1)$-minors of the matrices $(w_1,\dots,w_d\,|\,\beta(g)w_i)$ vanish;
these are polynomials in the coordinates of $g$ with coefficients in
$\cC[Z][1/h_0]$.  Let $U\subseteq Z_\cC$ be a dense open on which $h_0$ and
these coefficients are regular, the $w_i$ stay linearly independent, and
the frames and denominators of
Sections~\ref{sec:packets}--\ref{sec:frames} are regular and invertible.
At a point $\bar z\in U(\cC)$ the specialized equations $e_\nu(\bar z)$ cut out
exactly the stabilizer of the specialized space $W(\bar z)$.  Now let $f$ be
a regular function on $\Pi$ (or on one factor of $\Pi$, composed with the
projection) with coefficients in $\cC(Z)$ which vanishes on $\cS$ over an
algebraic closure.  By the Nullstellensatz a power $f^{N'}$ lies in the
ideal generated by the $e_\nu$; the coefficients of an expression
$f^{N'}=\sum_\nu c_\nu e_\nu$ solve a linear system defined over $\cC(Z)$, so
they may be taken in $\cO(\Pi)\otimes\cC(Z)$.  After shrinking $U$ so that
the finitely many coefficients of the $c_\nu$ are regular, this identity
specializes at every $\bar z\in U(\cC)$, and therefore $f(\bar z)$ vanishes on
the \emph{whole} fibre stabilizer $\Stab_\Pi(W(\bar z))$, however large that
fibre may be.  A jump of the stabilizer at the points used below is thus
harmless.

(iii) \emph{Points of large degree in $U$.}  Write $m=\dim Z$,
$Q=s^a=q^h$, so $h=a\log_qs$ and $m\ge1$ by the nonconstancy of
$t_1$.  Choose a nonzero function on $Z_\cC$ vanishing on
$Z_\cC\smallsetminus U$ and write it as $\sum_j c_j h_j$ with
$h_j\in\Fbar[Z]$ and the $c_j\in\cC$ linearly independent over
$\Fbar$.  At a constant point its vanishing forces every $h_j$ to
vanish.  Some $h_j$ is nonzero.  The common zero locus and all its
conjugates over $F_c$ thus form a fixed proper closed subset $Y_0$
defined over $F_c$, by geometric integrality.  Fact~\ref{fact:LW}
gives $Q^m+O(Q^{m-1/2})$ points of $Z$ over $\FQ$, of which
$O(Q^{m-1})$ lie on $Y_0$.  Every $F_c$-conjugate of a point of
$Z(\FQ)$ outside $Y_0$ belongs to $U$.

We give the uniform estimate needed for the remaining exclusions.
Fix affine coordinates on $Z$.  A nonzero function $f\in F_c[Z]$
represented in them by a polynomial of degree at most $D$, $D\ge1$,
has $O(DQ^{m-1})$ zeros in $Z(\FQ)$.  Indeed, by Noether normalization
$S=F_c[Z]$ is finite over $R_0=F_c[u_1,\ldots,u_m]$.  Fix a surjection
$R_0^b\to S$ of $R_0$-modules.  Lift multiplication by each affine
coordinate to a matrix on $R_0^b$ by lifting the images of the basis
vectors.  Substituting these matrices in the polynomial, with factors
in a fixed order, lifts multiplication by $f$ to a matrix with entries
of degree $O(D)$ in the $u_i$.  Its characteristic polynomial
annihilates $f$ in $S$ by Cayley--Hamilton and surjectivity.  Cancel
the largest power of the indeterminate dividing that polynomial,
which is legitimate at $f$ since $S$ is a domain and $f\ne0$.
The remaining constant term is a nonzero polynomial of degree $O(D)$
in $R_0$ vanishing at the image of every zero of $f$.  It has
$O(DQ^{m-1})$ zeros in $\FQ^m$ by the polynomial zero bound in
Claim~4 of the proof of Lemma~\ref{lem:frames}, and each fibre has
at most $b$ rational points since its coordinate algebra has
dimension at most $b$.

If $t_i(z)$ has degree less than $h$ over $\Fq$, its degree is a
proper divisor $j$ of $h$, so $1\le j\le h/2$ and
$t_i(z)=\mathrm{Fr}^j(t_i(z))$.  If two images give the same prime,
they are conjugate over $\Fq$.  Reversing their order if necessary,
we have $t_i(z)=\mathrm{Fr}^j(t_{i'}(z))$ with $i\ne i'$ and
$0\le j\le h/2$.  None of these equalities holds identically, by
nonconstancy in the first case and Definition~\ref{def:data}(iii)
in the second.  For each equality some member $x$ of a fixed finite
set of $\Fq$-algebra generators of $A$ therefore gives a nonzero
function $t_i^*x-(t_{i'}^*x)^{q^j}$, with $i'=i$ in the first case.
Its degree is $O(q^j)$ and it vanishes wherever the equality holds.
Together these exclusions cost
\[
  O\left(Q^{m-1}\sum_{0\le j\le h/2}q^j\right)=O(Q^{m-1/2}).
\]
Thus for every sufficiently large $a$ there is a point
$z\in Z(\FQ)$ with all its $F_c$-conjugates in $U$ giving a prime
$\lambda_z$ of degree $h$, or two distinct such primes
$\lambda_z,\lambda'_z$.  Their degrees put them outside the fixed
finite exceptional sets of Corollary~\ref{cor:PR}.

(iv) \emph{Uniform density.}  For each $d$ there is $Q_0(d)$ such that for
$Q>Q_0(d)$ no nonzero regular function of degree at most $d$ on $\PGL_r$
vanishes on the image of $\SL_r(\FQ)$; the same holds for
$\PGL_r\times\PGL_r$ and the image of $\SL_r(\FQ)\times\SL_r(\mathbb{F}_{Q'})$
with $Q,Q'>Q_0(d)$, and, when $p\nmid r$, for $J^1\PGL_r$ and the image of
$\SL_r(\FQ[\epsilon])$.  Indeed, pulling such a function back along
$(u^-,t,u^+)\mapsto u^-tu^+$ from the product of the two maximal unipotent
subgroups and the diagonal torus of $\SL_r$ gives a polynomial in the root
coordinates and a Laurent polynomial in the torus coordinates of degrees
bounded in terms of $d$; it vanishes on all $\FQ$-points, hence is zero once
$Q-1$ exceeds those degrees, and the big cell is dense.  In the jet case
$\SL_r(\FQ[\epsilon])$ maps onto $\PSL_r(\FQ)\times\fpgl_r(\FQ)$ when
$p\nmid r$, and the extra coordinates are affine.

(v) \emph{Specialization.}  Let $z\in Z(B)$, $B=\mathbb{F}_{s^a}$, be as in
(iii).  Evaluation gives $W(z)\subseteq(\cC\otimes_{F_c}B)^M$, and
\eqref{eq:Wfrob} gives $\sigma W(z)=\cB(z)W(z)$, where $\sigma$ acts on
$\cC\otimes_{F_c}B$ through $\cC$; its fixed ring is $B$.  Let $U_z$ be the
observed fundamental matrix, so that $\sigma U_z=\cB^o(z)U_z$.  Then
$U_z^{-1}W(z)$ is $\sigma$-stable, hence of the form $W_0\otimes_B(\cC\otimes
B)$ with $W_0\subseteq B^M$.  The coefficients of $W(z)$ lie in $K_1'$, and
$\gamma\in G_{K_1'}$ acts on $U_z$ by right multiplication by
$\beta(\bar\rho(\gamma))$ (Lemma~\ref{lem:fund}) and fixes $W_0$.  So
$\beta(\bar\rho(\gamma))W_0=W_0$: the stabilizer of $W(z)$ in $\Pi(\cC)$
contains a conjugate, by the component of the fundamental matrix, of the
image of $\bar\rho(G_{K_1'})$, which contains the image of $\SL_r(A/\lambda_z)$
(of $\SL_r(A/\lambda_z)\times\SL_r(A/\lambda'_z)$ for one module and two
maps, of $\SL_r(A/\lambda_z^2)$ in the jet case, where the first-jet
coefficient map at $z$ has kernel exactly $\lambda_z^2$, because its
derivation takes the value $1$ on the parameter of
Lemma~\ref{lem:obstrdata} and $\lambda_z$ is unramified over that parameter
for $a$ large) by
Corollary~\ref{cor:PR}.  In the pair case each projection of this
stabilizer contains such a conjugate, by Corollary~\ref{cor:PR} for each
module separately.

(vi) \emph{Conclusion.}  Suppose a projection of $\cS$ (in the single-line
case, $\cS$ itself) were a proper closed subgroup.  Choose a nonzero
function $f$ of some degree $d$ on the corresponding factor, with
coefficients in $\cC[Z]$, vanishing on it; shrink $U$ so that $f(\bar z)$ is
a nonzero function for $\bar z\in U$.  By (ii), $f(\bar z)$ vanishes on the
corresponding projection of the fibre stabilizer at every point of $U$, so
by (v) a translate of $f(\bar z)$ by conjugation, again of degree $d$,
vanishes on the image of $\SL_r(A/\lambda_z)$ (or of the products or jets
above).  Since $\#(A/\lambda_z)\to\infty$, this contradicts (iv).  Hence the
stabilizer has full projections.

In the single-line case $W$ is therefore $\Pi$-stable.  The packet is the
image of $x$ under an invertible fundamental matrix with values in the
group over the localized algebra, and group invariance is an identity of
coordinate algebras, so applying the inverse fundamental matrix shows that
$x\in W\otimes\mathfrak B$, hence $x\in W$ and $\Pi x\subseteq W$; now use
\eqref{eq:orbitspan}.  The tensor-square assertion follows in the same way
from the diagonal action.
\end{proof}

The argument does not use independence for pairs of different Drinfeld
modules: only the two projections of the pair stabilizer are asserted to be
full.

\subsection{The amplified detector}

At a selected place, let $\pole$ denote the local pole size $(m_w+e_w)/b_w$ in
units of the scale; it is bounded.  Put $M_l=\sigma^{l-1}\cB\cdots\sigma\cB\,\cB$.
By \eqref{eq:Bbounds},
\begin{equation}\label{eq:Ml}
  \nuG(M_l),\ \nuG(M_l^{-1})\ge-C\pole\,\frac{s^l-1}{s-1},
\end{equation}
and similarly for tensor products with the sum of the two pole sizes.

\begin{proposition}
\label{prop:amplified}
There is a constant $C_0$, depending only on the matrix bounds
\eqref{eq:Bbounds}, such that the following holds at the selected
places.  In the thick case take input and tested output lengths
$N_1=\lfloor\alpha N_n\rfloor$, $N_2=\lfloor\alpha' N_n\rfloor$,
where $0<\alpha'\le\alpha\le1$ are fixed.  Take $W=W[R]$ with
$R_n=\lceil N_2/2\rceil$, or any shorter retained length that is
a fixed positive fraction of $N_n$ up to rounding.  In the reduced
case take inputs, outputs and $W$ at the full evaluation.  If a
polynomial row $f$ of any fixed degree takes values of valuation at
least $a$ through the tested output on all normalized packet inputs
at the specified input length, then
\begin{equation}\label{eq:amplified}
  \nu(f|_W)\ge a-C_0\pole ,
\end{equation}
where $\nu(f|_W)$ is the valuation of the restriction of $f$ to $W$ in a
basis of $W$ orthonormal for the Gauss norm (chosen through a maximal
minor).  For two systems $C_0\pole$ is replaced by $C_0(\pole+\pole')$.  The constant
does not depend on the degree of $f$ or on the fractions.
\end{proposition}

\begin{proof}
Write $b_*=\pole$ for a single system and $b_*=\pole+\pole'$ for a
pair.  In the pair case use the respective matrices on the two
inputs and their tensor product for $M_l$.  We may test on inputs
of full length since normalized inputs reduce to integral inputs
at $N_1$ and the bound holds on integral inputs by
homogeneity in each variable, including zero.  For fixed $l\ge1$
put $f_l=(\sigma^lf)M_l$, of degree at most $\deg f+Cl$.  After
extending numerical scalars to the algebraic closure, for a
normalized input $y$ we can write $M_ly=\sigma^ly'$ in the
single-system notation, with $y'$ in the packet, by
\eqref{eq:packetfrob}.  Indeed $\sigma$ is then bijective on the
numerical scalars and fixes the coefficient algebra.  A pivot basis
with an identity minor and integral entries shows that bounds on
integral inputs extend to integral inputs after scalar extension.
By \eqref{eq:Ml} and evaluation of the polynomial matrix at a
constant point,
$\nu(y')\ge-C\pole/(s-1)$.  Applying this to each input and using
homogeneity gives valuation at least
$s^l(a-Cb_* /(s-1))$ for the tested coefficients of $f_l$, since
$\sigma$ preserves all prefixes.

In the thick case with rational $\alpha'$ use
Proposition~\ref{prop:detector} with
fractions $(1,\alpha')$.  Its exact part vanishes modulo
$u^{\lceil N_2/2\rceil}$, hence modulo $u^{R_n}$.  This holds on
the whole packet at length $R_n$ by reduction of its generators.
In the reduced case apply Proposition~\ref{prop:detector} to the
whole evaluation, on which its exact part vanishes.

For irrational $\alpha'$ the same conclusion uses only the rational
tests of Lemma~\ref{lem:selection}.  Choose a rational
$2\alpha'/3<\xi<\alpha'$ and test with fractions $(1,\xi)$.
Put $m=\lfloor\xi N_n\rfloor$.  If the left-kernel row constructed
in Proposition~\ref{prop:detector} had value of order $j<R_n$ on
the generator or pair of generators, its rank in the proof of
Lemma~\ref{lem:rank}(a) would be $m-j$ (use the coefficient of
$u^{m-1}$ for a bilinear row).  For large $n$ this exceeds
$\xi N_n/4$, since $m-R_n\ge(\xi-\alpha'/2)N_n-O(1)$.
But the short-vector codimension bound gives rank at most
$2\varepsilon N_n\le\xi N_n/4$ by \eqref{eq:epsl}.  Thus this
exact part too vanishes modulo $u^{R_n}$.

Consequently, for each fixed $l$, on taking the ultraproduct the
decomposition of Proposition~\ref{prop:detector} satisfies
\[
 f_l=f_{l,0}+f_{l,1},\qquad f_{l,0}\in W^\perp,\qquad
 s^{-l}\nuG(f_{l,1})\ge a-\frac{Cb_*}{s-1}
       -\frac{C_*(1+\deg f+Cl)^{C_*}}{s^l}
\]
by \eqref{eq:sel}.  The degree is fixed while taking this limit.
The integral pivot basis of $W$ gives
$\nu(f_l|_W)\ge\nuG(f_{l,1})$.  By \eqref{eq:Wfrob} at this same
length, $M_lW=\sigma^lW$.  Composing the restriction with
$M_l^{-1}$, using pivot coordinates on $W$ and \eqref{eq:Ml}, gives
\[
 s^l\nu(f|_W)=\nu((\sigma^lf)|_{\sigma^lW})
 \ge \nuG(f_{l,1})-Cb_*\frac{s^l-1}{s-1}.
\]
Divide by $s^l$ and let $l$ tend to infinity with the fractions
fixed.  The polynomial loss disappears, giving \eqref{eq:amplified}
with $C_0=2C/(s-1)$ after increasing the common matrix bound $C$.
\end{proof}

\section{The thick metric}
\label{sec:thick}

In this section the evaluations are thick, $B_n=F_c[u]/u^{N_n}$; the
reduced case is treated in Section~\ref{subsec:reducedmetric}.

\subsection{Local Pl\"ucker increments}

Choose a coordinate of the packet that is a unit in $F\otimes B_n$ (there is
one, since the packet is a free line over the local algebra $F[u]/u^{N_n}$)
and let $p$ be the generator in which that coordinate is $1$; there are
finitely many choices of coordinate, and we fix one along a subsequence.
For $l\le N_n$ the vectors $p,up,\dots,u^{l-1}p$, taken modulo $u^l$, form
a basis of the numerical subspace $P_l$ of the prefix of length $l$.  At a
place put
\begin{equation}\label{eq:wl}
  w_l=-\nu\bigl(p\wedge up\wedge\dots\wedge u^{l-1}p\bigr),\qquad w_0=0,
\end{equation}
with the exterior power taken modulo $u^l$ and $\nu$ the minimum coordinate
valuation, and
\begin{equation}\label{eq:al}
  a_l=-\max_{h(0)=1}\nu\bigl(hp\bmod u^l\bigr),
\end{equation}
the least coefficient cost of a generator whose multiplier has constant
term $1$.  The minor of \eqref{eq:wl} on the chosen coordinate is $1$, so
$w_l\ge0$, and $\wsum_w w_l$ is the Pl\"ucker height of $P_l$.

\begin{lemma}
\label{lem:increments}
$w_l-w_{l-1}=a_l$ and $0\le a_1\le a_2\le\cdots$.
\end{lemma}

\begin{proof}
Multiplication by $u$ maps the prefix of length $l-1$ isometrically onto
$uP_{l-1}\subseteq P_l$, so the wedge of $up,\dots,u^{l-1}p$ modulo $u^l$ has
valuation $-w_{l-1}$.  The quotient $P_l/uP_{l-1}$ is one-dimensional and
the lifts of the class of $p$ are exactly the vectors $hp$ with $h(0)=1$.
Over the completion, a saturated sublattice is a direct summand, so the
ambient space with the minimum-valuation norm splits orthogonally as
$uP_{l-1}\oplus S'$; for any $y$ one then has
$\nu(y\wedge\omega)=\nu(\omega)+\max_{s\in uP_{l-1}}\nu(y+s)$, where $\omega$
is the wedge of a basis of $uP_{l-1}$.  Taking $y=p$ gives the identity.
Retaining more coefficients can only lower the valuation of a lift, so
$a_l\le a_{l+1}$; and $a_1\ge0$ because $p$ has a coordinate $1$.
\end{proof}

Consequently
\begin{equation}\label{eq:halfcost}
  a_{\lfloor N_n/2\rfloor}\le\frac{2w_{N_n}}{N_n}.
\end{equation}
By Lemma~\ref{lem:plateau} and (S5) of Lemma~\ref{lem:selection},
$w_{N_n}/(N_nb_w)\le C_*$ at the selected places.  Hence, through the length $L_n=\lfloor
N_n/2\rfloor$, there is a generator
\begin{equation}\label{eq:shortgen}
  y_n=h_np_n,\qquad h_n(0)=1,\qquad \nu(y_n)\ge-C_1,\qquad
  \nu(h_n)\ge-C_1
\end{equation}
in the normalized valuations; $h_n$ is the distinguished coordinate of
$y_n$.  This holds even when the coefficients of the arc and of the packet
are far from integral in the chosen chart.

\subsection{The initial-end valuation}

Consider sequences of arrays $a_n(u)=\sum_{i<L_n}a_{n,i}u^i$ whose
normalized minimum coefficient valuation is bounded below, with
multiplication truncated at $u^{L_n}$.  For real $c\ge0$ put
\[
  v_c(a)=\lim_\cU\min_{i<L_n}\Bigl(\frac{v_w(a_{n,i})}{b_w}+c\,\frac{i}{L_n}
  \Bigr),\qquad
  \vd(a)=\lim_{c\to+\infty}v_c(a).
\]
Equivalently
\begin{equation}\label{eq:vdpartial}
  \vd(a)=\lim_{\varepsilon\downarrow0}\ \lim_\cU\
  \min_{i<\varepsilon L_n}\frac{v_w(a_{n,i})}{b_w}.
\end{equation}

\begin{lemma}
\label{lem:initialend}
$\vd$ is a multiplicative extended valuation on this ring of arrays.  Its
kernel $\{\vd=+\infty\}$ is a prime ideal; we write $\Kd$ for the fraction
field of the quotient, with the valuation $\vd$.
\end{lemma}

\begin{proof}
For untruncated polynomials the weighted Gauss minimum $v_c$ is
multiplicative.  The coefficients dropped in reducing a product modulo
$u^{L_n}$ have weighted value at least $c-C_{\rm tr}$, where $C_{\rm tr}$
bounds the negatives of the two coefficient minima.  If $\vd(a)$ and $\vd(a')$ are
finite, then for large $c$ the dropped coefficients cannot contain a lowest
term of the ordinary product, so $v_c(aa')=v_c(a)+v_c(a')$, and letting
$c\to\infty$ gives $\vd(aa')=\vd(a)+\vd(a')$.  If one value is infinite, the
lower bound $v_c(aa')\ge\min(v_c(a)+v_c(a'),c-C_{\rm tr})$ suffices.  The triangle
inequality is immediate.
\end{proof}

Here the nilpotent coefficient algebras have been replaced by a field.
The coefficient map on functions on $Z$ is isometric for the Gauss
valuation: if $f_1,\dots,f_t$ is an $F_c$-basis of a finite-dimensional space
of functions, their expansions along the generic arc are linearly
independent, so some fixed finite set of coefficient indices gives an
invertible $F_c$-matrix; hence the minimum coefficient valuation of
$\sum_ic_if_i$, for numerical $c_i$, is attained in a fixed finite prefix and
equals $\min_i\nu(c_i)$, also after the ultraproduct.  Frobenius acts on the
numerical coefficients, fixes $u$ and multiplies $\vd$ by $s$.  This
construction is not the valuation obtained by giving $u$ a fixed positive
value, which would not have this isometry.

\subsection{A uniformly generic point}

The image of $y_n$ is a nonzero vector $y\in\Kd^M$ whose distinguished
coordinate $h$ satisfies $-C_1\le\vd(h)\le0$.

\begin{proposition}
\label{prop:generic}
There is a constant $C_2$ such that for every polynomial linear row $f$ of
any degree,
\begin{equation}\label{eq:uniformgeneric}
  \vd(f(y))\le\nuG(f)+C_2 .
\end{equation}
The constant does not depend on the degree of $f$.
\end{proposition}

\begin{proof}
Normalize $\nuG(f)=0$ and suppose $\vd(f(y))>B$.  Then for some fixed
$\alpha>0$ the first $\alpha L_n$ coefficients of $f(y_n)$ have normalized
valuation greater than $B$, up to an arbitrarily small tolerance.  Let $z$ be
any packet vector at length $\alpha L_n$ with $\nu(z)=0$ and distinguished
coordinate $z_1$.  Since $z=z_1p$ and $y_n=h_np$,
\begin{equation}\label{eq:hfz}
  h_nf(z)=z_1f(y_n)
\end{equation}
in the truncated algebra, and the right side has its first $\alpha L_n$
coefficients of valuation greater than $B$.  Lift both sides to ordinary
polynomials.  The entries of $z$ and the coefficients of $f$ have minimum at
least zero, and $h_n$ has minimum at least $-C_1$, so the coefficients
omitted on the left of \eqref{eq:hfz} have weighted value at least
$c\alpha-C_1$ for the weight $c/L_n$ on the index.  Choose $c$ with
$c\alpha-C_1>B+1$.  Multiplicativity of the weighted Gauss valuation and
$h_n(0)=1$ give
\[
  \min_i\bigl(\nu(f(z)_i)+ci/L_n\bigr)\ge B-o(1),
\]
so the bound is at least $B-1-o(1)$ without the weight for
$i<N_2=\lfloor\xi N_n\rfloor$, where $0<\xi<\alpha/2$ is fixed
with $2c\xi<1$.  Indeed $L_n/N_n\to1/2$.  All normalized inputs at
length $\lfloor\alpha L_n\rfloor$ satisfy this bound, hence so do
full-length normalized inputs by reduction and homogeneity.
Proposition~\ref{prop:amplified} with input length $N_n$ and tested
output length $N_2$ gives the estimate on the single-line space at
$\lceil N_2/2\rceil$.  At that length Lemma~\ref{lem:generic}
gives $W=V$, so $\nu(f|_W)=\nuG(f)=0$ and
$0\ge B-1-C_0\pole$.  The normalized pole size $\pole$ is bounded,
giving a bound for $B$ independent of $f$.
\end{proof}

The volume bound supplies a generator through half the original
length.  The weighted estimate uses a prefix of that generator,
the detector reads a shorter output, and the relation space is
formed at half that output, rounded up.  Only reduction of integral
inputs to shorter lengths is used.

\subsection{Projection through inseparable roots}

Now use the matrix $\cB^o$ before scalar clearing, and put
\[
  M_j=\sigma^{j-1}\cB^o\cdots\cB^o,\qquad G_j=\sigma^{-j}(M_j^{-1}).
\]
It has a polynomial numerator matrix $G_j^*$ and a scalar denominator
$\Delta_j$ with
\begin{equation}\label{eq:Gjstar}
  G_j^*=\Delta_jG_j,
\end{equation}
obtained from the scalar denominator of \eqref{eq:Bbounds} and the
determinants of its Frobenius transforms; for fixed $j$ these have bounded
coefficient degrees.  The numerical coefficients of $G_j^*$ lie in
$F^{1/s^j}$.  At the selected place, with uniformizer $\varpi$,
\begin{equation}\label{eq:Gjexp}
  G_j^*=\sum_{a=0}^{s^j-1}\varpi^{a/s^j}G_{j,a},
\end{equation}
where the $G_{j,a}$ have coefficients in $F$: a uniformizer is a separating
element of $F$, so $F^{1/s^j}=\bigoplus_a\varpi^{a/s^j}F$, and this
decomposition is orthogonal at the place, also after unramified extension of
the constants, because the valuations $a/s^j+v(x_a)$ of the summands of an
element are distinct.  Hence, numerical coefficient by numerical
coefficient,
\begin{equation}\label{eq:orth}
  \nu\bigl(\varpi^{a/s^j}G_{j,a}y_n\bigr)\ge\nu\bigl(G_j^*y_n\bigr),
\end{equation}
and so in every weighted prefix valuation.  In $\Kd$ the vector $G_j^*y$ is
nonzero, by the determinant and the isometry, and $\sigma^j(G_j^*y)$ is
proportional to $y$, by \eqref{eq:packetfrob} and \eqref{eq:Gjstar}.

\begin{proposition}
\label{prop:metric}
There is a constant $C_3$ such that for every $j\ge1$ and $0\le a<s^j$
\begin{equation}\label{eq:metric}
  \nuG\bigl(\varpi^{a/s^j}G_{j,a}(G_j^*)^{-1}\bigr)\ge-C_3s^{-j}.
\end{equation}
\end{proposition}

\begin{proof}
Put $L_{j,a}=\varpi^{a/s^j}G_{j,a}(G_j^*)^{-1}$.  By \eqref{eq:orth},
$\vd(L_{j,a}G_j^*y)\ge\vd(G_j^*y)$.  Applying $\sigma^j$ and the
proportionality, each row $\ell$ of $\sigma^jL_{j,a}$ satisfies
$\vd(\ell(y))\ge\vd(y)\ge-C_1$.  Clear the rational denominator $d_\ell$ of
$\ell$; by the isometry, $d_\ell$ evaluated along the arc has
$\vd$-value $\nuG(d_\ell)$, and
Proposition~\ref{prop:generic} applied to the polynomial row $d_\ell\ell$
gives $\nuG(\ell)\ge-C_1-C_2$.  Since $\sigma^j$ multiplies Gauss valuations
by $s^j$, $s^j\nuG(L_{j,a})\ge-C_3$ with $C_3=C_1+C_2$, independent of $j$
and $a$.
\end{proof}

\subsection{The reduced case}
\label{subsec:reducedmetric}

The same conclusion holds for reduced evaluations, more simply.

\begin{proposition}
\label{prop:metricred}
For reduced evaluations, at the selected places, \eqref{eq:metric} holds
for every $j\ge1$ and $0\le a<s^j$, with $C_3=C_0\sup\pole$, where $C_0$ is
the constant of Proposition~\ref{prop:amplified} and $\sup\pole$ the bound
for the normalized pole size.
\end{proposition}

\begin{proof}
Let $B=B_n$, let $F'$ be the compositum of the completion $F_w$ with a copy
of $B$, an unramified extension, and write
$F'\otimes_{F_c}B\cong\prod_\iota F'$ over the $F_c$-embeddings
$\iota\colon B\to F'$.  The packet decomposes as $P\otimes
F'=\bigoplus_\iota P_\iota$, with each $P_\iota$ a line in $(F')^M$, and the
matrices $G_j^*$, $G_{j,a}$, evaluated at $z_n$, act componentwise.  Since
$\varpi$ is still a uniformizer of $F'$, the decomposition
$(F')^{1/s^j}=\bigoplus_{a<s^j}\varpi^{a/s^j}F'$ is orthogonal, the
summands of an element having valuations in the distinct classes
$a/s^j+\mathbb{Z}$.  So for $y\in P_\iota$, coordinate by coordinate,
$\nu(\varpi^{a/s^j}G_{j,a}y)\ge\nu(G_j^*y)$, as in \eqref{eq:orth}.  With
$L_{j,a}=\varpi^{a/s^j}G_{j,a}(G_j^*)^{-1}$ and $y'=G_j^*y$ this reads
$\nu(L_{j,a}y')\ge\nu(y')$; as $G_j^*P_\iota$ is a line, every vector of it
is a scalar multiple $cy'$, and both sides change by $\nu(c)$, so the
inequality holds on the whole line, for every $\iota$.  (The scalar
denominator $\Delta_j$ is a unit at the evaluation, because the scalar
denominator of \eqref{eq:Bbounds} is, Section~\ref{sec:frames}.)

Now apply $\sigma^j$.  It acts on the numerical coefficients, permutes the
components and multiplies valuations by $s^j$, and
$\sigma^j(G_j^*P)=\sigma^j(\Delta_j)M_j^{-1}\sigma^jP=P$ as lines, because
$\sigma^jP=M_jP$ by \eqref{eq:packetfrob}.  Hence every row $\ell$ of
$\sigma^jL_{j,a}$ satisfies, on every component and so for every numerical
vector $y$ of $P$,
\begin{equation}\label{eq:redrow}
  \nu(\ell(y))\ge\nu(y).
\end{equation}
The row $\ell$ has rational entries with numerical coefficients in $F$; write
$\ell=\ell^*/d_\ell$ with $\ell^*$ a polynomial row and $d_\ell$ a
polynomial, both with numerical coefficients.  At the constant point $z_n$
the value of a polynomial has valuation at least its Gauss minimum, so
$\nu(d_\ell(z_n))\ge\nuG(d_\ell)$, and \eqref{eq:redrow} shows that the
polynomial row $\ell^*$ takes values of valuation at least $\nuG(d_\ell)$
on all normalized packet inputs.  By Proposition~\ref{prop:amplified},
$\nu(\ell^*|_W)\ge\nuG(d_\ell)-C_0\pole$, and $W=V$ by
Lemma~\ref{lem:generic}, so that $\nu(\ell^*|_W)=\nuG(\ell^*)$ for the
standard basis of $V$.  By multiplicativity of the Gauss valuation,
$\nuG(\ell)=\nuG(\ell^*)-\nuG(d_\ell)\ge-C_0\pole$.  This holds for every
row, so $\nuG(\sigma^jL_{j,a})\ge-C_0\pole$, and since $\sigma^j$
multiplies Gauss valuations by $s^j$, $\nuG(L_{j,a})\ge-C_0\pole s^{-j}$.
No statement that an individual component is generic at every place is
used.
\end{proof}

\section{Auxiliary ramification}
\label{sec:aux}

We make the metric estimate visible at fixed auxiliary coefficient points
and show that it bounds the different of an auxiliary division field.  The
auxiliary primes are chosen first, independently of the depth $j$.

\subsection{Specialization independent of the depth}

Fix an active simple factor, with coefficient map $t_1$.

\begin{lemma}
\label{lem:auxspec}
For every sufficiently large integer $d$ there is a monic irreducible
$\mu\in\Fq[T]$ of degree $d$, unramified in $A$, such that for every prime
$\lambda$ of $A$ above $\mu$ there is $z_\lambda\in Z(\Fbar)$ with
$t_1(z_\lambda)$ a point of $\lambda$, at which the observed representation
has nontrivial active projective action and at which, and at all of whose
$s$-Frobenius translates, the Gauss minima of the one-step scalar
denominators, of their determinants and of the chart functions of
Sections~\ref{sec:frames}--\ref{sec:thick} are retained.  The choice does
not depend on $j$.
\end{lemma}

\begin{proof}
There are finitely many one-step functions.  Normalize each by a
coefficient of minimum Gauss valuation and reduce in the residue field of
$\nu$; the result is a nonzero function on $Z$ over that residue field.
Expanding its finitely many coefficients in a basis over $\Fbar$, some
component is a nonzero function on $Z_{\Fbar}$, and at a constant point where
that component does not vanish the reduction does not vanish.  The
component has coefficients in a finite field, hence finitely many Frobenius
translates; exclude the union of their zero loci, together with the
ordinary open conditions on the representation, denominators and frames,
and a nonzero coefficient of an equation testing the active projective
action.  This leaves a nonempty open subset of $Z_{\Fbar}$ that works for the
whole list and all translates.  Its image under the nonconstant map $t_1$
contains a nonempty open subset of the coefficient curve, whose complement
is finite.  Hence every prime $\mu$ of large degree $d$, unramified in $A$,
avoiding this finite set, has the required lifts; choose one point above
each $\lambda\mid\mu$.  All products of the scalar functions entering
\eqref{eq:Gjstar} retain their minima, because all translates do.
\end{proof}

If $e_w=0$ we may also arrange that $\mu(\theta)$ is a unit at the places
considered: at a given numerical residue place at most one prime of degree
$d$ is excluded by this requirement, and we choose among two available
primes and pass to an ultrafilter-large set.  The fixed primes $\mu$ used
below are also chosen away from the finitely many fixed centres of thick
arcs.

\subsection{An approximately integral matrix over a tame base}

At each chosen point $z$ let $U$ be the fundamental matrix in the observed
representation, and let $h$ be such that $S=s^h$ fixes the coordinates of
the points.  Then
\begin{equation}\label{eq:Ufrob}
  U^{[S]}=M_h(z)\,U,
\end{equation}
where $[S]$ denotes the entrywise $S$-th power on numerical coefficients and
$M_h=\sigma^{h-1}\cB^o\cdots\sigma\cB^o\,\cB^o$.
Indeed, on each field factor of $F^{\rm sep}\otimes_{F_c}B$, with $B$ the
finite field generated by the coordinates of $z$, the numerical Frobenius
$\sigma^h$ coincides with the $S$-th power map because $S$ fixes $B$, and
$\sigma U=\cB^o(z)U$ by Lemma~\ref{lem:fund}(c).  All valuations in this
section are the normalized limiting valuations at the selected places,
unless they are called unscaled.  By Lemma~\ref{lem:auxspec} the scalar
denominators of $\cB^o$ and of its inverse retain their Gauss minima at $z$
and at all its $s$-Frobenius translates, so the value at $z$ of a rational
matrix built from them has valuation at least its Gauss valuation;
together with \eqref{eq:Bbounds} this gives
$\nu(M_h(z)^{\pm1})\ge-C_h$.  The entrywise $S$-th power multiplies
valuations by $S$, so \eqref{eq:Ufrob} gives $S\nu(U)\ge\nu(U)-C_h$, and
$(U^{-1})^{[S]}=U^{-1}M_h(z)^{-1}$ gives the same for $U^{-1}$:
\begin{equation}\label{eq:Ubound}
  \nu(U),\ \nu(U^{-1})\ge-C_d,\qquad C_d=C_h/(S-1).
\end{equation}
For $j$ a positive multiple of $h$, iterating gives $U^{[s^j]}=M_j(z)U$, and
$\sigma^j(G_j(z))=M_j(z)^{-1}$ by the definition of $G_j$; hence
$(G_j(z)U)^{[s^j]}=U$, and
\begin{equation}\label{eq:GjU}
  \nu(G_j(z)U),\ \nu\bigl((G_j(z)U)^{-1}\bigr)\ge-C_ds^{-j}.
\end{equation}
Estimate \eqref{eq:metric} (Propositions~\ref{prop:metric}
and~\ref{prop:metricred}) holds at $z$: a polynomial numerator has value at
least its Gauss minimum, and the scalar denominators retain their minima by
Lemma~\ref{lem:auxspec}.  Put $\delta=\nu(\Delta_j(z))$ and
$Y_a=\varpi^{a/s^j}G_{j,a}(z)$.  Since
$Y_a=L_{j,a}(z)\,\Delta_j(z)\,G_j(z)$, we get
\[
  \nu(Y_aU)\ge\delta+\nu(L_{j,a}(z))+\nu(G_j(z)U)\ge\delta-C'_ds^{-j},
  \qquad C'_d=C_3+C_d .
\]
On the other hand $\sum_aY_a=G_j^*(z)=\Delta_j(z)G_j(z)$, so by
\eqref{eq:GjU}
\[
  \nu\bigl(\det(G_j^*(z)U)\bigr)=M\delta-\nu\bigl(\det((G_j(z)U)^{-1})\bigr)
  \le M\delta+MC_ds^{-j}.
\]
The $i$-th row of $G_j^*(z)U$ is $\sum_a(Y_aU)_i$, so by multilinearity
\[
  \det\bigl(G_j^*(z)U\bigr)=\sum_\alpha\det X_\alpha,
\]
where $\alpha$ runs over the maps $\{1,\dots,M\}\to\{0,\dots,s^j-1\}$ and
$X_\alpha$ is the matrix whose $i$-th row is $(Y_{\alpha(i)}U)_i$.  Some
term has valuation at most that of the sum: fix $\alpha$ with
$\nu(\det X_\alpha)\le M\delta+MC_ds^{-j}$; in particular $\det X_\alpha\ne0$.
Let $\Theta_0$ be the matrix whose $i$-th row is the $i$-th row of
$G_{j,\alpha(i)}(z)$.  Its entries lie in the compositum of $F_w$ with $B$,
an unramified extension, and $X_\alpha=\diag(\varpi^{\alpha(i)/s^j})\,
\Theta_0U$, so $\Theta_0$ is invertible.  Put
$\xi_i=\varpi^{\alpha(i)/s^j}/\Delta_j(z)$ and
$Z_0=\diag(\xi_i)\Theta_0U=X_\alpha/\Delta_j(z)$.  Then
$\nu(Z_0)\ge-C'_ds^{-j}$ and $\nu(\det Z_0)\le MC_ds^{-j}$, so the adjugate
formula $Z_0^{-1}=\adj(Z_0)/\det Z_0$ gives
\begin{equation}\label{eq:Z0}
  Z_0=\diag(\xi_i)\,\Theta_0\,U,\qquad \Theta_0\in\GL_M(F_w^{\rm nr}),\qquad
  \nu(Z_0),\ \nu(Z_0^{-1})\ge-\eta_j,\quad \eta_j=O_d(s^{-j}),
\end{equation}
with $\eta_j=(M-1)C'_ds^{-j}+MC_ds^{-j}$, where $F_w^{\rm nr}$ may be
replaced by a fixed finite unramified extension.  The row weights $\xi_i$
lie a priori in $(F_w^{\rm nr})^{1/s^j}$, and their valuations in
$s^{-j}\mathbb{Z}$, which is not enough for a different estimate.

\begin{lemma}
\label{lem:tame}
The row weights in \eqref{eq:Z0} can be replaced by weights in an extension
of ramification degree dividing
\begin{equation}\label{eq:Bdeg}
  B=\operatorname{lcm}_{1\le a\le M}(S^a-1),
\end{equation}
changing only the constant in $\eta_j=O_d(s^{-j})$.
\end{lemma}

\begin{proof}
Work with unscaled valuations $v$; the bounds \eqref{eq:Z0} then read
$v(Z_0^{\pm1})\ge-\eta_jb_w-o(b_w)$.  Put $\vartheta_i=v(\xi_i)$ and
$N_0=\Theta_0^{[S]}M_h(z)\Theta_0^{-1}$, which has entries in
$F_w^{\rm nr}$.  Since the $S$-th power map is a ring endomorphism on each
field factor, \eqref{eq:Ufrob} gives
\[
  X:=Z_0^{[S]}Z_0^{-1}=\diag(\xi_i^S)\,N_0\,\diag(\xi_i^{-1}),\qquad
  X^{-1}=Z_0\,(Z_0^{-1})^{[S]},
\]
so $X$ and $X^{-1}$ have entry valuations at least
$-(S+1)\eta_jb_w-o(b_w)$, and $|v(\det X)|\le M(S+1)\eta_jb_w+o(b_w)$.  In
the expansion $\det X=\sum_\pi{\rm sgn}(\pi)\prod_iX_{i\pi(i)}$ choose a
permutation $\pi$ whose term has valuation at most $v(\det X)$.  Each of its
$M$ factors has valuation at least $-(S+1)\eta_jb_w-o(b_w)$, so each has
valuation at most $(2M-1)(S+1)\eta_jb_w+o(b_w)$.  As
$X_{i\pi(i)}=\xi_i^SN_{0,i\pi(i)}\xi_{\pi(i)}^{-1}$, this gives
\begin{equation}\label{eq:cycle}
  |S\vartheta_i-\vartheta_{\pi(i)}+n_i|\le E:=2M(S+1)\eta_jb_w+o(b_w),
  \qquad n_i=v(N_{0,i\pi(i)})\in\mathbb{Z},
\end{equation}
for every $i$, the value group of $F_w^{\rm nr}$ being $\mathbb{Z}$.  Let
$i_1\mapsto i_2\mapsto\dots\mapsto i_a\mapsto i_1$ be a cycle of $\pi$ and
put
\[
  \vartheta^*_{i_1}=-\frac{\sum_{k=1}^aS^{a-k}n_{i_k}}{S^a-1},\qquad
  \vartheta^*_{i_{k+1}}=S\vartheta^*_{i_k}+n_{i_k}\quad(1\le k<a).
\]
Then $S\vartheta^*_{i_a}+n_{i_a}=S^a\vartheta^*_{i_1}+\sum_kS^{a-k}n_{i_k}
=\vartheta^*_{i_1}$, so the $\vartheta^*$ solve \eqref{eq:cycle} with zero
error, and they lie in $(S^a-1)^{-1}\mathbb{Z}\subseteq B^{-1}\mathbb{Z}$.
The differences $d_k=\vartheta_{i_k}-\vartheta^*_{i_k}$ satisfy
$d_{k+1}=Sd_k-\epsilon_k$ with $|\epsilon_k|\le E$, so going once around
the cycle, $(S^a-1)d_1=\sum_kS^{a-k}\epsilon_k$ and $|d_1|\le E/(S-1)$;
then $|d_k|\le S^{k-1}|d_1|+S^{k-1}E\le2S^ME$ for all $k$.  Let $\varpi_B$
be a $B$-th root of $\varpi$; the extension $F_w^{\rm nr}(\varpi_B)$ is
tamely ramified because $p\nmid S^a-1$ for all $a$, and so $p\nmid B$.  The
weights $\xi^*_i=\varpi_B^{B\vartheta^*_i}$ have valuations $\vartheta^*_i$,
and $Z_0^*=\diag(\xi^*_i)\Theta_0U=\diag(\xi^*_i/\xi_i)Z_0$ satisfies
$v((Z_0^*)^{\pm1})\ge-\eta_jb_w-2S^ME-o(b_w)$, which in the normalized
limit is a bound $-\eta'_j$ with $\eta'_j=O_d(s^{-j})$.  We rename $Z_0^*$
as $Z_0$.
\end{proof}

The tame base $F_w^{\rm nr}(\varpi_B)$, with the fixed finite unramified
extension, is fixed once the auxiliary specialization is fixed,
independently of $j$.

\subsection{The different of the observed matrices}

Let $E_Z$ be the field generated over this tame base by the entries of the
matrices \eqref{eq:Z0} at the finitely many chosen points.  Since
$\diag(\xi_i)$ and $\Theta_0$ are defined over the tame base, $E_Z$ is
generated by the entries of the fundamental matrices $U$, that is, by
division points of a fixed finite level; so $E_Z$ is a Galois extension of
the tame base of bounded degree, and Galois acts on each $U$ by right
multiplication by constant matrices, $\gamma U=U\,\beta(\bar\rho(\gamma))$
(Lemma~\ref{lem:fund}).  If an automorphism $\gamma$ is nontrivial on $E_Z$,
then at some point
\begin{equation}\label{eq:Dgamma}
  \gamma Z_0-Z_0=Z_0(D_\gamma-I),\qquad D_\gamma=\beta(\bar\rho(\gamma))\ne
  I\ \text{constant}.
\end{equation}
The matrix $D_\gamma-I=Z_0^{-1}(\gamma Z_0-Z_0)$ has a nonzero constant entry,
of valuation $0$, so $0\ge\nu(Z_0^{-1})+\nu(\gamma Z_0-Z_0)$, and some entry
$\zeta$ of $Z_0$ has $\nu(\gamma\zeta-\zeta)\le\eta_j$.  As
$v(\zeta)\ge-\eta_jb_w-o(b_w)$, multiplying $\zeta$ by an element $c$ of the
base of unscaled valuation at most $\eta_jb_w+O_d(1)+o(b_w)$ makes it
integral, and $z=c\zeta$ satisfies $v(\gamma z-z)\le
2\eta_jb_w+O_d(1)+o(b_w)$.  For the Galois extension $E_Z$ of the tame
base, with group $G_Z$, the different is
$v_{E_Z}(\fD)=\sum_{\gamma\ne1}i_{G_Z}(\gamma)$, where
$i_{G_Z}(\gamma)=\min_zv_{E_Z}(\gamma z-z)$ over the integers $z$ of $E_Z$
\cite[Ch.~IV, \S1, Prop.~4]{Ser79}; so, measured in the units of $F_w$ and
using $\#G_Z\le C_d$,
\begin{equation}\label{eq:diffEZ}
  v\bigl(\fD(E_Z/\text{tame base})\bigr)\le C'_d\eta_jb_w+O_d(1)+o(b_w).
\end{equation}
If $b_w$ stays bounded, choose $j$ so large that the bounds in
\eqref{eq:Z0} are smaller than the valuation spacing of all the
fixed-degree extensions involved; then $Z_0$ and $Z_0^{-1}$ are integral, a
nontrivial difference \eqref{eq:Dgamma} has a unit entry, no nontrivial
element of $G_Z$ lies in the inertia group, and $E_Z$ is unramified over the
tame base.

\subsection{From the observed representation to the division field}

\begin{lemma}
\label{lem:active}
The projective kernel of $\beta$ has trivial projection to an active simple
factor, on algebraically closed points; for $J^1\PGL_r$ with $p\nmid r$ its
projection to $\PGL_r$ is trivial.  This persists at specializations with
the same nontrivial active projective action.
\end{lemma}

\begin{proof}
For a product, the projection of the normal kernel to a simple factor is a
normal algebraic subgroup; if it were the whole factor, commuting with the
embedded factor would put the factor itself in the kernel, since $\PGL_r$ is
perfect and centreless on algebraically closed points, contradicting
activity.  For jets, the additive kernel $\fpgl_r$ is identified with
$\fsl_r$ since $p\nmid r$, and $[\PGL_r,\fpgl_r]=\fpgl_r$, as one sees by
conjugating matrix units by elementary and diagonal matrices; a normal
subgroup surjecting onto $\PGL_r$ therefore contains the additive kernel and
is the whole group, again contradicting activity.
\end{proof}

An automorphism fixing the observed matrices therefore acts by a scalar on
each of the active coefficient division modules at the chosen points.  As
$\mu$ is unramified in $A$, $\phi[\mu]$ is the product of these modules, so
$\Gal(E_Z(\phi[\mu])/E_Z)$ embeds in a product of multiplicative
groups of finite fields and has order prime to $p$.  The tower formula for
the different gives:

\begin{proposition}
\label{prop:auxdiff}
For every sufficiently large fixed $d$ there is a prime $\mu$ of $A_0$ of
degree $d$, unramified in $A$, such that at the selected places
\begin{equation}\label{eq:auxdiff}
  \frac{v_w\bigl(\fD(F_w(\phi[\mu])/F_w)\bigr)}{b_w}\longrightarrow0
  \qquad\text{if }b_w\to\infty,
\end{equation}
and $F_w(\phi[\mu])/F_w$ is tamely ramified if $b_w$ stays bounded.
\end{proposition}

\begin{proof}
Hold $\mu$, the points and the tame base fixed.  Write $F_w^{\rm t}$ for
the tame base and $N=E_Z(\phi[\mu])$, and measure differents by the
valuation $v_w$ of $F_w$, extended.  The fields
$F_w\subseteq F_w^{\rm t}\subseteq E_Z\subseteq N$ are finite separable
extensions with finite residue fields (division points are separable, the
linear coefficient of $\phi_a$ being $a\ne0$, and $p\nmid B$), and
$F_w(\phi[\mu])\subseteq N$.  Transitivity of the different
\cite[Ch.~III, \S4, Prop.~8]{Ser79}, applied to
$F_w\subseteq F_w(\phi[\mu])\subseteq N$, where the different of $N$ over
$F_w(\phi[\mu])$ is integral, and to
$F_w\subseteq F_w^{\rm t}\subseteq E_Z\subseteq N$, gives
\[
  v_w\bigl(\fD(F_w(\phi[\mu])/F_w)\bigr)\le v_w\bigl(\fD(N/F_w)\bigr)
  =v_w\bigl(\fD(F_w^{\rm t}/F_w)\bigr)+v_w\bigl(\fD(E_Z/F_w^{\rm t})\bigr)
  +v_w\bigl(\fD(N/E_Z)\bigr).
\]
The ramification index of $F_w^{\rm t}/F_w$ divides the integer $B$ of
\eqref{eq:Bdeg}, which is prime to $p$, and $N/E_Z$ has degree prime to $p$
by the paragraph before the proposition.  For an extension of complete
discretely valued fields with finite residue fields and ramification index
$e$ prime to $p$, the different has exponent $e-1$ in the normalized
valuation of the larger field \cite[Ch.~III, \S6, Prop.~13]{Ser79}, that
is $(e-1)/e'<1$ in the units of $v_w$, where $e'\ge e$ is the ramification
index of the larger field over $F_w$; so the first and the last term on the
right are less than $1$.  By \eqref{eq:diffEZ}, which holds for every
sufficiently large multiple $j$ of $h$, the middle term is at most
$C'_d\eta_jb_w+O_d(1)+o(b_w)$.  Divide by $b_w$ and take the limit along
the selected places: the upper limit of the left side divided by $b_w$ is
at most $C'_d\eta_j$, and letting $j\to\infty$, with
$\eta_j=O_d(s^{-j})$, gives \eqref{eq:auxdiff}.  If $b_w$ stays bounded,
$E_Z$ is unramified over $F_w^{\rm t}$ by the integrality observation
after \eqref{eq:diffEZ}; then the ramification index of $N/F_w$, a
product of three integers prime to $p$, is prime to $p$, and so is its
divisor, the ramification index of $F_w(\phi[\mu])/F_w$; hence this
extension is tamely ramified.
\end{proof}

No uniform estimate on division fields of unbounded level is used; the
information comes from Propositions~\ref{prop:metric}
and~\ref{prop:metricred}.

\section{Local spacing and reverse isogenies}
\label{sec:deflation}

\begin{lemma}
\label{lem:escape}
At selected places with $m_w/b_w$ bounded below by a positive constant,
$b_w\to\infty$.
\end{lemma}

\begin{proof}
Otherwise pass to bounded positive $b_w$; then $m_w$ is a bounded positive
integer and eventually $e_w=0$, and also $\mu(\theta)$ is a unit at $w$ for
the finitely many $\mu$ of a fixed degree, by (S1).  Scale $\phi_T$ by an
element of valuation $\varrho$ as in Lemma~\ref{lem:phia}; its nonlinear
coefficients $a_i$ are integral, some is a unit, and the largest unit index
$h$ satisfies $1\le h<R$ since $\varrho>0$.  Put
\begin{equation}\label{eq:b0}
  b_0=\min_{i>h}\frac{v(a_i)}{q^i-q^h}>0 .
\end{equation}
Since the valuations involved lie in a group of bounded denominator and the
index $i=R$ gives an upper bound, $b_0$ ranges over a finite set.  For a
monic prime $\mu$ of degree $d$ with $\mu(\theta)$ a unit, the scaled
$\mu$-division polynomial has a root of valuation
\begin{equation}\label{eq:root}
  -b_0/q^{h(d-1)} .
\end{equation}
Indeed, at an input of valuation $c$ with $-b_0<c<0$ the term of index $h$
is the unique lowest term of the scaled $\phi_T$ (the linear term and the
terms of index $<h$ have larger valuation since $c<0$, and those of index
$i>h$ have valuation at least $q^hc+(q^i-q^h)(b_0+c)$), and it multiplies
the valuation by $q^h$.  Starting from $c=-b_0/q^{h(d-1)}$, the first $d-1$
iterates have this unique lowest term, the $(d-1)$-st iterate has valuation
$-b_0$, and at the last iteration the term of index $h$ ties a term of index
$i_0>h$ attaining $b_0$; the tied monomials have different exponents.  The
lower iterates occurring in the monic polynomial $\mu$ have strictly larger
valuation at this radius, so the Newton polygon of the scaled $\phi_\mu$ has
a side of the corresponding slope, which gives the root by the form of
Newton polygons stated in Section~\ref{subsec:inputs}.  In the original
coordinates the root has valuation $\varrho-b_0/q^{h(d-1)}$.  The
denominator of $\varrho$ is prime to $p$, whereas for $d$ large the second
term has a denominator divisible by $p$, uniformly since $b_0$ ranges over a
finite set.  A tamely ramified extension of $F_w$ has value group with
denominators prime to $p$, so this contradicts
Proposition~\ref{prop:auxdiff}.
\end{proof}

From now on the auxiliary degree $d>R$ is fixed.

\begin{lemma}
\label{lem:small}
There is a nonzero $A$-submodule $W_\mu\subseteq\phi[\mu]$ all of whose
nonzero elements have valuation
\begin{equation}\label{eq:Wmu}
  \varrho+O_d(e),
\end{equation}
and every nonzero element of $\phi[\mu]$ has valuation at most
$\varrho+C_de$.
\end{lemma}

\begin{proof}
Scale by an element of valuation $\varrho$.  For an input of positive scaled
valuation $c$ at which the linear term strictly dominates, applying the
scaled $\phi_T$ gives valuation $c+v(\theta)=c-e$.  If $e>0$, an input of
scaled valuation greater than $de$ makes the iterate of order $d$ the unique
lowest term of the scaled $\phi_\mu$, so it is not a root; at a finite
place with $\mu(\theta)$ a unit and integral coefficients, a nonzero root
cannot have positive scaled valuation.  This gives the upper bound.  If
$e=0$, the scaled module has reduction of positive rank and the reduced
$\mu$-polynomial is separable, so lifting its nonzero roots gives roots of
scaled valuation zero.  If $e>0$, put
$b_1=\min_{i\ge1}(v(a_i)+e)/(q^i-1)\le e/(q-1)$.  At input valuation
$(d-1)e-b_1$ the first $d-1$ iterates have the linear term as unique lowest
term (their inputs exceed $-b_1$), and at the last iterate, whose input has
valuation $-b_1$, a nonlinear term ties it; the lower iterates in $\mu$ have
larger valuations, and the Newton polygon gives a root
(Section~\ref{subsec:inputs}) whose first $d-1$
iterates have scaled valuations at least $-C_de$.  The $A_0$-span of this
root has the same lower bound up to a constant, and its $A$-span, by the
bounds for the scaled $\phi_{a_i}$ from the proof of Lemma~\ref{lem:phia},
has scaled valuations at least $-C'_de$.  With the upper bound this gives
\eqref{eq:Wmu}.
\end{proof}

Since $\mu A$ is reduced, $A/\mu A$ is semisimple; choose an $A$-stable
complement $V_\mu$ of $W_\mu$ in $\phi[\mu]$ and put
$\ell=\dim_{\Fq}W_\mu$; then $d\le\ell\le Rd$, since a nonzero $A/\mu
A$-submodule contains a vector space over some $A/\lambda$, of dimension
$\deg\lambda\ge d$ over $\Fq$.  Let $g$ be the monic additive polynomial with
kernel $V_\mu$.  Since $V_\mu$ is $A$-stable, right division gives a quotient
module $\psi$ and a monic reverse isogeny $f$ with
\begin{equation}\label{eq:isogpair}
  g\phi_a=\psi_ag,\qquad fg=\phi_\mu,\qquad gf=\psi_\mu,\qquad
  f\psi_a=\phi_af
\end{equation}
(for instance, the remainder of $g\phi_a$ on right division by $g$ has
smaller degree and vanishes on $V_\mu$).  Comparing top coefficients,
$\psi_T$ is monic of degree $R$; $f$ has $\tau$-degree $\ell$ and kernel
$g(W_\mu)$; all coefficients lie in $E=F(\phi[\mu])$.

\begin{lemma}
\label{lem:deflate}
Write $f=\sum_{i=0}^\ell f_i\tau^i$ with $f_\ell=1$.  Then
\begin{equation}\label{eq:deflate}
\begin{split}
  v(g(w))&=\varrho/q^\ell+O_d(e)\qquad(0\ne w\in W_\mu),\\
  v(f_i)&\ge(1-q^{i-\ell})\varrho-C_de\qquad(0\le i<\ell),\\
  \varrho_\psi&\le\varrho/q^\ell+C_de,\qquad
  m_\psi\le C_Rq^{-d}m+C_de,
\end{split}
\end{equation}
where $\varrho_\psi$, $m_\psi$ are the quantities \eqref{eq:localq} for
$\psi$.
\end{lemma}

\begin{proof}
The sum of the valuations of the nonzero elements of $\phi[\mu]$ is
$v(\mu(\theta))$, since $\phi_\mu$ is monic with that linear coefficient;
this is $0$ at the selected finite places and $-de$ at the infinite ones.
Partition $\phi[\mu]$ into the cosets of $W_\mu$.  In a nonzero coset
containing an element of valuation below $\varrho-C_de$ all members have
the same valuation, by \eqref{eq:Wmu}; in the other nonzero cosets all
valuations are $\varrho+O_d(e)$.  For $0\ne w\in W_\mu$ the elements
$w-v_0$, $v_0\in V_\mu$, form one representative of each coset, with $w$
representing $W_\mu$ itself.  Summing,
\[
  v(g(w))=\sum_{v_0\in V_\mu}v(w-v_0)
  =v(w)+q^{-\ell}\Bigl(v(\mu(\theta))-\sum_{0\ne w'\in W_\mu}v(w')\Bigr)
   +O_d(e)=\varrho/q^\ell+O_d(e),
\]
the number of cosets being bounded in terms of $d$.  The roots of $f$ are
$g(W_\mu)$, so the elementary symmetric functions give $v(f_i)\ge
(q^\ell-q^i)\varrho/q^\ell-C_de$.  If $y$ were a nonzero element of
$\psi[\mu]$ of valuation greater than $\varrho/q^\ell+C'_de$, with $C'_d$
large, then $y\notin\ker f$ and
$v(f(y))=v(y)+\sum_{0\ne z\in\ker f}v(z)>\varrho+C_de$, with $f(y)\ne0$ in
$\phi[\mu]$, contradicting Lemma~\ref{lem:small}.  Applying the existence
part of Lemma~\ref{lem:small} to $\psi$ bounds $\varrho_\psi$, and
\eqref{eq:rhom} for $\psi$, with $\ell\ge d$, bounds $m_\psi$.
\end{proof}

\begin{lemma}
\label{lem:transport}
$\End_{\overline E}(\psi)=A$.  At every observed coefficient level prime to
$\mu$, $\psi$ carries an invariant packet over $E$ for the same coefficient
data.
\end{lemma}

\begin{proof}
If $\alpha$ is an endomorphism of $\psi$, then $f\alpha g$ is an
endomorphism of $\phi$, so $f\alpha g=\phi_b$ with $b\in A$; multiplying by
$g$ on the left and cancelling $g$ on the right gives $\alpha\psi_\mu=\psi_b$.
On $\psi[\mu]$, free over $A/\mu A$, this forces $b\in\mu A$, and cancelling
$\psi_\mu$ gives $\alpha\in A$.  At a level prime to $\mu$, $g$ is an
isomorphism of division modules; transporting the basis through $g$, the
Galois action over $E$ is the restriction of the original one, and the
invariant coefficient line and the representation are unchanged.  The same
holds for jets, and for thick evaluations when $\mu$ is outside their fixed
centres.
\end{proof}

At reduced evaluations the observed prime degrees tend to infinity, so they
are eventually prime to any fixed $\mu$.  The local conclusions are:
\begin{equation}\label{eq:threefacts}
\begin{array}{ll}
  \text{auxiliary different}&o(b_w)\quad(b_w\to\infty),\\[1mm]
  \text{deflated pole}&m_\psi/b_w\le C_Rq^{-d}m/b_w+o(1),\\[1mm]
  \text{reverse coefficients}&v(f_i)\ge(1-1/q)\varrho-O_d(e)\quad(i<\ell).
\end{array}
\end{equation}
The constant $C_R$ does not depend on $d$.  The height of $\psi$ may be
$O_d(H+1)$; this affects only the polynomial losses of the detectors, which
Proposition~\ref{prop:amplified} removes, not its constant $C_0$.

\section{Two systems and the stabilizer of their relations}
\label{sec:two}

Sections~\ref{sec:two}--\ref{sec:contact} prove that the different of $F$
is $o(H)$.  We first prove a comparison statement at a selected sequence of
places, which is applied both to the original systems and to their
deflations.

Let $\psi$ be a normalized system over a numerical extension $E$ of bounded
degree (the bound may depend on a fixed auxiliary degree), let $\gamma$ be an
isometric embedding of the completion of $E$ at the selected place into the
local algebraic closure, fixing the constants and $K$, and put
$\psi'=\gamma\psi$, with the same coefficient data and frame and the
conjugate packet $P'=\gamma P$.  Suppose that for a real $a>0$, in scaled
valuations,
\begin{equation}\label{eq:contact}
  \nu(\gamma y-y)\ge a\quad(y\in\cO_E),\qquad
  \nu(\gamma y-y)\ge\nu(y)+a\quad(y\ne0),
\end{equation}
the second up to errors tending to zero when the scale tends to infinity;
in the case of bounded scale we use only the first, for integral entries.
Assume that both systems have normalized pole size at most $\pole$.  We
shall prove that $\psi'=\psi$ when $\pole$ is small compared with $a$, with
constants independent of the heights of the systems.

\subsection{Two estimates on the relation space}

In the thick case put $H_n^*=\lfloor N_n/2\rfloor$ and
$Q_n^*=\lfloor H_n^*/2\rfloor=\lfloor N_n/4\rfloor$.
Let $W\subseteq V\otimes V$ be the relation space of $(P,P')$
at length $H_n^*$ and $W_\Delta\subseteq V\otimes V$ that of
$(P,P)$ at length $Q_n^*$.  In the reduced case take both spaces
at the full evaluation.
We write $z=(z_{ij})$ for the
coordinates of an element of $V\otimes V$ in the basis $e_i\otimes e_j$, and
$\Omega$ for an algebraic closure of $\cC(Z)$ with an extension of the
Gauss valuation; $k_c=\overline{F_c(Z)}\subseteq\Omega$ is trivially
valued.

\begin{lemma}
\label{lem:neardiag}
For every $y_0$ in the orbit $\Pi x$ over the trivially valued field
$k_c=\overline{F_c(Z)}$, with a representative of valuation zero, there is
$z_0$ in $W$ over $\overline{\cC(Z)}$ with $\nu(y_0\otimes y_0-z_0)\ge a-C\pole$.
Every integral element $z$ of $W$ over $\overline{\cC(Z)}$ satisfies
\begin{equation}\label{eq:alt}
  \nu(z_{ij}-z_{ji})\ge a-C\pole ;
\end{equation}
no division by $2$ is involved.
\end{lemma}

\begin{proof}
We prove both assertions with $C=2C_0$, where $C_0$ is the constant of
Proposition~\ref{prop:amplified}.

\emph{Step 1: integral inputs.}  Let $(e'_1,\dots,e'_b)$ be a basis of the
numerical subspace of $P$ over the completion $E_w$ chosen by a
maximal-minor pivot: its matrix has an identity minor and integral entries.
Then every integral vector of $P$ over a valued extension of $E_w$ is a
combination of the $e'_i$ with integral coefficients, namely its pivot
coordinates.  Since $\gamma$ is isometric, $(\gamma e'_i)$ is such a basis
of $P'$.  It therefore suffices to prove the estimates below for inputs in
these bases, and they then hold for all integral inputs by
multilinearity.

\emph{Step 2: the alternating estimate.}  For $y,z\in P$ the
coefficient-algebra wedge $y\wedge z$, with coordinates
$y_iz_j-y_jz_i\in E\otimes B$, vanishes, because $P$ is free of rank one:
$y=hp$, $z=h'p$.  For integral $y,z\in P$ over $E_w$,
\[
  y\wedge\gamma z=y\wedge(\gamma z-z),
\]
and every numerical coefficient $c$ of $z$ is integral, so
$\nu(\gamma c-c)\ge a$ by \eqref{eq:contact}; hence $\nu(y\wedge\gamma
z)\ge a$.  By Step~1, the alternating rows
$f_{ij}(Y,Y')=Y_iY'_j-Y_jY'_i$, which are bilinear rows of degree $0$,
take values of valuation at least $a$ on all normalized inputs of
$P\times P'$.  Apply Proposition~\ref{prop:amplified} to this pair with full
inputs and full tested output.  In the thick case
$H_n^*\le\lceil N_n/2\rceil$, so this gives the estimate on
precisely the mixed space $W$ fixed above.  Both pole sizes are
at most $\pole$, whence $\nu(f_{ij}|_W)\ge a-2C_0\pole$.
An
integral $z\in W\otimes\Omega$ is an integral combination of a
maximal-minor normalized basis of $W$ (its pivot coordinates are its
coefficients), so $\nu(f_{ij}(z))\ge a-2C_0\pole$, and
$f_{ij}(z)=z_{ij}-z_{ji}$.  This is \eqref{eq:alt}.

\emph{Step 3: the reverse estimate.}  Let $F_0\in W^\perp$ have
$\nuG(F_0)=0$.  By property~(1) of the relation space in
Section~\ref{sec:typical}, multiply by a common denominator and
then a nonzero localization multiplier.  Their product $c$ gives a
polynomial bilinear row $f=cF_0$ of fixed degree vanishing on
$P\times P'$ at the retained mixed length, namely modulo
$u^{H_n^*}$ in the thick case, for $\cU$-almost all $n$.
Divide $c$ by a numerical coefficient of least valuation so that
$\nuG(c)=\nuG(f)=0$.  For integral full-length inputs $y,z\in P$
over $E_w$, the identity
\[
 f(y,z)=f(y,z-\gamma z)
\]
holds through this output length because $f(y,\gamma z)=0$ there.
The right side has valuation at least $a$ through that length by
\eqref{eq:contact}, since evaluation of the coefficients of $f$
at a constant point does not lower their Gauss minimum.  By Step~1
the bound holds on all normalized inputs of $P\times P$.

Apply Proposition~\ref{prop:amplified} to $(P,P)$ with full inputs
and, in the thick case, tested output $H_n^*$.  Since
$Q_n^*\le\lceil H_n^*/2\rceil$, we obtain
$\nu(f|_{W_\Delta})\ge a-2C_0\pole$.  In the reduced case both
applications use the full evaluation.  Lemma~\ref{lem:generic}
at this second retained length gives
$V_\Delta=\spann\{y\otimes y:y\in\Pi x\}\subseteq W_\Delta$.
Thus $y_0\otimes y_0$ belongs to $W_\Delta\otimes\Omega$ and is
integral, so $\nu(f(y_0\otimes y_0))\ge a-2C_0\pole$.
Since $\nuG(c)=0$, it follows that
\begin{equation}\label{eq:reverse}
  \nu\bigl(F_0(y_0\otimes y_0)\bigr)\ge\nuG(F_0)+a-2C_0\pole
  \qquad(F_0\in W^\perp),
\end{equation}
the general case following by scaling.

\emph{Step 4: linear algebra.}  Let $N=M^2$ and $d=\dim W$; if $d=N$ take
$z_0=y_0\otimes y_0$.  Otherwise let $\Phi$ be the $(N-d)\times N$ matrix
of a basis of $W^\perp$ in the coordinates $z_{ij}$, choose a set $J$ of
columns with $\nuG(\det\Phi_J)$ minimal among the maximal minors, and
replace $\Phi$ by $\Phi_J^{-1}\Phi$.  Its rows $F_1,\dots,F_{N-d}$ are
again a basis of $W^\perp$, $\Phi_J$ is the identity, and every entry of
$\Phi$ is, by Cramer's rule, a quotient of two maximal minors of the
original matrix, so $\nuG(F_k)=0$ for all $k$.  Write
$J=\{j_1,\dots,j_{N-d}\}$, let $\epsilon_k=F_k(y_0\otimes y_0)$, which has
$\nu(\epsilon_k)\ge a-2C_0\pole$ by \eqref{eq:reverse}, and put
\[
  z_0=y_0\otimes y_0-\sum_k\epsilon_k\,e_{j_k},
\]
where $e_{j_k}$ is the basis vector of $V\otimes V$ of index $j_k$.  Then
$F_l(z_0)=\epsilon_l-\sum_k\epsilon_k F_l(e_{j_k})=\epsilon_l-\epsilon_l=0$
for all $l$, so $z_0\in W\otimes\Omega$, and $\nu(y_0\otimes
y_0-z_0)=\min_k\nu(\epsilon_k)\ge a-2C_0\pole$.
\end{proof}

Only the inclusion of the orbit tensors is used at the shorter
length.  Both conclusions concern the original mixed space $W$.
In each application the fractions are fixed before amplification,
so the two polynomial losses disappear separately and the same
$C=2C_0$ suffices.

\subsection{A near-diagonal subgroup}

With $\Omega$ and $k_c$ as in Lemma~\ref{lem:neardiag}, put
$\cS=\Stab_{\Pi\times\Pi}(W)$; its projections are surjective by
Lemma~\ref{lem:generic}.  Let $g\in\Pi(k_c)$ and $h\in\Pi(\Omega)$ with
$(g,h)\in\cS(\Omega)$, and scale $\beta(h)$ to have entry minimum zero.
Applying $\beta(g)\otimes\beta(h)$, an integral operator preserving $W$, to
the approximation of Lemma~\ref{lem:neardiag} and using \eqref{eq:alt},
\begin{equation}\label{eq:wedgeL}
  \nu\bigl(y_0\wedge\beta(g)^{-1}\beta(h)y_0\bigr)\ge a-C'\pole
  \qquad(y_0\in\Pi x(k_c)).
\end{equation}
The matrices $L$ with $y_0\wedge Ly_0=0$ for all orbit points are the
scalars: $L$ has finitely many eigenspaces, the orbit is irreducible since
$\Pi$ is connected, so an orbit contained in their union lies in one of
them, and it spans $V$.  Finitely many of these linear equations over $k_c$
suffice, and elimination over the trivially valued $k_c$ shows that
$\beta(g)$ and $\beta(h)$ are projectively congruent to precision $a-C'\pole$.
A projective matrix is congruent to the identity to precision $t>0$ if it
has a representative $I+E$ with $\nu(E)\ge t$.

\begin{lemma}
\label{lem:projection}
There is $c_\beta>0$, depending only on the representation, such that if
$a-C'\pole>0$ then the active components satisfy
$h_{\rm act}\equiv g_{\rm act}$ in $\PGL_r$ to precision $c_\beta(a-C'\pole)$.
\end{lemma}

\begin{proof}
Let $H_1$ be the image of $\Pi$ in $\PGL(V)\times\PGL_r$ under the
projectivized representation and the active projection.  The first
projection of $H_1$ is injective on geometric points by
Lemma~\ref{lem:active}, so the corresponding extension of function fields is
purely inseparable of bounded exponent: for finitely many coordinate
functions of the second factor near the identity, common $p^b$-th powers are
rational functions of the first factor.  They can be taken regular near the
identity, by translating with a constant point of an open set where they are
regular and using the group law and bijectivity on geometric points.
Subtract their values at the identity.  Each is then a quotient of
polynomials over the trivially valued field with denominator a unit at the
identity and numerator vanishing there, so if the first coordinate is
congruent to the identity to precision $t$, these have valuation at least
$t$ and the second coordinates have valuation at least $t/p^b$.  Apply this
to $g^{-1}h$.
\end{proof}

\subsection{The graph is inner}

Assume $a-C'\pole>0$.  The active projection, in the second factor, of the
kernel of the first projection of $\cS$ is a normal subgroup of
$\PGL_r(\Omega)=\PSL_r(\Omega)$, which is simple (Lemma~\ref{lem:linear});
by Lemma~\ref{lem:projection} with $g=1$ all its elements are congruent to
the identity to positive precision, so it is not the whole group, hence it
is trivial.  The second active projection therefore induces a surjective
homomorphism on geometric points from the first $\Pi$ onto $\PGL_r$.  For a
product, the images of the two simple factors are commuting normal
subgroups, so only one is nontrivial, and Lemma~\ref{lem:projection} forces
it to be the corresponding active factor; for $J^1\PGL_r$ the additive
radical maps trivially, by normality and solvability.  We obtain an
automorphism $\alpha$ of $\PGL_r(\Omega)$ on geometric points with Zariski
closed graph, the image of an algebraic subgroup.

\begin{lemma}
\label{lem:rigid}
Let $r\ge3$ and let $\alpha$ be an automorphism of $\PGL_r(\Omega)$ with
Zariski closed graph such that $\alpha(g)\equiv g$ to precision $t>0$ for all
$g\in\PGL_r(k_c)$, where $k_c$ is a trivially valued algebraically closed
subfield containing $\Fbar$.  Then $\alpha(g)=DgD^{-1}$ for a
$D\in\PGL_r(\Omega)$ congruent to $1$ to precision $t$.
\end{lemma}

\begin{proof}
Let $T_0$ be the diagonal torus and $g_0$ a diagonal element over $\Fbar$
with distinct eigenvalues whose set is not invariant under multiplication
by a nontrivial scalar; its projective order is prime to $p$ and its
projective centralizer is $T_0$.  A representative of $\alpha(g_0)$ close
to $g_0$, normalized by a scalar near $1$ (which exists by the simple-root
property of prime-to-$p$ roots), has finite order prime to $p$, so its
eigenvalues are roots of unity equal by reduction to those of $g_0$; its
spectral projectors are polynomials in it with unit eigenvalue differences
in the denominators, and give an eigenbasis congruent to the standard basis
to precision $t$.  Conjugating by this basis change we may assume
$\alpha(g_0)=g_0$, so $\alpha(T_0)=T_0$.  The torsion points of $T_0$ over
$\Fbar$ have ratios that are roots of unity congruent to their images,
hence equal; they are Zariski dense in $T_0$, and the fixed set of $\alpha$
is closed because its graph is, so $\alpha$ fixes $T_0$ pointwise.

For $i\ne j$ let $u_{ij}(x)=I+xE_{ij}$.  Then $\alpha(u_{ij}(x))$ centralizes
the subtorus of $T_0$ on which the $i$-th and $j$-th entries coincide, so it
is a matrix with a block in the rows and columns $i,j$ and diagonal entries
elsewhere; since $r\ge3$ we may normalize one diagonal entry outside the
block to $1$.  Conjugation by $T_0$, which $\alpha$ fixes, shows that for
$x\ne0$ the block is $\begin{pmatrix}a&bx\\ c/x&d\end{pmatrix}$ with $a,b,c,d$
and the outside entries independent of $x$, and $b\equiv1$ to precision $t$.
The relation $u_{ij}(x)u_{ij}(y)=u_{ij}(x+y)$ for nonzero $x,y,x+y$ gives
$a=a^2+bc\,x/y$, so $c=0$, and the diagonal entries are nonzero idempotents,
hence $1$.  Thus $\alpha(u_{ij}(x))=u_{ij}(b_{ij}x)$.  The commutator
relations for three distinct indices give $b_{ik}=b_{ij}b_{jk}$ and
$b_{ji}=b_{ij}^{-1}$, so $b_{ij}=d_i/d_j$ with $d_i\equiv1$; conjugation by
$\diag(d_i)$ realizes $\alpha$ on all root groups, which generate.  Undo the
first conjugation.
\end{proof}

Applying Lemma~\ref{lem:rigid} with $t=c_\beta(a-C'\pole)$ gives a unique
$D\in\PGL_r(\Omega)$ with
\begin{equation}\label{eq:Dgraph}
  h_{\rm act}=Dg_{\rm act}D^{-1}\quad((g,h)\in\cS),\qquad
  D\equiv1\ \text{to precision }c_\beta(a-C'\pole),
\end{equation}
unique because $\PGL_r$ has trivial centre.  Equation \eqref{eq:Wfrob}
transports $\cS$ to its $\sigma$-transform by conjugation in the two
factors, so
\begin{equation}\label{eq:Dfrob}
  \sigma D=B_{\psi',s}\,D\,B_{\psi,s}^{-1}\qquad\text{projectively},
\end{equation}
all matrices being on the single active coefficient curve, pulled back by
its map.  Being unique, $D$ is fixed by $\Aut(\Omega/\cC(Z))$, so its
projective coordinates lie in $\cC(Z)^{\rm perf}$.

\section{Descent and comparison of kernels}
\label{sec:descent}

\subsection{Horizontal rigidity}

\begin{lemma}
\label{lem:horizontal}
Let $\psi$ be a limiting system with endomorphism ring $A$, let $Y$ be a
geometrically integral variety over a finite extension of $\Fq$ with a
dominant map to the coefficient curve, let $\sigma_0$ be a numerical
Frobenius fixing that constant field, and let $B_0$ be the corresponding
Frobenius matrix of $\psi$ pulled back to $Y$.  A projective matrix $L$ over
$\cC(Y)^{\rm perf}$ with $\sigma_0L=B_0LB_0^{-1}$ is the identity, and an
element of $\fpgl_r$ satisfying the corresponding adjoint equation is zero.
\end{lemma}

\begin{proof}
The finitely many coefficients involved, including fixed-order roots needed
to represent $L$, lie in a finitely generated field, over which
Fact~\ref{fact:PR} applies to $\psi$.  Specialize $Y$ at constant points
giving coefficient primes of arbitrarily large degree, avoiding the
denominators and, if the assertion fails, keeping a nonidentity (or
nonzero) coordinate of $L$; this is possible as in
Lemma~\ref{lem:generic}, a fixed purely inseparable root being harmless
because the constant field closure is perfect.  Iterating around the
constant orbit and conjugating by the fundamental matrix, the specialized
matrix becomes a matrix over the algebraic constants, so it commutes with
the geometric Galois image, which contains $\SL_r$ of the large residue
field.  The projective centralizer of that group is trivial and its
invariants in $\fpgl_r$ are zero (commute with the elementary root groups),
a contradiction.
\end{proof}

\subsection{Descent to the coefficient curve}

Let $L_0=\cC(X)$.  We first show $D\in\PGL_r(L_0^{\rm perf})$.  Consider the
components, over the generic coefficient point, of the fibre product of $Z$
with itself over $X$ via the active map; after a finite constant extension
they may be taken geometrically integral, and each of the two maps to $Z$ is
dominant on the relevant components.  Both pullbacks of $D$ satisfy
\eqref{eq:Dfrob} for the same two systems (after an iterate of $\sigma$ that
fixes the component), so their ratio is a horizontal automorphism of one
system and is the identity by Lemma~\ref{lem:horizontal}.  Normalize a
nonzero projective entry and let $d$ be another coordinate of $D$; for some
$p$-power, $d^{p^{a'}}\in L=\cC(Z)$, and $d^{p^{a'}}\otimes1-1\otimes
d^{p^{a'}}$ in $L\otimes_{L_0}L$ vanishes on every reduced generic component,
so it is nilpotent, and a further $p$-power makes it zero.  The equalizer
of the two maps $L\to L\otimes_{L_0}L$ is $L_0$ (extend $1$ to an
$L_0$-basis of $L$), so a power of $d$ lies in $L_0$.

If $D$ is defined over $L_0^{1/p^b}$ with $b>0$ minimal, let $\partial$ be
the $\cC$-derivation of $L_0^{1/p^b}$ with parameter $t^{1/p^b}$; its kernel
is $L_0^{1/p^{b-1}}$, it commutes with $\sigma$, and it kills the entries of
$B_{\psi,s}$ and $B_{\psi',s}$, which lie in $L_0$.  Differentiating
\eqref{eq:Dfrob},
\begin{equation}\label{eq:Lieeq}
  \sigma(D^{-1}\partial D)=\operatorname{Ad}(B_{\psi,s})(D^{-1}\partial D)
  \pmod{\text{scalars}},
\end{equation}
so $D^{-1}\partial D$ is a scalar by Lemma~\ref{lem:horizontal}, all
projective coordinate ratios of $D$ are killed by $\partial$, and $b$ was not
minimal.  Hence $D\in\PGL_r(\cC(X))$.  The map $L\mapsto
B_{\psi',q}^{-1}\sigma_q(L)B_{\psi,q}$ has $(\log_qs)$-th power fixing $D$;
the transform of $D$ is another fixed point of that power, the ratio is
horizontal and hence trivial, and
\begin{equation}\label{eq:Dq}
  \sigma_qD\,B_{\psi,q}=B_{\psi',q}\,D\qquad\text{projectively}.
\end{equation}
The congruence in \eqref{eq:Dgraph} persists, since pullback by the
nonconstant coefficient map is isometric for the Gauss valuation.

\subsection{Linearization on the complete coefficient curve}
\label{subsec:linearization}

Choose a rational matrix lift $\tilde D$, so that
\begin{equation}\label{eq:lift}
  \sigma_q\tilde D\,B_{\psi,q}=c\,B_{\psi',q}\,\tilde D,\qquad c\in\cC(X)^\times .
\end{equation}
Regard $\tilde D$ as a rational morphism of the rank-$r$ coefficient bundles of
the two motives.  The local orders of its determinant at the geometric
finite coefficient points form a divisor $D_{\det}$ on the affine curve.
The linearized $q$-Frobenius of each motive has cokernel the single
numerical characteristic point with multiplicity one (its determinant is a
sign times $t-\theta$, and the quotient of the motive by the image of
$\tau$ is the linear coefficient, on which $a$ acts by its value).  Taking
determinant orders in \eqref{eq:lift},
\begin{equation}\label{eq:divc}
  (\sigma_q-1)D_{\det}=r\,\divv_{\rm aff}(c).
\end{equation}
Telescoping over each $\sigma_q$-orbit of affine geometric points, the sum
of the orders of $c$ on each such orbit is zero.  The geometric points over
$\infty$ form one orbit, even when $\deg\infty>1$, and since $\divv(c)$ has
degree zero on the complete curve, its sum there is zero too.  A finitely
supported integer function with sum zero on an orbit of a permutation is of
the form $f-f\circ\sigma^{-1}$ with $f$ finitely supported, so there is an
integral divisor $\mathfrak d_1$ on the complete curve with
\begin{equation}\label{eq:D1}
  \divv(c)=(\sigma_q-1)\mathfrak d_1;
\end{equation}
no divisor class has been divided by $r$.  Let $\mathfrak d_2$ be an effective
$\sigma_q$-invariant divisor of positive degree (the points over $\infty$).
For large $n$, $\mathcal L(\mathfrak d_1+n\mathfrak d_2)$ is a nonzero finite-dimensional
$\cC$-vector space, preserved by the invertible $q$-semilinear map
\begin{equation}\label{eq:semilinear}
  z\longmapsto c\,\sigma_qz .
\end{equation}
Such a map has a nonzero fixed vector: in coordinates it is $v\mapsto
A_1v^{[q]}$ with $A_1$ invertible, and the equations
$v_i^q-\sum_j(A_1^{-1})_{ij}v_j=0$ define an algebra of dimension
$q^{n'}$, $n'=\dim\mathcal L(\mathfrak d_1+n\mathfrak d_2)$ (the
leading monomials $v_i^q$ are coprime) with invertible Jacobian $-A_1^{-1}$,
hence $q^{n'}$ distinct solutions.
Multiplying $\tilde D$ by a nonzero fixed vector
$z$ replaces $c$ by $c\,\sigma_q(z)/z=1$.  The new matrix $D_1^o$ is a
rational horizontal morphism.  It becomes regular on the affine curve after
multiplication by a nonzero element of $\Fq[t]$: away from the numerical
characteristic point the Frobenius matrices are local isomorphisms, so the
least entry order propagates unchanged along orbits, except across the
arrow through that point; every nonconstant orbit is infinite with generic
order zero, so poles can occur only on finitely many constant-field orbits,
and a power of the product of their minimal polynomials in $t$, fixed by
$\sigma_q$, clears them.  Thus $D$ has a rational lift that is a regular
horizontal morphism on the affine coefficient curve, for every $A$ and for
$\infty$ of any degree.

\subsection{A coefficient-field scalar}
\label{subsec:scalar}

In this subsection and the next, $\nuG$ is the Gauss valuation on
$\cC(t)$, and on its finite extensions, in the normalized limiting
valuation, and $C_P$ is a constant, depending only on the fixed data and
the frames, such that for $\chi\in\{\psi,\psi'\}$
\begin{equation}\label{eq:CP}
  \nuG(P_\chi),\ \nuG(P_\chi^{-1}),\ \nuG(A_\chi),\ \nuG(A_\chi^{-1})\ge
  -C_P\pole ;
\end{equation}
it exists by \eqref{eq:splitting} and the remarks after it, by
Lemma~\ref{lem:phia} and by $e_w/b_w\to0$.

Let $B(t)$ be the matrix of the regular horizontal morphism $D_1^o$ in the
rank-$R$ polynomial frames $1,\tau,\dots,\tau^{R-1}$ of the two motives
restricted to $A_0$.  In the row convention, $v\mapsto vB$ maps the motive
of $\psi'$ to that of $\psi$; it has polynomial entries over $\cC$, and
horizontality and $A$-linearity say
\begin{equation}\label{eq:Bpoly}
  \sigma_qB\,A_\psi=A_{\psi'}B,\qquad C_a(\psi')B=BC_a(\psi)\quad(a\in A).
\end{equation}
Taking determinants in the first identity, $\det A_\psi=\det A_{\psi'}$ is a
sign times $t-\theta$, so $\det B$ is fixed by $\sigma_q$:
$\det B\in\Fq[t]\smallsetminus\{0\}$.  The morphism comes from an additive
polynomial $\upsilon$ with
\begin{equation}\label{eq:u}
  \upsilon\psi_a=\psi'_a\upsilon :
\end{equation}
the image of the element $1$ of the motive of $\psi'$ is an element
$\upsilon$ of the motive $\cC\{\tau\}$ of $\psi$, horizontality says that the
image of $m$ is $m\upsilon$, and $A$-linearity, $(m\psi'_a)\upsilon=m\upsilon\psi_a$, is
\eqref{eq:u}.  For $c\in\cC(X)$ let $C_c(\psi)$ be its action on the
generic polynomial-restriction fibre of the motive of $\psi$; since $\tau$
is $\sigma_q$-semilinear for the numerical scalars and commutes with the
action of $A$,
\begin{equation}\label{eq:Cc}
  \sigma_q\bigl(C_c(\psi)\bigr)A_\psi=A_\psi C_{\sigma_qc}(\psi).
\end{equation}

\emph{Closeness of the two frames.}  The splitting matrices
\eqref{eq:splitting} of the two systems satisfy
\begin{equation}\label{eq:Pclose}
  \nuG(P_{\psi'}-P_\psi)\ge a-C_P\pole,\qquad
  \nuG(A_{\psi'}-A_\psi)\ge a-C_P\pole .
\end{equation}
Indeed $S$, the functions $a_i^\dagger$ and $t$ are fixed by $\gamma$, and
$C_{a_i}(\psi')=\gamma(C_{a_i}(\psi))$ entrywise on numerical
coefficients, so $P_{\psi'}=\gamma(P_\psi)$ and $A_{\psi'}=\gamma(A_\psi)$
($\gamma$ fixes $\theta\in K$).  Each numerical coefficient $y$ of an entry
of $P_\psi$ or $A_\psi$ has $\nu(y)\ge-C_P\pole$, so
$\nu(\gamma y-y)\ge a-C_P\pole$ by the second inequality in
\eqref{eq:contact}; in the bounded-scale integral case these coefficients
are integral and the first inequality gives $\ge a$.

\emph{The form of $D_1^o$.}  Put $t_0=c_\beta(a-C'\pole)$, the precision in
\eqref{eq:Dgraph}, which persists after the descent to $\cC(X)$ (see the
remark after \eqref{eq:Dq}) and is not changed by the scalar
multiplications of Section~\ref{subsec:linearization}.  So the projective class of
$D_1^o$ has a representative $I+E$ with $\nu(E)\ge t_0$, over an extension
of $\cC(X)$, and $D_1^o=\lambda(I+E)$ for a scalar $\lambda$.  Let $c_0$ be
the upper left entry of $D_1^o$, so $c_0=\lambda(1+E_{11})$ lies in
$\cC(X)^\times$; then
\begin{equation}\label{eq:D1form}
  D_1^o=c_0(I+E_0),\qquad E_0=(1+E_{11})^{-1}(E-E_{11}I),\qquad
  \nuG(E_0)\ge t_0,
\end{equation}
and $E_0=D_1^o/c_0-I$ has entries in $\cC(X)$.

\emph{The splitting.}  The rank-$r$ frames of the coefficient bundles used
in Sections~\ref{sec:two}--\ref{sec:descent} are those of
Lemma~\ref{lem:frames}: at the generic coefficient point $x_j$ over $t$,
the fibre of the motive of $\chi$ is the row space of $\pi_{x_j}(\chi)$,
with basis the rows of $S\pi_{x_j}(\chi)$, and the matrix of the morphism in
these bases is the image $D_1^o(x_j)$ of $D_1^o$ under the embedding of
$\cC(X)$ given by $x_j$.  A row vector $v$ of the motive of $\psi'$ over the
splitting field is $v=\sum_jc_jS\pi_{x_j}(\psi')=[c_1,\dots,c_{d_A}]P_{\psi'}$
with $c_j=v\pi_{x_j}(\psi')\varsigma_j$, and the morphism maps its
$x_j$-component to the $x_j$-component, by \eqref{eq:Bpoly} and
\eqref{eq:idempotent}.  Hence $vB=\sum_jc_jD_1^o(x_j)S\pi_{x_j}(\psi)$ for
all $c_j$, that is, with $c_{0,j}=c_0(x_j)$ and $E_{0,j}=E_0(x_j)$,
\begin{equation}\label{eq:Bsplit}
  P_{\psi'}B=\diag_j\bigl(c_{0,j}(I+E_{0,j})\bigr)P_\psi .
\end{equation}
The embeddings $x_j$ are isometric for $\nuG$ (end of
Section~\ref{subsec:frames}), so all $c_{0,j}$ have the Gauss valuation of
$c_0$ and $\nuG(E_{0,j})\ge t_0$.

\emph{Size of the scalar.}  Taking determinants in \eqref{eq:Bsplit},
\[
  \det P_{\psi'}\cdot\det B=\prod_jc_{0,j}^r\det(I+E_{0,j})\cdot\det P_\psi .
\]
Here $\nuG(\det B)=0$ because $\det B\in\Fq[t]\smallsetminus\{0\}$,
$\nuG(\det(I+E_{0,j}))=0$ because $t_0>0$, and
$|\nuG(\det P_\chi)|\le RC_P\pole$ by \eqref{eq:CP}.  Hence
$rd_A\nuG(c_0)=\nuG(\det P_{\psi'})-\nuG(\det P_\psi)$ and
\begin{equation}\label{eq:c0size}
  |\nuG(c_0)|\le 2C_P\pole,\qquad
  \nuG(B),\ \nuG(B^{-1})\ge-4C_P\pole,
\end{equation}
the second from $B=P_{\psi'}^{-1}\diag_j(c_{0,j}(I+E_{0,j}))P_\psi$ and its
inverse, using that $(I+E_{0,j})^{-1}=\sum_k(-E_{0,j})^k$ is integral.  No
scalar assertion on the whole rank-$R$ frame is made.

\emph{Approximation by the action of $c_0$.}  The action of $c_0$ on the
generic fibre is $C_{c_0}(\psi)=P_\psi^{-1}\diag_j(c_{0,j}I_r)P_\psi$.  Write
$P_{\psi'}^{-1}=P_\psi^{-1}+P_{\psi'}^{-1}(P_\psi-P_{\psi'})P_\psi^{-1}$, whose
second term has Gauss valuation at least $a-3C_P\pole$ by \eqref{eq:CP} and
\eqref{eq:Pclose}.  Then
\[
  B-C_{c_0}(\psi)=P_\psi^{-1}\diag_j(c_{0,j}E_{0,j})P_\psi+
  P_{\psi'}^{-1}(P_\psi-P_{\psi'})P_\psi^{-1}
  \diag_j\bigl(c_{0,j}(I+E_{0,j})\bigr)P_\psi ,
\]
the first term having Gauss valuation at least $t_0-4C_P\pole$ and the
second at least $a-6C_P\pole$.  With $c_1=\min(1,c_\beta)$ and
$C_1=c_\beta C'+6C_P$,
\begin{equation}\label{eq:Bnear}
  \nuG\bigl(B-C_{c_0}(\psi)\bigr)\ge c_1a-C_1\pole ,
\end{equation}
with constants independent of $\upsilon$ and of its degree and height.

\emph{The scalar is almost Frobenius-invariant.}  By \eqref{eq:Bpoly} and
\eqref{eq:Cc},
\[
  \sigma_q\bigl(B-C_{c_0}(\psi)\bigr)A_\psi
  =(A_{\psi'}-A_\psi)B+A_\psi\bigl(B-C_{c_0}(\psi)\bigr)
  +A_\psi C_{c_0-\sigma_qc_0}(\psi).
\]
Assume $c_1a-C_1\pole\ge0$.  The left side has Gauss valuation at least
$q(c_1a-C_1\pole)-C_P\pole\ge c_1a-C_1\pole-C_P\pole$, the first term on the
right at least $a-5C_P\pole$ and the second at least $c_1a-C_1\pole-C_P\pole$;
hence, with $C_2=C_1+5C_P$,
\[
  \nuG\bigl(A_\psi C_{\sigma_qc_0-c_0}(\psi)\bigr)\ge c_1a-C_2\pole .
\]
Multiplying by $A_\psi^{-1}$ and conjugating by $P_\psi$, since
$C_c(\psi)=P_\psi^{-1}\diag_j(c(x_j)I_r)P_\psi$ and the $x_j$ are isometric,
we get with $C_3=C_2+3C_P$
\begin{equation}\label{eq:c0frob}
  \nuG(\sigma_qc_0-c_0)\ge c_1a-C_3\pole .
\end{equation}

\emph{The scalar lies in $k$.}  Suppose that $c_1a-C_3\pole>2C_P\pole$.
Since $\sigma_q$ multiplies Gauss valuations by $q$, a value
$\nu=\nuG(c_0)\ne0$ would give $\nuG(\sigma_qc_0-c_0)=\min(q\nu,\nu)$, which
is negative if $\nu<0$ and equal to $\nu\le2C_P\pole$ if $\nu>0$; both
contradict \eqref{eq:c0frob} and \eqref{eq:c0size}.  So $\nuG(c_0)=0$.  The
residue of $c_0$ in the residue field $\kappa_\nu(X)$ of the Gauss
valuation, where $\kappa_\nu$ is the residue field of $(\cC,\nu)$, is
fixed by numerical $q$-Frobenius.  The fixed field of that action is
$k=\Fq(X)$: writing an element in a basis of $k/\Fq(t)$ with coefficients
in $\kappa_\nu(t)$, each coefficient is fixed, and a fixed rational
function $P/Q$ with $P,Q$ coprime and $Q$ monic has $\sigma_qP=P$ and
$\sigma_qQ=Q$, so its coefficients lie in the fixed field $\Fq$ of
$x\mapsto x^q$ on $\kappa_\nu$.  Let $c_*\in k^\times$ be this residue,
viewed in $\cC(X)$.  Then $\nu'=\nuG(c_0-c_*)>0$, and as $\sigma_qc_*=c_*$,
$\nuG(\sigma_q(c_0-c_*)-(c_0-c_*))=\min(q\nu',\nu')=\nu'$; by
\eqref{eq:c0frob}, $\nuG(c_0-c_*)\ge c_1a-C_3\pole$.  Therefore, using
\eqref{eq:Bnear} and $C_{c_0}-C_{c_*}=C_{c_0-c_*}$, with $C_4=C_3+2C_P$,
\[
  \nuG\bigl(B-C_{c_*}(\psi)\bigr)\ge c_1a-C_4\pole .
\]
Since $A$ is the integral closure of $\Fq[t]$ in $k$, there is
$0\ne b\in\Fq[t]$ with $a_*=bc_*\in A$, and as $\nuG(b)=0$ and
$C_{a_*}(\psi)=b\,C_{c_*}(\psi)$,
\begin{equation}\label{eq:bB}
  \nuG\bigl(bB-C_{a_*}(\psi)\bigr)\ge c_1a-C_4\pole .
\end{equation}
The scalar lives in the coefficient field $k$, not in the rank-$R$ matrix
algebra; this distinction is what makes the argument work for every $A$.

\subsection{Equality of kernels}

\begin{lemma}
\label{lem:radii}
For $\chi\in\{\psi,\psi'\}$ and every nonzero $d_0\in\Fq[t]$, every nonzero
$d_0$-torsion point $z$ of $\chi$ over the limiting field satisfies
$-C_{\rm rad}\pole\le\nu(z)\le C_{\rm rad}\pole$, with $C_{\rm rad}$ independent of $d_0$.
\end{lemma}

\begin{proof}
Every nonzero $d_0(\theta)$ has valuation zero in the limit: it is a
product of factors $\theta-\xi$ with $\xi\in\Fbar$, which have
$\nu^+(\theta-\xi)=0$ by (S1), and $\nu(\theta)\ge-\lim e_w/b_w=0$.  After
scaling $\chi$ by an element of valuation $\varrho_\chi$ the $T$-polynomial
is integral, so the $d_0$-polynomial is integral with linear coefficient
$d_0(\theta)$ of valuation $0$; at an input of positive valuation the linear
term is then strictly dominant, so a nonzero root cannot have positive
scaled valuation.  Hence $\nu(z)\le\varrho_\chi\le\pole/(q-1)$ by
\eqref{eq:rhom}.  For the lower bound, let $\nu(z)<0$ and
$\nu(z)<-\max_{1\le i<R}(-\nu(g_i(\chi)))^+/(q^R-q^i)$.  Then in $\chi_T(z)$
the term $z^{q^R}$ has valuation $q^R\nu(z)$, strictly smaller than that of
every $g_i(\chi)z^{q^i}$ and than that of $\theta z$, whose valuation is at
least $\nu(z)$; so $\nu(\chi_T(z))=q^R\nu(z)$, and inductively
$\nu(\chi_{T^j}(z))=q^{Rj}\nu(z)$, strictly decreasing in $j$.  In
$\chi_{d_0}(z)=\sum_jc_j\chi_{T^j}(z)$, with $c_j\in\Fq$ and the top
coefficient $1$ (we may take $d_0$ monic, as $\chi[d_0]$ is unchanged by a
constant factor), the top term has strictly smallest valuation, so
$\chi_{d_0}(z)\ne0$.  Hence every nonzero root has
$\nu(z)\ge-\pole/(q^R-q^{R-1})$, since $(-\nu(g_i))^+\le\pole$.  Take
$C_{\rm rad}=1/(q-1)$.
\end{proof}

Let $\upsilon_b=\upsilon\psi_b$; its matrix is $bB$, since $\psi_b$ acts on the
motive of $\psi$ through the scalar $b(t)$, and it intertwines $\psi$ and
$\psi'$ by \eqref{eq:u}.  Both $\ker\upsilon_b$ and $\ker\psi_{a_*}$ are
killed by a common nonzero $d_0\in\Fq[t]$: for $\psi_{a_*}$, choose
$0\ne d_1\in\Fq[t]$ with $d_1a_*^{-1}\in A$, so that $\ker\psi_{a_*}\subseteq
\ker\psi_{d_1}$; for $\upsilon_b$, the image of the map $v\mapsto v\,bB$ of
polynomial modules contains $(\det bB)$ times the motive of $\psi$, because
$v=w\adj(bB)$ is mapped to $(\det bB)w$, so the element $\psi_{\det bB}$ is of
the form $m\upsilon_b$, and $\ker\upsilon_b\subseteq\ker\psi_{\det bB}$.  Take
$d_0=d_1\det(bB)$.

For $z\in\psi[d_0]$ the first row of the matrix in \eqref{eq:bB} evaluates
to $\upsilon_b(z)-\psi_{a_*}(z)$: the first row of $bB$ is $\upsilon_b$ and that
of $C_{a_*}(\psi)$ is $\psi_{a_*}$, written in the frame, and a term $ct^j$
in the column of $\tau^i$ stands for $c\,\tau^i\psi_{T^j}$, which evaluates
to $c\,\psi_{T^j}(z)^{q^i}$, with $\psi_{T^j}(z)\in\psi[d_0]$.  By
Lemma~\ref{lem:radii} and $i<R$, each such term has valuation at least
$c_1a-C_4\pole-q^{R-1}C_{\rm rad}\pole$, so with $C_5=C_4+q^{R-1}C_{\rm rad}$
\begin{equation}\label{eq:kerdiff}
  \nu\bigl(\upsilon_b(z)-\psi_{a_*}(z)\bigr)\ge c_1a-C_5\pole ,
\end{equation}
with a constant independent of the number of terms.  Suppose
$c_1a-C_5\pole>C_{\rm rad}\pole$.  For $z\in\ker\psi_{a_*}$ the term $\upsilon_b(z)$
lies in $\psi'[d_0]$; if it were nonzero, Lemma~\ref{lem:radii} for $\psi'$
would give $\nu(\upsilon_b(z))\le C_{\rm rad}\pole$, contradicting
\eqref{eq:kerdiff}.  For $z\in\ker\upsilon_b$ the term $\psi_{a_*}(z)$ lies in
$\psi[d_0]$, and the same argument applies.  Hence
$\ker\upsilon_b=\ker\psi_{a_*}$.  Nonzero morphisms are separable in generic
characteristic (compare lowest terms with $\psi_T$), and an additive
separable polynomial is determined up to a scalar by its kernel, so
$\upsilon_b=\xi\psi_{a_*}$.  Comparing top coefficients in
$\upsilon_b\psi_T=\psi'_T\upsilon_b$ and in $\psi_{a_*}\psi_T=\psi_T\psi_{a_*}$,
with $\psi_T,\psi'_T$ monic, gives $\xi^{q^R-1}=1$.  In the row convention
\[
  bB=\diag(\xi,\xi^q,\dots,\xi^{q^{R-1}})\,C_{a_*}(\psi),
\]
because the row $\tau^i$ is mapped to $\tau^i\xi\psi_{a_*}=\xi^{q^i}\tau^i\psi_{a_*}$.
If $\xi\ne1$, all the differences $\xi^{q^i}-1$ are nonzero constants, of
valuation $0$, so $\nuG(bB-C_{a_*}(\psi))=\nuG(C_{a_*}(\psi))$; but
$\det C_{a_*}(\psi)=\mathrm{Norm}_{k/\Fq(t)}(a_*)^r\in\Fq[t]\smallsetminus\{0\}$
has Gauss valuation $0$, so $\nuG(C_{a_*}(\psi))\le0$, contradicting
\eqref{eq:bB} once $c_1a-C_4\pole>0$.  So $\xi=1$ and $\upsilon\psi_b=\psi_{a_*}$.
For every $a\in A$, \eqref{eq:u} gives
$\psi_{a_*}\psi_a=\upsilon\psi_b\psi_a=\upsilon\psi_a\psi_b=\psi'_a\upsilon\psi_b=
\psi'_a\psi_{a_*}$, while $\psi_{a_*}\psi_a=\psi_a\psi_{a_*}$; cancelling
$\psi_{a_*}$ on the right in the domain $\cC\{\tau\}$ gives $\psi_a=\psi'_a$.

\begin{proposition}
\label{prop:compare}
Under the hypotheses at the beginning of Section~\ref{sec:two}, the
conjugate systems are equal if $\pole\le c_2a$, for a constant $c_2>0$
depending only on the fixed coefficient data, the frames, $A$ and $r$.  The
same holds in the bounded-scale integral case with $\pole=0$.  No bound for the
height or degree of the horizontal intertwiner, or for the height constant
of a fixed auxiliary isogenous system, enters $c_2$.
\end{proposition}

\begin{proof}
We collect the steps of Sections~\ref{sec:two}--\ref{sec:descent}.  The
constants are: $C_0$ of Proposition~\ref{prop:amplified}, which depends only
on the matrix bounds \eqref{eq:Bbounds} and so not on the heights of the
systems; $C=2C_0$ of Lemma~\ref{lem:neardiag}; $C'$ of \eqref{eq:wedgeL},
which depends on $C$ and on the fixed representation; $c_\beta$ of
Lemma~\ref{lem:projection}, which depends only on the representation; $C_P$
of \eqref{eq:CP}, which depends on the frames of Lemma~\ref{lem:frames};
$c_1=\min(1,c_\beta)$ and $C_1,\dots,C_5$ defined in the text from these;
and $C_{\rm rad}=1/(q-1)$ of Lemma~\ref{lem:radii}.  None of them depends on the
heights of $\psi,\psi'$, on the auxiliary degree, or on the horizontal
morphism.  Put
\[
  c_2=\frac{c_1}{2\,(C'+C_3+2C_P+C_4+C_5+C_{\rm rad})}
\]
and assume $\pole\le c_2a$.  Then $a-C'\pole>0$, $c_1a-C_1\pole\ge0$,
$c_1a-C_3\pole>2C_P\pole$, $c_1a-C_4\pole>0$ and
$c_1a-C_5\pole>C_{\rm rad}\pole$, since $c_1\le1$ and $C_1\le C_3\le C_4\le C_5$.

(1) By Lemma~\ref{lem:neardiag} and \eqref{eq:wedgeL}, for $(g,h)$ in the
stabilizer $\cS$ of the relation space with $g$ over $k_c$, $\beta(g)$ and
$\beta(h)$ are projectively congruent to precision $a-C'\pole>0$, and by
Lemma~\ref{lem:projection} their active components are congruent to
precision $t_0=c_\beta(a-C'\pole)>0$.  (2) The kernel of the first
projection of $\cS$ has trivial active image, the graph is an automorphism
$\alpha$ of $\PGL_r(\Omega)$ with Zariski closed graph, and
Lemma~\ref{lem:rigid} gives the matrix $D$ of \eqref{eq:Dgraph}, congruent
to $1$ to precision $t_0$, with the Frobenius equation \eqref{eq:Dfrob}.
(3) Section~\ref{sec:descent}, with Lemma~\ref{lem:horizontal}, descends $D$
to $\PGL_r(\cC(X))$ with the one-step equation \eqref{eq:Dq}, and
Section~\ref{subsec:linearization} gives a linear lift $D_1^o$ that is a
regular horizontal morphism on the affine coefficient curve.  (4) Its
matrix $B$ in the polynomial frames satisfies \eqref{eq:bB}, by the
argument of Section~\ref{subsec:scalar}, which used $c_1a-C_1\pole\ge0$ and
$c_1a-C_3\pole>2C_P\pole$.  (5) The argument just given, which used
$c_1a-C_4\pole>0$ and $c_1a-C_5\pole>C_{\rm rad}\pole$, gives $\psi_a=\psi'_a$ for
all $a\in A$.  In the bounded-scale integral case, \eqref{eq:contact} is
used only for integral entries, every bound above holds with $\pole=0$, and
the same steps apply for every $a>0$.  The last assertion holds because the
constants listed are independent of the heights and of the auxiliary
degree: the height constant of an auxiliary system enters only the
polynomial losses of the detectors, which Proposition~\ref{prop:amplified}
removes.
\end{proof}

\section{The different of the coefficient field}
\label{sec:contact}

\begin{lemma}
\label{lem:matched}
Let $F_w/K_v$ be a finite separable extension of local fields of positive
characteristic, $\gamma$ a $K_v$-embedding with positive contact $c$ as in
\eqref{eq:contactgamma}, $E_u/F_w$ a finite separable extension and
$\delta=v_w(\fD(E_u/F_w))$.  If $c>2\delta$, then $\gamma$ extends to $E_u$
with the identity residue embedding and $v(\gamma z-z)\ge c-\delta$ for
integral $z\in E_u$.
\end{lemma}

\begin{proof}
Extend $\gamma$ to the maximal unramified subextension $E^0$ by the identity
on the larger residue constants; expanding in those constants and a
uniformizer of $F_w$, the contact on integral elements of $E^0$ is at least
$c$.  Write $E_u=E^0(\pi)$ with Eisenstein polynomial $P_\pi$; as the ring
of integers of $E_u$ is generated by $\pi$ over that of $E^0$ and $E^0/F_w$
is unramified, $v(P_\pi'(\pi))=\delta$
\cite[Ch.~III, \S6, Prop.~11, Cor.~2, and \S4, Prop.~8]{Ser79}.  Also
$v((\gamma P_\pi)(\pi))\ge c$, the coefficients of $\gamma P_\pi-P_\pi$
having valuation at least $c$, and $v((\gamma P_\pi)'(\pi))=\delta$ since
$c>\delta$.  As $c>2\delta$, Newton's method gives a root $\pi'$ of $\gamma P_\pi$ with
$v(\pi'-\pi)\ge c-\delta$; we include the argument.  Let $\Omega_0$ be the
compositum of $E_u$ and $\gamma(E^0)$ in an algebraic closure of $K_v$, a
finite extension of $K_v$ and hence complete, and put $f=\gamma P_\pi$, a
monic polynomial with integral coefficients.  Write
$f(x+h)=f(x)+hf'(x)+h^2g(x,h)$ and $f'(x+h)=f'(x)+hg_1(x,h)$ with $g,g_1$
polynomials with integral coefficients.  Put $x_0=\pi$ and
$x_{k+1}=x_k+h_k$ with $h_k=-f(x_k)/f'(x_k)$.  We show by induction on $k$
that $x_k$ is integral, $v(f'(x_k))=\delta$ and
$v(f(x_k))-2\delta\ge2^k(c-2\delta)$.  For $k=0$ this is
$v(f'(\pi))=\delta$ and $v(f(\pi))\ge c$.  If it holds for $k$, then
$v(h_k)=v(f(x_k))-\delta\ge\delta+2^k(c-2\delta)>\delta$, so $x_{k+1}$ is
integral, $v(f'(x_{k+1}))=\delta$ because
$v(h_kg_1(x_k,h_k))>\delta$, and $f(x_{k+1})=h_k^2g(x_k,h_k)$ has
valuation at least $2v(f(x_k))-2\delta$, which gives the bound for $k+1$.
Hence $v(h_k)\to\infty$, $(x_k)$ converges to a root $\pi'$ of $f$ in
$\Omega_0$, and $v(\pi'-\pi)\ge\min_kv(h_k)\ge c-\delta$.
Send $\pi$ to $\pi'$; every
integral element is an integral polynomial in $\pi$ over $E^0$.
\end{proof}

Laurent expansion in $\pi$ gives $v(\gamma z-z)\ge v(z)+c-\delta-1/e(E_u/F_w)$
for $z\ne0$.  These local embeddings are restrictions of global embeddings of
the finite extensions, so the finite lists of (S3)--(S4) apply.

\begin{proposition}
\label{prop:smalldiff}
Along every sequence as in Theorem~\ref{thm:packets},
\begin{equation}\label{eq:smalldiff}
  \wsum_wc_w=o(H),\qquad \fD(F/K)=o(H).
\end{equation}
\end{proposition}

\begin{proof}
Suppose not.  Passing to a subsequence, $\wsum_wc_w\ge\varepsilon H$ for some
$\varepsilon>0$; with the scale $b_w=m_w+c_w$ the average of $c_w/b_w$ is at
least $\varepsilon/(1+\varepsilon)$, so on a set of positive probability
$c_w/b_w\ge a_0>0$.  Select places there, with $\gamma$ a nonidentity
embedding of maximal contact.

\emph{Case 1: $m_w/b_w\to0$.}  The normalized poles of the system and its
conjugate are $0$.  If the scale is bounded, eventually $m=e=0$ and all the
coefficient estimates are integral, so the integral form of
\eqref{eq:contactgamma} suffices; if it tends to infinity,
\eqref{eq:contactgamma} gives \eqref{eq:contact} for every fixed
$0<a<a_0$.  The conjugate packet is the numerical conjugate of the packet,
and Proposition~\ref{prop:compare} gives $\phi=\gamma\phi$ in the limit,
hence for $\cU$-almost all $n$.  Then $\gamma$ fixes $F=k'(g_1,\dots,g_{R-1})$,
contradicting the choice of a nonidentity embedding.

\emph{Case 2: $m_w/b_w$ has a positive limit.}  Then $b_w\to\infty$ by
Lemma~\ref{lem:escape}.  Choose a fixed $d>R$ with $C_Rq^{-d}<c_2a_0/4$ and
such that the upper bounds for the $\mu$-torsion radii of a deflated module
are less than $a_0/4$ in scale (possible by \eqref{eq:deflate} and
$m_w/b_w\le1$).  Choose $\mu$ by Proposition~\ref{prop:auxdiff} and
construct $E,\psi,f,g$ as in Section~\ref{sec:deflation}.  At the chosen
place $\delta/b_w\to0$ for $E_u/F_w$, so Lemma~\ref{lem:matched} extends
$\gamma$ with \eqref{eq:contact} for $a=a_0/2$.  The transported packet of
$\psi$ (Lemma~\ref{lem:transport}) and its conjugate, with the finite lists
of (S3)--(S4), satisfy the hypotheses of Proposition~\ref{prop:compare},
whose constants do not depend on this auxiliary degree; the normalized
poles are at most $C_Rq^{-d}<c_2a_0/4$.  Hence $\psi=\gamma\psi$.  Every
nonzero point $z$ of $\ker f=g(W_\mu)$ lies in $E$ and eventually has
positive valuation, so $\nu(\gamma z-z)\ge a_0/2$; but $z$ and $\gamma z$ lie
in the same $\psi[\mu]$, whose nonzero points have valuation less than
$a_0/4$ in scale.  So $\gamma z=z$ on all of $\ker f$, and as $f$ is monic,
$\gamma f=f$.  The identity $f\psi_a=\phi_af$ and its conjugate give
$\gamma\phi_a=\phi_a$ for all $a$, so $\gamma$ fixes $F$, a contradiction.

The bound on $\fD(F/K)$ follows from \eqref{eq:diffcw}.
\end{proof}

\section{The differential argument and the proof of Theorem~\ref{thm:C}}
\label{sec:proofC}

Put $g_0=\theta$ and $g_R=1$.  At least one of $dg_0,\dots,dg_{R-1}$ is a
nonzero differential of $F$: otherwise $d\theta=0$, so $d$ vanishes on
$\mathbb{F}_s(\theta)$, as it vanishes on the perfect field $\mathbb{F}_s$,
and hence on $k'$, which is separable over
$\mathbb{F}_s(\theta)$ (for $y\in k'$ with minimal polynomial $P$ over
$\mathbb{F}_s(\theta)$, $0=d(P(y))=P'(y)\,dy$ and $P'(y)\ne0$); thus all the
generators of $F=k'(g_1,\dots,g_{R-1})$ have zero differential and lie in
$F^p$ \cite[Ch.~VIII, Prop.~5.4]{Lan02}, forcing $F=F^p$, which is
impossible for a function field in one variable.  Let $i$ be the largest
index with $dg_i\ne0$ and $\omega=dg_i$; along a subsequence $i$ is fixed.

\begin{lemma}
\label{lem:triangular}
For a reverse isogeny $f$ as in Section~\ref{sec:deflation}, of degree
$\ell>R$, one has $dg_i=df_{\ell+i-R}$ in the auxiliary field.
\end{lemma}

\begin{proof}
Write $\psi_T=\sum_{j=0}^Rh_j\tau^j$ with $h_0=\theta$, $h_R=1$.  For
$0\le k<R$ the coefficient of $\tau^{\ell+k}$ in $f\psi_T=\phi_Tf$ gives
\[
  \sum_{j=k}^Rf_{\ell+k-j}h_j^{q^{\ell+k-j}}=\sum_{j=k}^Rg_jf_{\ell+k-j}^{q^j}.
\]
Differentiate.  On the left every exponent $\ell+k-j$ is positive, so the
$h_j$-factors are killed; on the right every exponent $q^j$ with $j>0$ kills
the differential of the $f$-factor, and for $j=k=0$ the factor is
$f_\ell=1$.  Thus
\[
  \sum_{j=k+1}^Rh_j^{q^{\ell+k-j}}\,df_{\ell+k-j}
  =\sum_{j=k}^Rf_{\ell+k-j}^{q^j}\,dg_j .
\]
For $k=R-1$ this reads $df_{\ell-1}=dg_{R-1}$.  Descending in $k$: while
$k>i$ the right side vanishes and so does $df_{\ell+k-R}$, the other terms on
the left having vanished already; at $k=i$ only $df_{\ell+i-R}$ and $dg_i$
remain.
\end{proof}

\begin{lemma}
\label{lem:posdiff}
Let $\eta_0=(1-1/q)/(q^{R-1}-1)$.  Then
\[
  \wsum_{w:\ m_w>0,\ \ord_w(\omega)<(\eta_0/2)m_w}m_w=o(H).
\]
\end{lemma}

\begin{proof}
Otherwise select places, with the scale $b_w=m_w$, in a set of positive
probability where the inequality fails.  Lemma~\ref{lem:escape} gives
$b_w\to\infty$.  Take a sufficiently large fixed $d>R$, the prime $\mu$ of
Proposition~\ref{prop:auxdiff} and the reverse isogeny of
Section~\ref{sec:deflation}.  The auxiliary extension is separable, so
$\omega$ stays nonzero there, and pulling back adds the different.  The
order of $dz$ at a place of the extension, in the original valuation, is at
least $v(z)-1/e(E_u/F_w)$.  By Lemmas~\ref{lem:triangular}
and~\ref{lem:deflate},
\[
  \ord_w(\omega)+v_w\bigl(\fD(E_u/F_w)\bigr)\ge v_w(f_{\ell+i-R})-1
  \ge(1-1/q)\varrho-C_de-1 .
\]
Divide by $m_w$: the different, $e$ and the constant are $o(m_w)$, and
\eqref{eq:rhom} gives a lower limit at least $\eta_0$, contrary to the
choice of the places.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:packets}]
Away from the poles of $g_i$ the differential $\omega$ is integral, and at a
pole $\ord_w(dg_i)\ge v_w(g_i)-1$; on the exceptional set of
Lemma~\ref{lem:posdiff} its negative contribution is at most $2(m_w+e_w)$ in
absolute value (use $\theta$ if $i=0$), and at places with $m_w=0$ the total
negative contribution is $O(1)$ since $\wsum_we_w=O(1)$.  Hence
\begin{equation}\label{eq:divlower}
  \wsum_w\ord_w(\omega)\ge(\eta_0/2)H-o(H)-O(1).
\end{equation}
On the other hand $K$ ranges over a finite list, and the degree of the
divisor of a nonzero differential of $F$ is that of the pullback of a fixed
differential of $K$ plus the different, since two nonzero differentials
differ by a rational function.  In our normalization,
\begin{equation}\label{eq:divupper}
  \wsum_w\ord_w(\omega)=O(1)+\fD(F/K)=O(1)+o(H)
\end{equation}
by Proposition~\ref{prop:smalldiff}.  Since $H\to\infty$, \eqref{eq:divlower}
and \eqref{eq:divupper} are incompatible.
\end{proof}

The order of the estimates matters: the volume bound gives detectors, the
detectors give genericity in the initial-end field, that gives the
inseparable metric, the metric gives a small auxiliary different, and
deflation then gives the small coefficient-field different and the positive
differential.  The original different is not used to bound the auxiliary
one, and neither differential inequality assumes a bound on the genus.

\section{From subgroup obstructions to packets}
\label{sec:obstr}

Fix a faithful matrix realization of $\PGL_r$ over the prime field, for
instance by conjugation on the matrix algebra, and the corresponding
realizations of products and first jets; the coordinate rings are filtered
by degree in the matrix entries and the inverse determinant.

\begin{lemma}
\label{lem:chevalley}
For each group $\Pi$ of Definition~\ref{def:data} and each degree bound
$l$ there is a finite list of representations of $\Pi$ over a finite field
with the following property.  If a subgroup $\Lambda$ of $\Pi(\Omega)$, for an
algebraically closed field $\Omega$, lies in the zero set of a nonzero
regular function of degree at most $l$, then $\Lambda$ preserves a line in
one of these representations which is not preserved by $\Pi$.
\end{lemma}

\begin{proof}
Let $\cP$ be a finite-dimensional space of regular functions on $\Pi$
of bounded degree, stable under right translations and containing the
functions of degree at most $l$ (it exists by the comultiplication of the
coordinate monomials).  The subspace $I\subseteq\cP_\Omega$ of functions
vanishing on $\Lambda$ is nonzero, proper since it does not contain $1$, and
stable under right translation by $\Lambda$.  It is not stable under all of
$\Pi$: if it were, then for $f\in I$ and $g\in\Pi$ we would have
$f(g)=(R_gf)(1)=0$, because $R_gf\in I$ vanishes at $1\in\Lambda$, so $I=0$.
Its top exterior power is a line in $\bigwedge^{\dim I}\cP_\Omega$
preserved by $\Lambda$ and not by $\Pi$, and the possible exterior degrees
form a finite list.
\end{proof}

In particular the proper closed subgroups of $\Pi$ cut out by equations of
degree at most $l$ form a bounded family: each gives a point of one of
finitely many fixed Grassmannians, and the lines of Lemma~\ref{lem:chevalley}
have bounded degree in the coordinates.  The same construction applies to a
single proper algebraic subgroup over a local field, with a degree bound
large enough for one of its equations.

\subsection{Reduced families}
\label{subsec:reducedfam}

Suppose given, along a sequence, lines as in Lemma~\ref{lem:chevalley} in
one fixed representation, at coefficient points of unbounded degree; the
points and the line coordinates lie in $\Fbar$, and we use a common chart on
a subsequence.  The ideal of polynomials vanishing at the points for an
ultrafilter-large set of indices is prime and finitely generated; it is
defined over a finite field $F_c$, and its variety $Z$ can be taken
geometrically integral, after a finite constant extension separating the
geometric components.  After discarding finitely many conditions and passing
to a diagonal subsequence, every nonzero regular function on $Z$ is
eventually nonzero at the points: these are reduced evaluations.  The
coefficient maps are nonconstant because the prime degrees tend to
infinity.  The line at the generic point is not invariant under $\Pi$, since
noninvariance is the nonvanishing of one of finitely many polynomials, which
holds on an ultrafilter-large set.  The field $B_n$ is enlarged to contain
$F_c$ and the coordinates of the points; the numerical field is enlarged only
by the fixed $F_c$.  Coordinates of the line that have no bounded-degree
formula in the coefficient variable are extra coordinates of $Z$, not
numerical coefficients.

\subsection{Thick families}
\label{subsec:thickfam}

Suppose instead that the obstruction is a proper algebraic subgroup for
coefficient maps into a common local field of positive characteristic.  The
coefficients of one equation, or of the line of Lemma~\ref{lem:chevalley},
lie in a finite extension, which after a constant extension is
$F_c((u))$; scale the line to be primitive over $F_c[[u]]$, so that an
element of an integral group preserving it acts on its primitive generator
by a unit.  For a coefficient embedding of a completion of $A$, all of $A$
maps into the valuation ring.  In the jet case take a local parameter
$\chi-\bar\chi$ with $\chi\in A$ (it exists because the cotangent space is
one-dimensional, and it is separating because its differential is nonzero)
and differentiate with respect to it; the derivation is integral on the
completed local ring, and the derivative of an element known modulo a power
of the parameter is known modulo one power less, so the jet homomorphism is
continuous.  The $F_c$-subalgebra of $F_c[[u]]$ generated by the images of
generators of $A$, the line coordinates and the finitely many other
integral coordinates needed is the coordinate ring of a geometrically
integral variety $Z$ with an injective generic arc: $F_c$ is algebraically
closed in the subfield of $F_c((u))$ generated by these elements, and $F_c$
is perfect.  We may enlarge $F_c$ for the grid of Lemma~\ref{lem:frames}.
If compact groups $\Gamma_n$ have reductions at every fixed depth that
eventually agree with those of a limit $\Gamma$, then every equation for
$\Gamma$ and its invariant line are preserved by $\Gamma_n$ modulo an
arbitrarily long prefix on a diagonal subsequence, by continuity of the
coefficient maps and of the derivative: these are thick evaluations, and
the lines are exactly invariant at the retained levels.

\subsection{Cyclic coordinates}
\label{subsec:cyclic}

In both constructions the ambient representation can be replaced by the
generic span $V$ of the orbit of the line.  Choose a coordinate projection
$V\to F_c(Z)^M$ that is an isomorphism; in the thick case choose pivot minors
of maximal absolute value along the arc, so that the inverse graph
$F_c(Z)^M\to V_0$ has entries integral along the arc and a primitive
representative of $x$ stays primitive.  Write $P$ for the projection and $J$ for its inverse onto the graph.
The identities $PJ=1$ and $\beta(g)J=J(P\beta(g)J)$ on the group
hold over the ring containing the graph entries, by injection into
its fraction field.  Thus they specialize, and $P\beta(g^{-1})J$
is inverse to $P\beta(g)J$.  In the reduced case the finitely many
denominators are nonzero eventually.  In the thick case a primitive
vector on the graph has primitive projection since $J$ is integral.
At each retained evaluation, every element preserving the specialized
line therefore preserves its projected line.  This gives
\eqref{eq:orbitspan} and the integrality conventions of
Definition~\ref{def:data}.

\begin{corollary}
\label{cor:incidence}
Consider a sequence of normalized modules with geometric endomorphism ring
$A$, over their coefficient fields of bounded degree, with heights tending
to infinity.  Then, for the projective images of the respective Galois
groups:
\begin{enumerate}[label=\textup{(\alph*)}]
\item at residual coefficient groups of unbounded degree, there is no
sequence of proper algebraic subgroups of bounded equation degree
containing the images;
\item the same holds for two residual coefficient groups whose coefficient
maps are not eventually related by a fixed power of the $q$-Frobenius in
either direction;
\item for a limit of the images in finitely many fixed local coefficient
groups, no projection lies in a proper Zariski-closed subgroup, and for no
pair of coefficient embeddings without such a Frobenius relation does the
pair of projections lie in a proper algebraic subgroup of
$\PGL_r\times\PGL_r$;
\item when $p\nmid r$, no proper algebraic subgroup of $J^1\PGL_r$ contains
the first jet of a local projection, or contains the first jets at residual
primes of unbounded degree with bounded equation degree.
\end{enumerate}
\end{corollary}

In (c) and (d), a limit of the images in finitely many fixed local
coefficient groups is meant as in Lemma~\ref{lem:obstrdata}(c): a closed
subgroup $\Gamma\subseteq\prod_{\lambda\in S}\GL_r(A_\lambda)$, for a finite
set $S$ of primes, whose image modulo $\prod_{\lambda\in S}\lambda^j$
coincides, for every $j$, with that of the images of the Galois groups for
all large $n$.

The corollary follows from Theorem~\ref{thm:packets} and the following
lemma, which states the constructions of
Sections~\ref{subsec:reducedfam}--\ref{subsec:cyclic} in each case.  We
write $F_n^0=k(g_1(\phi_n),\dots,g_{R-1}(\phi_n))$; for a coefficient map
$t\colon A\to\Omega$ with kernel $\fa$ we write $\rho_{\phi_n,t}$ for
$\rho_{\phi_n,\fa}$, or its limit over the powers of a prime, transported to
$\GL_r(\Omega)$ by $t$, after a choice of bases.  Two coefficient maps
$t_{1,n},t_{2,n}$ are \emph{not eventually related} if for every $j\ge0$
both $t_{2,n}\ne\mathrm{Fr}^j\circ t_{1,n}$ and $t_{1,n}\ne\mathrm{Fr}^j
\circ t_{2,n}$ for all large $n$.

\begin{lemma}
\label{lem:obstrdata}
Let $(\phi_n)$ be normalized Drinfeld $A$-modules of rank $r$ with
characteristic map the inclusion, and fix $l\ge1$.  Suppose one of the
following holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There are primes $\lambda_n$ with $\deg\lambda_n\to\infty$ such
that the projective image of $\rho_{\phi_n,\lambda_n}(G_{F_n^0})$ lies in
the zero set of a nonzero regular function of degree at most $l$ on
$\PGL_{r,\Fbar}$.
\item There are coefficient maps $t_{1,n},t_{2,n}\colon A\to\Fbar$ with
kernels of degree tending to infinity, not eventually related, such that
the projective image of $(\rho_{\phi_n,t_{1,n}},\rho_{\phi_n,t_{2,n}})
(G_{F_n^0})$ lies in the zero set of a nonzero regular function of degree at
most $l$ on $\PGL_r\times\PGL_r$.
\item There are a finite set $S$ of primes and a closed subgroup
$\Gamma\subseteq\prod_{\lambda\in S}\GL_r(A_\lambda)$ such that, for every
$j$, the images of $\Gamma_n=\rho_{\phi_n,S}(G_{F_n^0})$ and of $\Gamma$
modulo $\prod_{\lambda\in S}\lambda^j$ coincide for all large $n$; and either
\textup{(c1)} for some $\lambda\in S$ the projective image of $\Gamma$ in
$\PGL_r(K_\lambda)$ lies in a proper Zariski-closed subgroup over
$\overline{K_\lambda}$, or \textup{(c2)} there are two continuous
$\Fq$-algebra embeddings $\iota_i\colon A_{\lambda_i}\hookrightarrow
\cO'$ for $\lambda_i\in S$ (possibly equal), where $\cO'$ is the ring
of integers of a common finite local extension $K'$ of the
$K_{\lambda_i}$, such that their restrictions to $A$ are unrelated by
any power of the $q$-Frobenius in either direction, including the
zeroth power, and the image of $\Gamma$ under
$(\iota_1\circ\pr_{\lambda_1},\iota_2\circ\pr_{\lambda_2})$ lies,
modulo scalars, in a proper algebraic subgroup of
$\PGL_r\times\PGL_r$ over $\overline{K'}$.
\item $p\nmid r$, and either \textup{(d1)} under the simultaneous
finite-level agreement in \textup{(c)}, for some $\lambda\in S$ and a
uniformizer $\chi-\chi(\lambda)$
of $A_\lambda$ with $\chi\in A$, the first jets $\bar g+\epsilon\,\partial\bar g$,
$\partial=d/d\chi$, of the projective image of $\Gamma$ in $\PGL_r(A_\lambda)$
lie in a proper algebraic subgroup of $J^1\PGL_r$ over
$\overline{K_\lambda}$; or \textup{(d2)} there are primes $\lambda_n$,
unramified over $T$, with $\deg\lambda_n\to\infty$, such that the
projective image of $\rho_{\phi_n,\lambda_n^2}(G_{F_n^0})$ in
$\PGL_r(A/\lambda_n^2)=J^1\PGL_r(\kappa_{\lambda_n})$, through
$A/\lambda_n^2\cong\kappa_{\lambda_n}[\epsilon]$,
$a\mapsto a(\lambda_n)+\epsilon\,(da/dT)(\lambda_n)$, lies in the zero set of
a nonzero regular function of degree at most $l$ on $J^1\PGL_r$.
\end{enumerate}
Then, after passing to a subsequence, there are coefficient data
$\mathfrak D$, with constant field $F_c$ and $\Pi=\PGL_r$ in \textup{(a)}
and \textup{(c1)}, $\PGL_r\times\PGL_r$ in \textup{(b)} and \textup{(c2)},
and $J^1\PGL_r$ in \textup{(d)}, satisfying Definition~\ref{def:data}, and
evaluations $z_n$, reduced in \textup{(a)}, \textup{(b)}, \textup{(d2)} and
thick in \textup{(c)}, \textup{(d1)}, satisfying
Definition~\ref{def:evaluations}, such that the packet of $\phi_n$ at $z_n$
is invariant over $F_n^0F_c=F_{\phi_n}$.  In the thick cases the line is
preserved modulo $u^{N_n}$ with $N_n\ge N'_n-1$, where $N'_n$ is the
largest $j\le n$ such that the images of $\Gamma_n$ and $\Gamma$ modulo
$\prod_{\lambda\in S}\lambda^j$ agree; $N'_n\to\infty$ by hypothesis.
\end{lemma}

\begin{proof}
In each case we first obtain, by Lemma~\ref{lem:chevalley} applied with
$\Omega=\Fbar$ or $\Omega=\overline{K_\lambda}$, one of finitely many
representations $\beta$ of $\Pi$ over a finite field, and lines that are
preserved by the relevant images and not by $\Pi$; we fix $\beta$ along a
subsequence.  In the residual cases the subgroup is finite and defined over
a finite field, so the space $I$ of functions vanishing on it is defined
over that field, and so is the line $\bigwedge^{\dim I}I$.  We use a fixed
affine chart of the projective space of $\beta$ on a subsequence, and write
$y$ for the chart coordinates of a line.  A line $[y]$ is
$\Pi$-invariant if and only if $y\wedge\beta(g)y=0$ identically in $g$,
that is, if and only if finitely many polynomials $Q_\alpha(y)$ with
coefficients in $\mathbb F_p$, obtained by expanding in a basis of the
coordinate ring of $\Pi$, all vanish.

\emph{Case (a).}  Let $P_n=(t_n,y_n)\in(X^\circ\times\mathbb A^N)(\Fbar)$,
where $t_n\colon A\to\kappa_{\lambda_n}$ is the reduction and $y_n$ the
chart coordinates of the line.  For a nonprincipal ultrafilter $\cU$, the
set $I_\cU$ of polynomials over $\Fbar$ vanishing at $P_n$ for
$\cU$-almost all $n$ is an ideal, and it is prime: if $fg\in I_\cU$, one of
the sets where $f(P_n)=0$ or $g(P_n)=0$ lies in $\cU$.  It is generated by
finitely many polynomials, with coefficients in some finite field $F_c$,
and the scheme $Z$ over $F_c$ defined by these generators satisfies
$Z_{\Fbar}=V(I_\cU)$, which is integral; so $Z$ is geometrically integral.
Let $t_1\colon Z\to X^\circ$ be the projection, let $B_n$ be the finite
field generated over $F_c$ by the coordinates of $P_n$, and $z_n=P_n$.  A
nonzero regular function on $Z$ is the restriction of a polynomial not in
$I_\cU$, so it is nonzero at $z_n$ for $\cU$-almost all $n$; as $F_c[Z]$ is
countable, a diagonal subsequence makes every fixed nonzero function
nonzero at $z_n$ for all large $n$.  As $\deg\lambda_n\to\infty$,
$[B_n:F_c]\to\infty$, and $t_1$ is nonconstant, since otherwise $t_n$ would
be constant for $\cU$-almost all $n$.  Some $Q_\alpha$ is nonzero at $y_n$
for all $n$; for one fixed $\alpha$ this holds for $\cU$-almost all $n$, so
$Q_\alpha$ is a nonzero function on $Z$, and the line $x$ given by the
coordinate functions $y$ at the generic point of $Z$ is not fixed by
$\Pi$.  So $\mathfrak D=(F_c,Z,t_1,\PGL_r,\beta,x)$ satisfies
Definition~\ref{def:data}(i)--(v), and $(z_n)$ is a sequence of reduced
evaluations.  By the choice of $y_n$, the image of $G_{F_n^0}$ under
$\beta\circ\bar\rho_{t_1(z_n)}$ stabilizes the input line $[x(z_n)]=[y_n]$.

\emph{Case (b).}  The same construction with
$P_n=(t_{1,n},t_{2,n},y_n)\in(X^\circ\times X^\circ\times\mathbb A^N)(\Fbar)$
and the two projections $t_1,t_2$ gives two nonconstant maps.  If
$t_2=\mathrm{Fr}^j\circ t_1$ on $Z$ for some $j\ge0$, then
$t_{2,n}=\mathrm{Fr}^j\circ t_{1,n}$ for $\cU$-almost all $n$, because
$z_n\in Z$ for $\cU$-almost all $n$; this contradicts the hypothesis, and
so does the reverse relation.  So Definition~\ref{def:data}(iii) holds.
The paired image of $G_{F_n^0}$ stabilizes the input line by the choice
of $y_n$.

\emph{Case (d2).}  The same construction with $\Pi=J^1\PGL_r$ and one map
$t_1$; the first jet of $t_1(z_n)$ is
$a\mapsto a(t_1(z_n))+\epsilon\,(da/dT)(t_1(z_n))$, which is defined because
$\lambda_n$ is unramified over $T$, and is the identification in the
hypothesis.  The first-jet image of $G_{F_n^0}$ stabilizes the input line
by the choice of $y_n$.

\emph{Case (c1).}  One equation of the proper subgroup has coefficients in
a finite extension $K''$ of $K_\lambda$, a complete discretely valued field
of characteristic $p$ with finite residue field, so $K''=F_c((u))$ for its
residue field $F_c$ and a uniformizer $u$ \cite[Ch.~II, \S4,
Thm.~2]{Ser79}.
Lemma~\ref{lem:chevalley} gives a line preserved by the projective image of
$\Gamma$ and not by $\Pi$; it is defined over $K_\lambda$, since that image
consists of $K_\lambda$-points, and we scale a generator $\ell$ to be
primitive over $F_c[[u]]$.  For $g\in\Gamma$ the matrix $\beta(g)$ is
integral with integral inverse, because $\beta$ is given by polynomials in
the entries and the inverse determinant with coefficients in
$\mathbb F_p$; so $\beta(g)\ell=c_g\ell$ with $c_g$ a unit.  Let
$x\colon A\to A_\lambda\subseteq F_c[[u]]$ be the inclusion; then
$x(\lambda^jA_\lambda)\subseteq u^{ej}F_c[[u]]$, where $e\ge1$ is the
ramification index of $K''/K_\lambda$.  Let $R_Z\subseteq F_c[[u]]$ be the
$F_c$-algebra generated by the images of generators of $A$, the coordinates
of $\ell$ and the finitely many integral coordinates used in
Section~\ref{subsec:cyclic}, and $Z=\Spec R_Z$.  The field $F_c$ is
algebraically closed in $F_c((u))$, whose residue field is $F_c$, and $F_c$
is perfect, so $\Frac R_Z$ is a regular extension of $F_c$ and $Z$ is
geometrically integral; the inclusion $\hat z\colon R_Z\to F_c[[u]]$ is an
injective arc.  The map $t_1=x$ is nonconstant because $x$ is injective.
Some $Q_\alpha(\ell)\ne0$, so $Q_\alpha$ is a nonzero element of $R_Z$ and
the generic line is not fixed by $\Pi$.  Let $N'_n$ be as in the statement,
which tends to infinity, put $N_n=N'_n$, and let $z_n$ be $\hat z$ modulo
$u^{N_n}$.  For $\gamma\in G_{F_n^0}$ there is $g\in\Gamma$ with
$\rho_{\phi_n,\lambda}(\gamma)\equiv g\bmod\lambda^{N'_n}$, so
$\beta(\rho_{\phi_n,\lambda}(\gamma))\equiv\beta(g)\bmod u^{eN'_n}$, and
therefore $\beta(\bar\rho_{t_1(z_n)}(\gamma))\,\ell\equiv c_g\ell\bmod
u^{N_n}$.  Thus the image of $G_{F_n^0}$ stabilizes the input line
$[x(z_n)]=[\ell\bmod u^{N_n}]$.

\emph{Case (c2).}  Write $\cO'=F_c[[u]]$ as in (c1), and put
$y_i=\iota_i|_A$.  For a uniformizer $\pi_i$ of $A_{\lambda_i}$ set
$e_i=\ord_u\iota_i(\pi_i)$.  Continuity gives
$\iota_i(\pi_i)^m\to0$, and injectivity gives $\iota_i(\pi_i)\ne0$.
Thus $1\le e_i<\infty$.  Units map to units, so
$\ord_u\iota_i(a)=e_i\ord_{\lambda_i}(a)$ for every nonzero
$a\in A_{\lambda_i}$.  In fact a continuous $\Fq$-algebra map here
is injective precisely when it does not kill a uniformizer, since
every nonzero element is a unit times a power of the uniformizer.
Otherwise it factors through the finite residue field.

Write $h(g)$ for the simultaneous projective image of $g\in\Gamma$.
Apply Lemma~\ref{lem:chevalley} to one nonzero equation of the proper
subgroup.  The line can be taken over $K'$ since the vanishing space
in that proof is the common kernel of evaluations at the $K'$-points
$h(g)$ in a finite-dimensional space defined over the prime field.
Taking its top exterior power therefore commutes with extension to
$\overline{K'}$.  Choose a primitive generator $\ell$ over $\cO'$.
As in (c1), $\beta(h(g))\ell=c_g\ell$ with $c_g\in(\cO')^\times$.

Start with the $F_c$-subalgebra of $\cO'$ generated by the $y_i(a)$
for a finite set of $\Fq$-algebra generators $a$ of $A$ and by the
coordinates of $\ell$.  Over its fraction field form the orbit span
of $\ell$ and adjoin to the algebra the integral entries of its
inverse coordinate graph from Section~\ref{subsec:cyclic}.  Denote
the resulting algebra by $R_Z$.  These entries lie in the same
fraction field.  As in (c1), $Z=\Spec R_Z$ is geometrically integral
and the inclusion $\hat z\colon R_Z\hookrightarrow F_c[[u]]$ gives
a generic arc.  The maps $t_i$ defined by $t_i^*=y_i$ are dominant
since both $y_i$ are injective.  A relation
$t_2=\mathrm{Fr}^j\circ t_1$ would give
$y_2(a)=y_1(a)^{q^j}$ for every $a\in A$, and the reverse relation
is excluded in the same way.  Thus Definition~\ref{def:data}(iii)
holds.  Some $Q_\alpha(\ell)$ is nonzero in $R_Z$, so the generic
line is not fixed by $\Pi$.

Take $N_n=N'_n>0$ after discarding finitely many terms and reduce
$\hat z$ modulo $u^{N_n}$ to obtain $z_n$.  For each
$\gamma\in G_{F_n^0}$ the simultaneous level agreement gives a
single $g\in\Gamma$ with
\[
 \rho_{\phi_n,\lambda_i}(\gamma)\equiv\pr_{\lambda_i}(g)
                   \pmod{\lambda_i^{N'_n}}\qquad(i=1,2).
\]
This also covers $\lambda_1=\lambda_2$.  The two congruences hold
after applying $\iota_i$ modulo $u^{e_iN'_n}$, respectively, hence
both hold modulo $u^{N_n}$.  The kernel on $A$ of $t_i(z_n)$ is
$\lambda_i^{\lceil N_n/e_i\rceil}$, so with the induced torsion
bases these are precisely the two evaluated actions at $z_n$.
Applying $\beta$ and reducing the line identity for $h(g)$ gives
stability of $[\ell\bmod u^{N_n}]$ under the paired image of
$G_{F_n^0}$.

\emph{Case (d1).}  As in (c1) with $\Pi=J^1\PGL_r$.  Here
$A_\lambda=\kappa_\lambda[[\chi-\chi(\lambda)]]$ and
$\partial=d/d(\chi-\chi(\lambda))$ is a continuous derivation that maps
$\lambda^jA_\lambda$ into $\lambda^{j-1}A_\lambda$, and the jet
$g\mapsto g+\epsilon\,\partial g$ is a homomorphism
$\GL_r(A_\lambda)\to\GL_r(A_\lambda[\epsilon])$ by the product rule.  We
include the $\partial x(a)$ for generators $a$ among the generators of
$R_Z$, so that $a\mapsto x(a)+\epsilon\,\partial x(a)$ is the jet
coefficient map of Definition~\ref{def:data}(iv).  If
$\rho_{\phi_n,\lambda}(\gamma)\equiv g\bmod\lambda^{N'_n}$, the jets agree
modulo $\lambda^{N'_n-1}$, so the first-jet image of $G_{F_n^0}$
stabilizes the input line modulo $u^{N_n}$ with $N_n=N'_n-1$.

In all cases use Section~\ref{subsec:cyclic} to pass to the orbit
span, with $x$ the projected generator, and enlarge $F_c$ once for
the grid of Lemma~\ref{lem:frames}.  At each retained $z_n$ the
corresponding image of $G_{F_n^0}$ stabilizes the specialized input
line $[x(z_n)]$ over $B_n$.  Restrict to $G_{F_n^0F_c}$ and choose
the torsion bases in Lemma~\ref{lem:fund}(c) compatibly with those
used above.  The stabilizer criterion following
Definition~\ref{def:packet} now gives invariance of the packets over
$F_n^0F_c$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:incidence}]
Each of the situations excluded in (a)--(d) is one of the hypotheses
(a)--(d) of Lemma~\ref{lem:obstrdata}, after passing to a subsequence; for
(a) and (b), a proper algebraic subgroup of bounded equation degree lies in
the zero set of a nonzero function of bounded degree, and for (c) and (d)
the stabilization of the images is the hypothesis of the limit; in (d), the
residual primes of large degree are unramified over $T$, only finitely many
primes being ramified.  The lemma
gives coefficient data $\mathfrak D$ and evaluations at which the packets
of $\phi_n$ are invariant over $F_{\phi_n}$, and $[F_{\phi_n}:k]\le
[F_c:\Fq]\,[F_n^0:k]$ is bounded.  Since the modules have geometric
endomorphism ring $A$ and heights tending to infinity,
Theorem~\ref{thm:packets} gives a contradiction.
\end{proof}

\section{Linear groups, the determinant and large residual images}
\label{sec:large}

\subsection{Linear group facts}

\begin{lemma}
\label{lem:linear}
Let $K$ be a field and $r\ge3$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\SL_r(K)$ is generated by elementary matrices and is perfect, and
$\PSL_r(K)$ is simple.
\item The centralizer of $\PSL_r(K)$ in $\PGL_r(K)$ is trivial.
\item An additive subgroup of matrices modulo scalars that is stable under
conjugation by $\SL_r(K)$ and contains a nonzero class contains the image of
$\fsl_r(K)$; an additive subgroup of $M_r(K)$ stable under this conjugation
and containing a nonscalar matrix contains $\fsl_r(K)$, already in the
subgroup generated by conjugation differences.
\item The conjugation representation of $\PGL_r$ on
$\cV=\fsl_r(K)/\langle I\rangle$ if $r\cdot 1_K=0$, and on
$\cV=\fsl_r(K)$ otherwise, is absolutely irreducible, and its differential
is injective.
\end{enumerate}
\end{lemma}

These facts are classical; the simplicity argument below is Iwasawa's
criterion \cite[Theorems~1.2 and~4.5]{Tay92}, and we include the proofs for completeness.

\begin{proof}
Row operations give generation, and
\begin{equation}\label{eq:commid}
  [I+xE_{ij},I+yE_{jk}]=I+xyE_{ik}\qquad(i,j,k\ \text{distinct})
\end{equation}
gives perfectness.  The projective action on lines is faithful and doubly
transitive, hence primitive; the transvections with a given centre, with
$1$, form an abelian normal subgroup of the point stabilizer whose
conjugates generate; a nontrivial normal subgroup $N$ is transitive by
primitivity, so the group is $N$ times a stabilizer, the image of that
abelian subgroup in the quotient by $N$ is normal with conjugates
generating, the quotient is abelian, and perfectness makes it trivial.  The
centralizer assertion follows from the transvections: if $gtg^{-1}=ct$ for
a transvection $t$ and a scalar $c$, comparing eigenvalues gives $c=1$, so
$g$ commutes with every $I+xE_{ij}$, hence with every $E_{ij}$ ($i\ne j$),
and is scalar.  For (3) take $X$ nonscalar and conjugate so that $X_{21}\ne0$ and
$X_{31}=0$.  With $E=E_{12}$ and $F'=E_{13}$, which satisfy $EF'=F'E=0$,
\begin{equation}\label{eq:doublediff}
  (\operatorname{Ad}(I+xE)-1)(\operatorname{Ad}(I+yF')-1)X
  =-xy(EXF'+F'XE)=-xyX_{21}E_{13},
\end{equation}
in every characteristic; varying $x,y$ gives the whole $K$-line of
$E_{13}$, even for a subgroup that is only additive.  Conjugation gives all
off-diagonal matrix units with arbitrary coefficients, and conjugating an
off-diagonal unit by its opposite root group gives the diagonal
differences.  These span $\fsl_r(K)$, including its scalars when
$r\cdot 1_K=0$.
This proves (3) and the irreducibility in (4) over every algebraically
closed field.  The kernel of the differential is an invariant subspace of
$\fpgl_r$; by (3) a nonzero one would contain the image of $\fsl_r$, but
$[E_{12},E_{23}]=E_{13}$ is nonzero in $\cV$.
\end{proof}

Generation and perfectness of $\SL_r$ over a local ring follow in the same
way by elimination with unit pivots and \eqref{eq:commid}.

\subsection{A uniform determinant bound}

\begin{proposition}
\label{prop:det}
For every $D'$ there is $C_{\det}=C_{\det}(A,r,D')$ such that every
normalized Drinfeld $A$-module $\phi$ of rank $r$ with geometric
endomorphism ring $A$, over a field $F$ with $[F:k]\le D'$, satisfies
\begin{equation}\label{eq:det}
  [\Ahat^\times:\det\rho_\phi(G_F)]\le C_{\det}.
\end{equation}
\end{proposition}

\begin{proof}
If there is no such module the assertion is empty; otherwise fix one,
$\phi^0$ over $F^0$, and use Fact~\ref{fact:PR} for it alone, so that
$\det\rho_{\phi^0}(G_{F^0})$ has finite index.  Over a common algebraic
closure $\overline F$ of the numerical fields consider the determinant lines
$\cL_\phi=\bigwedge^r\cA(\phi)$ and $\cL_0=\bigwedge^r\cA(\phi^0)$ of the
motives from Section~\ref{subsec:fund}, the exterior powers taken over the
numerical base change of $A$.
Each carries the induced semilinear $q$-Frobenius, whose linearization has
cokernel the single numerical characteristic point with multiplicity one, as
in Section~\ref{sec:descent}.  So $\cL_\phi\otimes\cL_0^{-1}$ has a Frobenius
that is an isomorphism on the affine curve.  For a rational generator $e$
write $\tau e=c\,e$; then $\divv_{\rm aff}(c)=(\sigma_q-1)\mathfrak d$ for the
divisor $\mathfrak d$ of $e$ relative to local frames, the orbit sums of $\divv(c)$ vanish on
the affine orbits and, by degree zero, on the orbit over $\infty$, and the
argument of \eqref{eq:D1}--\eqref{eq:semilinear} gives a nonzero rational
horizontal generator $e_0$, $\tau e_0=e_0$.  Its affine divisor is
$\sigma_q$-invariant.  For $\gamma\in G_{FF^0}$, $\gamma e_0$ is again
horizontal, so $\gamma e_0=\chi(\gamma)e_0$ with $\chi(\gamma)$ a rational
function fixed by $\sigma_q$, hence in $k^\times$; $\chi$ is a homomorphism,
and its image is finite because $e_0$ has coefficients algebraic over
$FF^0$; finite subgroups of $k^\times$ lie in $\Fq^\times$, so $\chi$ has order
dividing $q-1$.  At each prime $\lambda$, multiplying $e_0$ by an element of
$k^\times$ with the opposite order at $\lambda$ makes it a unit frame there,
since its affine divisor is invariant on the geometric orbit; this does not
change $\chi$.  At level $\lambda^m$ use the evaluation trivialization of
each determinant line from Lemma~\ref{lem:fund}(c).  It sends the determinant
of the chosen motive frame to $\det\cU$ and is compatible with Frobenius.
The Galois multiplier of this determinant value is
$\det\bar\rho_{\phi,\lambda^m}$ in the row-evaluation convention, and
likewise for $\phi^0$.  The quotient trivialization sends $e_0$ to a
$\sigma_q$-fixed unit of $\overline F\otimes A/\lambda^m$, hence to an
element of $(A/\lambda^m)^\times$ fixed by Galois.  Its Galois transform is
obtained by multiplying that value by
$\chi(\gamma)\det\bar\rho_{\phi,\lambda^m}(\gamma)/
\det\bar\rho_{\phi^0,\lambda^m}(\gamma)$.  Thus
$\det\bar\rho_{\phi,\lambda^m}=\chi^{-1}\det\bar\rho_{\phi^0,\lambda^m}$ on
$G_{FF^0}$, with $\chi$ reduced at the level.  On the
kernel of $\chi$ in $G_{FF^0}$ the two determinants agree, and $\ker\chi$
has index at most $(q-1)[F:k]$ in $G_{F^0}$, so
$\det\rho_{\phi^0}(\ker\chi)$ has index at most $(q-1)D'$ in
$\det\rho_{\phi^0}(G_{F^0})$; hence
$[\Ahat^\times:\det\rho_\phi(G_F)]\le(q-1)D'[\Ahat^\times:\det\rho_{\phi^0}
(G_{F^0})]$.
\end{proof}

Proposition~\ref{prop:det} needs no hypothesis on the class group of $A$.

\subsection{\texorpdfstring{Automorphisms and Frobenius maps of type $A$}{Automorphisms and Frobenius maps of type A}}

\begin{lemma}
\label{lem:typeA}
Let $r\ge3$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item An algebraic automorphism of $\PGL_r$ over an algebraically closed
field of positive characteristic is inner, possibly composed with
$g\mapsto{}^tg^{-1}$.
\item For all sufficiently large $Q$, an automorphism of $\PSL_r(\FQ)$ is
induced by one of these two kinds of linear automorphisms and a field
automorphism of $\FQ$.
\item An isogeny $\PGL_r\to\PGL_r$ over an algebraically closed field of
positive characteristic is an automorphism as in \textup{(1)} composed with
a power $p^b$, $b\ge0$, of the Frobenius; for a Frobenius map $b\ge1$.
\end{enumerate}
\end{lemma}

For background on automorphisms of projective groups, see Schreier and van der Waerden
\cite{SvdW28}.
For background on abstract homomorphisms of simple algebraic groups, see Borel and
Tits \cite{BT73}.  We prove all three assertions below.

\begin{proof}
\emph{Transvections are recognizable.}  An element of projective order $p$
has a unipotent representative.  For a unipotent matrix whose Jordan
partition has column lengths $b_1,b_2,\dots$, the commuting matrices form a
space of dimension $\sum b_i^2$ (maps between Jordan blocks of lengths
$\alpha,\beta$ commuting with the nilpotent part form a space of dimension
$\min(\alpha,\beta)$).  For a transvection this is $d=(r-1)^2+1$, and for any
other nonidentity unipotent the first column length is at most $r-2$, so it
is at most $r(r-2)=d-2$.  Algebraically, transvections are the nonidentity
elements of order $p$ with the largest centralizer dimension.  Over $\FQ$,
the units in the commuting algebra of a transvection number at least
$(1-r/Q)Q^d$, and passing to $\SL_r$ and to the projective quotient divides
by at most $r(Q-1)$, while the other elements of order $p$ have at most
$Q^{d-2}$ projectively commuting lifts; so for large $Q$ the transvections
are again characterized by centralizer size.

\emph{Incidence.}  A transvection is $I+v\alpha$ with $\alpha(v)=0$, with
centre $[v]$ and axis $\ker\alpha$.  The product of two nonidentity
transvections is a transvection or the identity exactly when their centres
or their axes coincide: if both pairs are independent,
$(I+v\alpha)(I+w\beta)-I=v\alpha+(w+\alpha(w)v)\beta$ has rank two, and the
product fixes the nonzero common kernel of $\alpha,\beta$ (as $r\ge3$), so it
is not a scalar multiple of a transvection either.  The maximal cliques of
this relation are the transvections with a given centre or a given axis,
and their intersections give the incidence of points and hyperplanes: a
clique of a centre $P$ meets the clique of an axis $H$ exactly when
$P\subseteq H$.  Same-type maximal cliques are disjoint, and the graph on
maximal cliques, with an edge when two meet, is the incidence graph of
points and hyperplanes, which is connected since $r\ge3$; so an
automorphism preserves the two types or exchanges them; compose with the
contragredient in the second case.  The induced bijections of points and
of hyperplanes then preserve incidence in both directions, so by
Lemma~\ref{lem:ftpg} the map on points is induced by a semilinear bijection
of the space of column vectors, with respect to a field automorphism $f$
of the base field.
The
group automorphism is determined by its action on the centre cliques, since
the group acts faithfully on points.  Over a finite field $f$ is a power of
$p$.  For an algebraic automorphism, its restriction to a root group, after
removing the linear and contragredient factors, is a polynomial automorphism
of the affine line with polynomial inverse, hence of degree one, so $f$ is the
identity.  This proves (1) and (2).

\emph{Isogenies.}  Put $G=\PGL_r$ over the algebraically closed
field $K$, and let $\alpha\colon G\to G$ be an isogeny.
It induces a bijection on $K$-points.  Indeed it is surjective there,
and the conjugacy orbit of each point of the finite kernel is connected,
hence a singleton.  Thus the kernel on points is central and is
trivial by Lemma~\ref{lem:linear}(2).
For $g\in G(K)$ it therefore maps $C_G(g)(K)$ onto
$C_G(\alpha(g))(K)$.  The induced morphism of reduced centralizers
is finite and surjective, by finiteness of the isogeny and surjectivity
on closed points.  In particular their dimensions agree.
For a unipotent representative $u$, a conjugate equal to $cu$ must
have $c=1$ by comparison of eigenvalues.  Thus the projective
centralizer has dimension $\sum_i b_i^2-1$ in the notation above.
The bijection preserves order and centralizer dimension in both
directions, so it preserves the transvections.

The incidence argument therefore applies to this bijection.
Indeed the incidence graph is connected since any two points lie in a
hyperplane and each hyperplane contains a point.  Its two classes
are consequently preserved or interchanged globally.  After composing
on the target with the contragredient if necessary, the induced bijection
$s$ of points and the induced bijection $s'$ of hyperplanes satisfy
$P\subseteq H$ if and only if $s(P)\subseteq s'(H)$, since the centre clique
of $P$ meets the axis clique of $H$ exactly when $P\subseteq H$ and the
bijection maps cliques to cliques in both directions.
By Lemma~\ref{lem:ftpg}, $s$ is induced by a semilinear bijection of $K^r$.
Conjugation carries the clique with centre $P$ to the clique with
centre $gP$, so $s(gP)=\alpha(g)s(P)$ for the adjusted map.
By faithfulness on points, after also removing an inner automorphism
on the target, $\alpha$ acts on matrix entries by a field
automorphism $f$ of $K$.

In particular $[I+xE_{12}]$ goes to $[I+f(x)E_{12}]$.
The ratio of entries $(1,2)$ and $(1,1)$ is regular on the chart
containing this image, so $f$ is given on $\mathbb A^1$ by a
polynomial $P$.  As $K$ is infinite, $P(XY)=P(X)P(Y)$ is a polynomial
identity.  Comparing the coefficients of $X^iY^j$ for $i\ne j$
shows that at most one coefficient of $P$ is nonzero.  Since
$P(1)=1$ and $P(0)=0$, we have $P(X)=X^m$ with $m>0$.
Write $m=p^b d$ with $p\nmid d$.  If $d>1$, a nontrivial $d$-th
root of unity would map to $1$, contradicting injectivity.
Thus $m=p^b$.  Equality on $K$-points gives equality of morphisms
since $G$ is reduced.  Restoring the target automorphisms gives
\textup{(3)}.  If $\alpha$ is a Frobenius map, $b=0$ is impossible,
since an iterate would then be both an automorphism and a standard
Frobenius, whose differential is zero.
\end{proof}

\subsection{Large residual images}

For a normalized module over its coefficient field $F_0=k(g_1,\dots,
g_{R-1})$ of degree at most $D'$, write $\kappa_\lambda=A/\lambda$.

\begin{proposition}
\label{prop:residual}
There is $N_0=N_0(A,r,D')$ such that, for every normalized Drinfeld
$A$-module $\phi$ of rank $r$ with $\End_{\kbar}(\phi)=A$ over its
coefficient field $F_0$ with $[F_0:k]\le D'$, one has
$\bar\rho_{\phi,\lambda}(G_{F_0})\supseteq\SL_r(\kappa_\lambda)$ whenever
$\deg\lambda>N_0$.
\end{proposition}

\begin{proof}
Suppose not, and take failures with $\deg\lambda_n\to\infty$.  A
subsequence of bounded height consists, by Northcott, of finitely many
modules, and Fact~\ref{fact:PR} for each of them excludes unbounded
exceptional degrees; so we may assume $H_n\to\infty$.  Let
$Q_n=\#\kappa_{\lambda_n}=p^{m_n}$ and let $\Gamma_n\subseteq\PGL_r(\Fbar)$ be
the projective residual image.  If infinitely often some $\Gamma_n$-invariant
subspace in the representation $\beta_{LP}$ of Fact~\ref{fact:LP} is not
$\PGL_r$-invariant, then $\Gamma_n$ satisfies a nonzero equation of bounded
degree, namely that the matrix of $\beta_{LP}$ maps that subspace into
itself, one of whose coordinates is not identically zero on the group;
Corollary~\ref{cor:incidence}(a) excludes this.  Otherwise
Fact~\ref{fact:LP} and Lemma~\ref{lem:typeA}(3) give
\begin{equation}\label{eq:sandwich}
  (G^{\Phi_n})^{\rm der}\subseteq\Gamma_n\subseteq G^{\Phi_n},\qquad
  \Phi_n(g)=\delta_n\bigl(g^{(p^{b_n})}\bigr),
\end{equation}
with $G=\PGL_r$, $b_n\ge1$ and $\delta_n$ inner, possibly composed with the
contragredient.  Write $q=p^f$ and $b_n=fj_n+a$ with $0\le a<f$, and pass to
fixed $a$ and a fixed contragredient choice.  Take the two coefficient maps
$t_{1,n}\colon A\to\kappa_{\lambda_n}\subseteq\Fbar$ and
$t_{2,n}=t_{1,n}^{(q^{j_n})}$; both fix $\Fq$, and on the two observations the
relation \eqref{eq:sandwich} reads $g_1=\delta_n(g_2^{(p^a)})$, an equation of
bounded degree on $G\times G$ whatever $j_n$ (the conjugating matrix affects
coefficients only).  If the two maps are not eventually related by a fixed
nonnegative power of the $q$-Frobenius in either direction,
Corollary~\ref{cor:incidence}(b) excludes this.  Otherwise pass to a
subsequence with one fixed $q$-power $q^j$ relating the maps in one fixed
direction.  Substitution gives a bounded-degree equation on one group.
If it is a nonidentity for infinitely many indices, restrict to them and
apply Corollary~\ref{cor:incidence}(a) for a contradiction.  For an identity
of the form $g=\delta_n(g^{(p^{fj+a})})$, comparison of differentials
forces $j=a=0$.  In the reverse direction the identity is
$g^{(q^j)}=\delta_n(g^{(p^a)})$.  Cancel the smaller common Frobenius power
on algebraically closed points, applying its inverse to the coefficients
of $\delta_n$ as well.  Comparison of differentials then forces $fj=a$,
hence $j=a=0$ since $0\le a<f$.  In either direction the identity now gives
$\delta_n=1$.  In that case
$m_n\mid b_n$ and $\Phi_n$ is the $p^{b_n}$-power map in the given coordinates,
so $\Gamma_n\supseteq\PSL_r(\mathbb{F}_{p^{b_n}})\supseteq\PSL_r(\kappa_{
\lambda_n})$.  Finally, a subgroup of $\GL_r(\kappa_\lambda)$ whose projective
image contains $\PSL_r(\kappa_\lambda)$ contains the commutators of lifts of
elements of $\SL_r(\kappa_\lambda)$, which do not depend on the scalars, and
$\SL_r(\kappa_\lambda)$ is perfect; so it contains $\SL_r(\kappa_\lambda)$,
contrary to the choice of the sequence.
\end{proof}

\begin{remark}
\label{rem:extra-constants}
Take $A=\Fq[T]$, $k=\Fq(\theta)$ and the normalized module
$\phi_T=\theta+\tau^r$, where $r\ge3$.  It has $F_0=k$ and $H(\phi)=0$.
Multiplication by $\mathbb F_{q^r}$ commutes with $\phi_T$ and embeds
$\mathbb F_{q^r}$ in the geometric endomorphism ring.  At a prime
$\lambda$ of degree $n\equiv 1\pmod r$, these multiplications give a
unital embedding of $\mathbb F_{q^r}$ into
$\End_{\kappa_\lambda}(\phi[\lambda])$, since $\phi[\lambda]$ is nonzero.
The embedded field cannot consist of scalars, since $r\nmid n$.
The residual Galois image acts by conjugation on this field through the
cyclic action on constants, so its commutator subgroup centralizes the
field.  If the residual image contained the perfect group
$\SL_r(\kappa_\lambda)$, its commutator subgroup would contain that group.
Commuting with the elementary matrices would then force the embedded field
to consist of scalars.  There are irreducible polynomials of arbitrarily
large degrees $n\equiv 1\pmod r$.  Reduction at the same primes rules out
the local and product conclusions of Propositions~\ref{prop:locallift}
and~\ref{prop:indep} when the geometric endomorphism hypothesis is omitted.
\end{remark}

\section{Lifting and independence at large primes}
\label{sec:jets}

Let $\cO=\kappa[[u]]$ with $\kappa=\FQ$, and
$K(j)=\ker(\SL_r(\cO)\to\SL_r(\cO/u^j))$.  For $j\ge1$,
\begin{equation}\label{eq:layer}
  K(j)/K(j+1)\cong\fsl_r(\kappa),\qquad 1+u^jX\mapsto X\bmod u ,
\end{equation}
by the determinant expansion, and every class lifts (root matrices and
diagonal matrices with entries $1+u^ja$, $(1+u^ja)^{-1}$).  For $i,j\ge1$,
\begin{equation}\label{eq:bracket}
  [1+u^iX,1+u^jY]\equiv1+u^{i+j}[X,Y]\pmod{u^{i+j+1}},
\end{equation}
and for $r\ge3$ the brackets span $\fsl_r$, by $[E_{ik},E_{kj}]=E_{ij}$ and
$[E_{ij},E_{ji}]=E_{ii}-E_{jj}$, including the scalars when $p\mid r$.  Hence
\begin{equation}\label{eq:Kij}
  \overline{[K(i),K(j)]}=K(i+j),
\end{equation}
taking brackets of $K(i)$ with $K(l-i)$ in each layer $l\ge i+j$ and
correcting the higher layers successively; the same holds for a finite
product of such rings.

Let $H\subseteq\GL_r(\cO)$ be compact with residual image containing
$\SL_r(\kappa)$, and let $W_H\subseteq M_r(\kappa)$ be the additive
first-layer image of $H\cap(1+uM_r(\cO))$.

\begin{lemma}
\label{lem:firstlayer}
If $W_H$ contains a nonscalar matrix, then the closed commutator subgroup
$D(H)$ is $\SL_r(\cO)$.
\end{lemma}

\begin{proof}
The residual derived image is $\SL_r(\kappa)$, and the first layer of
$D(H)$ contains the conjugation differences of $W_H$ under $\SL_r(\kappa)$,
hence all of $\fsl_r(\kappa)$ by Lemma~\ref{lem:linear}(3), even though $W_H$ is
only an $\mathbb{F}_p$-space.  Induction with \eqref{eq:bracket} fills every
layer, and $D(H)$ is closed.
\end{proof}

\begin{lemma}
\label{lem:detcase}
If $p\mid r$ and $[\cO^\times:\det H]\le C_{\det}$, then $W_H$ is not
contained in the scalars once $Q>C_{\det}$.
\end{lemma}

\begin{proof}
With the constant section of the residue field, $z_0+uz_1\mapsto z_1/z_0$ is a
surjective homomorphism from $(\cO/u^2)^\times$ to $(\kappa,+)$, and its
composite with $\det$ on the first congruence layer is $X\mapsto\tr X$.  If
$W_H$ is scalar and $p\mid r$, this composite vanishes on the residual kernel,
so it factors through the residual group, which contains the perfect group
$\SL_r(\kappa)$ with quotient of order prime to $p$ and so has no nonzero
homomorphism to $(\kappa,+)$.  Then $\det H$ lies in a subgroup of index
$Q$, which is impossible.
\end{proof}

\begin{lemma}
\label{lem:jetsection}
For $Q$ sufficiently large and $p\nmid r$, a subgroup of
$\GL_r(\kappa[u]/u^2)$ with residual image containing $\SL_r(\kappa)$ and
scalar first kernel has projective image conjugate in $J^1\PGL_r(\kappa)$ to
a subgroup of the constant $\PGL_r(\kappa)$.
\end{lemma}

\begin{proof}
A representative reducing to a scalar can be scaled to $1+uX$; its
commutator with a lift of a residual special linear element reduces to $1$
and has first term the conjugation difference of $X$, which is scalar, so
the class of $X$ in $\fpgl_r$ is invariant under $\SL_r(\kappa)$ and is zero
by Lemma~\ref{lem:linear}.  So the reduction map on the projective image is
injective and we have a section over the residual projective image.  On the
determinant-one diagonal torus, of order prime to $p$, the difference of the
section from the constant section is a cocycle in $\fpgl_r$, which is a
coboundary: for $c(gh)=c(g)+gc(h)$ the average $b=|T|^{-1}\sum_{h\in T}c(h)$
satisfies $c(g)=b-gb$.  The lift of $u_{ij}(x)$ centralizes the subtorus with
equal $i$-th and $j$-th entries; for large $Q$ the characters separate the
$i,j$ block from the other directions, so it has that block and scalar
diagonal entries elsewhere, and the projective commutation scalar, a
homomorphism from that subtorus, of order prime to $p$, to the $p$-group
$1+u\kappa$ (it reduces to $1$ since the reduction is a transvection
commuting with the subtorus), is trivial.  Normalizing an outside entry to $1$
and using that the torus realizes every scaling $x\mapsto ax$, the block for
$x\ne0$ is
$\begin{pmatrix}1+ua_0&(1+ub_0)x\\ uc_0/x&1+ud_0\end{pmatrix}$ with the outside
entries independent of $x$; the group law on the root group gives $c_0=0$,
the diagonal entries are idempotents and so equal $1$, and the lift is
$u_{ij}((1+ub_{ij})x)$.  Relation \eqref{eq:commid} gives
$b_{ik}=b_{ij}+b_{jk}$, so $b_{ij}=b_i-b_j$, and a diagonal first-layer
conjugation makes every root group constant.  The section is then constant
on $\PSL_r(\kappa)$.  For any element of the image, its conjugation on this
normal subgroup agrees with that of its constant residual representative;
their quotient lies in the first layer and centralizes $\SL_r(\kappa)$, so
it is trivial.
\end{proof}

For $r=3$ the character separating the outside index from the equal pair is
a cube, nontrivial on $\kappa^\times$ once $Q-1>3$; for fixed $r$ the finitely
many relevant nonzero integral characters are separated for all large $Q$.

\begin{proposition}
\label{prop:locallift}
For all primes $\lambda$ of sufficiently large degree, uniformly for
normalized Drinfeld $A$-modules $\phi$ of rank $r$ with
$\End_{\kbar}(\phi)=A$ over their coefficient fields $F_0$ with
$[F_0:k]\le D'$, the closed commutator subgroup of
$H_\lambda=\rho_{\phi,\lambda}(G_{F_0})$ is $\SL_r(A_\lambda)$.
\end{proposition}

\begin{proof}
For these modules with $\End_{\kbar}(\phi)=A$,
Proposition~\ref{prop:residual} gives residual containment.  If $p\mid r$,
Lemmas~\ref{lem:detcase} and~\ref{lem:firstlayer} with
Proposition~\ref{prop:det} give the result.  If $p\nmid r$ and scalar first
layers occurred at growing residue degrees, a bounded-height subsequence
would be excluded by Fact~\ref{fact:PR} and Northcott; on an escaping one,
Lemma~\ref{lem:jetsection} places the projective first jets in conjugates of
the constant subgroup of $J^1\PGL_r$, proper algebraic subgroups of bounded
equation degree since only the conjugating coefficients vary.  Outside the
finitely many primes ramified over $T$, the first-jet coefficient map is
the derivative in $t$, and its reduction modulo $\lambda^2$ agrees with the
canonical description; the constant subgroup
$\PGL_r(\kappa_\lambda)\subseteq\PGL_r(A/\lambda^2)$ does not depend on the
identification, since $A/\lambda^2$ has a unique coefficient field
($\kappa_\lambda$ is perfect) and two identifications with
$\kappa_\lambda[\epsilon]$ over it differ by $\epsilon\mapsto c\epsilon$.
Corollary~\ref{cor:incidence}(d) excludes this, so
Lemma~\ref{lem:firstlayer} applies.
\end{proof}

\begin{lemma}
\label{lem:simplequot}
For $r\ge3$, $\SL_r(A_\lambda)$ is perfect and its only nontrivial
continuous finite simple quotient is $\PSL_r(\kappa_\lambda)$.  For fixed $q,r$, simple
quotients at two primes have equal order only if the residue degrees are
equal.
\end{lemma}

\begin{proof}
A simple quotient of a perfect group is nonabelian, and the first congruence
kernel is pro-$p$, with solvable finite images, so it is killed; residual
simplicity modulo scalars gives the first assertion.  With
\begin{equation}\label{eq:PSLorder}
  \#\PSL_r(\FQ)=\frac{Q^{r^2-1}\prod_{i=2}^r(1-Q^{-i})}{\gcd(r,Q-1)},
\end{equation}
where the product is at least $1/2$ and the denominator at most $r$, the
smallest possible order at $Q'\ge qQ$ exceeds even $\#\SL_r(\FQ)$, since
$q^{r^2-1}/(2r)>1$.
\end{proof}

\begin{proposition}
\label{prop:indep}
There is a degree threshold depending only on $A,r,D'$ such that, for
every normalized Drinfeld $A$-module $\phi$ of rank $r$ with
$\End_{\kbar}(\phi)=A$ over its coefficient field $F_0$ with
$[F_0:k]\le D'$, the closed commutator subgroup of $\rho_\phi(G_{F_0})$
projects onto $\prod_\lambda\SL_r(A_\lambda)$ over the primes $\lambda$ of
degree above the threshold.
\end{proposition}

\begin{proof}
For these modules with $\End_{\kbar}(\phi)=A$,
Proposition~\ref{prop:locallift} gives the full local commutator
projections at large primes.  First exclude a graph identification of the
simple quotients at two distinct large primes.  At different residue degrees this
is impossible by Lemma~\ref{lem:simplequot}.  At equal degrees a graph is an
isomorphism of the two groups $\PSL_r$, normalized by the Galois image since
the derived group is normal.  Identifying the residue fields over $\Fq$, by
Lemma~\ref{lem:typeA}(2) it is induced by an inner or contragredient linear
map and a field automorphism $p^b$, and by equivariance and
Lemma~\ref{lem:linear}(2) the two full projective Galois actions satisfy the
same identity.  Were there such identifications at unbounded degrees, the
bounded-height case is excluded by Fact~\ref{fact:PR}; on the escaping case
write $b=fj+a$ with $0\le a<f$ and put $q^j$ into the second coefficient
embedding as in the proof of Proposition~\ref{prop:residual}.
The remaining relation of
bounded degree on $\PGL_r\times\PGL_r$ involves two distinct primes, whose
coefficient maps are not related by a $q$-Frobenius power, since that would
give the same prime; Corollary~\ref{cor:incidence}(b) excludes it.  For the
product: a closed subgroup of a product of two profinite groups surjecting
onto both identifies the quotients by the two kernels, and if it is proper
this common quotient has a nontrivial continuous finite simple quotient.  A
nontrivial continuous finite simple quotient of a finite product of perfect
groups comes from one factor,
since commuting normal images cannot both be nontrivial in a nonabelian
simple group.  The excluded identifications and Lemma~\ref{lem:simplequot}
give the full image on every finite product, and closedness gives the
infinite product.
\end{proof}

\section{An openness criterion for compact subgroups}
\label{sec:compact}

Let $I$ index a finite nonempty set of distinct coefficient primes, with
local fields $K_i=\kappa_i((u_i))$ and local rings $\cO_i=\kappa_i[[u_i]]$.
Let $\Gamma$ be a closed subgroup of $\prod_{i\in I}\GL_r(\cO_i)$, with
projective projections $\bar\Gamma_i$.  Let $\cV$ be as in
Lemma~\ref{lem:linear}(4), $n=\dim\cV$, and
$\eta\colon\PGL_r\to\GL(\cV)$ its adjoint representation in a prime-field
basis.  A \emph{coefficient embedding} below includes its map on $A$, with
the constants adjusted to fix $\Fq$ as explained after the statement.

\begin{proposition}
\label{prop:compact}
Suppose:
\begin{enumerate}[label=\textup{(\roman*)}]
\item each $\bar\Gamma_i$ is Zariski dense in $\PGL_{r,K_i}$;
\item the first jets of these projections, obtained by differentiation in a
local parameter from $A$, are Zariski dense in $J^1\PGL_{r,K_i}$;
\item for any two continuous embeddings of $K_{i_1}$ and $K_{i_2}$
into a common finite local extension, with $i_1=i_2$ allowed, suppose that
after adjustment of the constants the two coefficient maps are not
related by a power of the $q$-Frobenius in either direction.  Then the
simultaneously embedded projective group is not contained in a proper
algebraic subgroup of $\PGL_r\times\PGL_r$.
\end{enumerate}
Then the closed commutator subgroup $D(\Gamma)$ is open in
$\prod_i\SL_r(\cO_i)$.
\end{proposition}

In (iii) identify the target copy of $\Fq$ by the first embedding and
adjust the second by a $p^a$-power, $0\le a<f$, to agree with the first
on $\Fq$.  Test the simultaneous group after this adjustment.

\subsection{A separating small element}

Put $\cA=\prod_iM_n(\cO_i)$ and let
\begin{equation}\label{eq:RGamma}
  R_\Gamma=\overline{\spann_{\mathbb{F}_p}\{(\eta(\bar\gamma_i))_i:\gamma\in
  \Gamma\}}\subseteq\cA ,
\end{equation}
a closed unital subring.

\begin{lemma}
\label{lem:separating}
Under \textup{(i)} and \textup{(ii)}, $R_\Gamma$ contains an element
$A_*=(A_i)_i$ such that each $A_i$ has entries of positive valuation, is
invertible over $K_i$, has $n$ distinct eigenvalues in a separable closure,
and each eigenvalue $\lambda$, in its field $E\supseteq K_i$, is not a
$p$-th power in $E$.
\end{lemma}

\begin{proof}
For an absolutely irreducible representation over an algebraically closed
field, the span of the group matrices is the full matrix algebra (the image
of the generated algebra on an independent tuple $(v_1,\dots,v_b)$ is a
submodule of $V^b$; if proper, a nonzero homomorphism to $V$ kills it, its
components are scalars by Schur's lemma, and evaluating at the identity
contradicts independence).  Hence a nonzero subspace of the matrix algebra
stable under independent left and right group multiplications is the whole
algebra.  The span of the tangent spaces of $\eta(\PGL_r)$ at all its points
is such a subspace, nonzero by Lemma~\ref{lem:linear}(4), so a finite list of
tangent spaces spans, and for $m$ large the map
\begin{equation}\label{eq:summap}
  (g_1,\dots,g_m)\longmapsto\sum_{j=1}^m(\eta(g_j)-I)
\end{equation}
has surjective differential on a nonempty open set and is dominant; so is
the induced map on first jets, whose derivative component can be chosen
freely over a fixed value.  In the target, the conditions on a matrix
$A_1$ and its derivative $A_1'$ that $\det A_1\ne0$, that the characteristic
polynomial $P$ is separable, and that $P$ has no root in common with the
polynomial $\partial P$ determined by $A_1'$, are nonvanishing conditions,
satisfied by a diagonal matrix with distinct nonzero entries and derivative
$I$.  At a root $\lambda$ of such a $P$, extending the derivation through the
separable extension gives $\partial\lambda=-(\partial P)(\lambda)/P'(\lambda)\ne0$,
so $\lambda$ is not a $p$-th power.  The subgroup of $\Gamma$ congruent to the
identity modulo a fixed positive power of the parameters in all factors has
finite index, and its jet projections are still dense, since finitely many
translates of a proper closed subgroup cannot cover a connected group.  To
choose one tuple for all factors at once, embed the fields in a common
algebraically closed field and take the identity component of the Zariski
closure of the joint jet image; it projects onto each jet group, its tuple
varieties are irreducible, and the preimages of the nonempty open
conditions meet; the joint subgroup is dense in that component (after
intersecting with it), so a tuple of actual elements satisfies all
conditions.  The corresponding sum \eqref{eq:summap} lies in $R_\Gamma$, is
small because the elements are deep congruence elements, and has the
required properties.
\end{proof}

Without the jet condition, a small regular element over $K_i^p$ would not
have this property.

\subsection{An open adjoint order}

Let $\cO_*=\mathbb{F}_p[[X_*]]$ and $K_*=\mathbb{F}_p((X_*))$, and make $\cA$ a
\emph{left} $\cO_*$-module by $X_*M=A_*M$; the series converge because $A_*$
is small, and $A_*$ need not be central.

\begin{lemma}
\label{lem:order}
Under \textup{(i)}--\textup{(iii)} there is an integer $L$ with
$\prod_iu_i^LM_n(\cO_i)\subseteq R_\Gamma$.
\end{lemma}

\begin{proof}
Since each $A_i$ is invertible over $K_i$, $\cA/A_*\cA$ is finite, and
successive reduction shows that $\cA$ is a finite $\cO_*$-module; $R_\Gamma$
is a closed $\cO_*$-submodule.  Inverting $X_*$ gives
$\cL:=\cA[1/X_*]=\prod_iM_n(K_i)$.  The right action of $\Gamma$ on $\cL$
through the matrices $\eta(\bar\gamma_i)$ commutes with the left scalars, so
it is $K_*$-linear.  Let $E_i=K_i[A_i]$, a product of finite separable field
extensions of $K_i$ by the distinct eigenvalues; the column space $K_i^n$ is
free of rank one over $E_i$.  Each field factor of $E_i$ is a finite
extension of $K_*$ through $X_*\mapsto\lambda$, finite because $\lambda$ is
nonzero of positive valuation, and separable because $\lambda$ is not a
$p$-th power (a complete discretely valued field of characteristic $p$ with
perfect residue field has $p$-rank one).  Over an algebraic closure
$\Omega_*$ of $K_*$,
\begin{equation}\label{eq:rowdecomp}
  \Omega_*\otimes_{K_*}\cL=\bigoplus_{(i,\omega)}\Omega_*^{\,n,*},
\end{equation}
over the $K_*$-embeddings $\omega$ of the field factors of $E_i$ into
$\Omega_*$; on the summand $(i,\omega)$ the action is right multiplication by
$\iota(\eta(\bar\gamma_i))$ with $\iota=\omega|_{K_i}$.  Each summand is simple,
by (i) and Lemma~\ref{lem:linear}(4), Zariski density being preserved by the
field embedding.  Two indices with the same $i$ and the same $\iota$ coincide,
since $E_i$ is generated by $K_i$ and $A_i$ and $\omega(A_i)=X_*$.  Suppose two
different summands are isomorphic, by $D\in\GL_n(\Omega_*)$:
\begin{equation}\label{eq:equiv}
  \eta(\iota_2(\bar\gamma_{i_2}))=D\,\eta(\iota_1(\bar\gamma_{i_1}))\,D^{-1}
  \qquad(\gamma\in\Gamma).
\end{equation}
All the data lie in a finite extension of $K_*$, which is finite over each $\iota_k(K_{i_k})$, so (iii) applies, and the embeddings are
continuous.  Identify the target copy of $\Fq$ by the first embedding and
adjust the second by a $p^a$-power to agree on $\Fq$.  This raises the
right-hand side of \eqref{eq:equiv}, including $D$, to the same power.
Since $\eta$ is defined over $\mathbb{F}_p$, the adjusted relation is a
proper algebraic subgroup equation on $\PGL_r\times\PGL_r$ (its fibres over
the first factor are finite since $\eta$ has trivial kernel), so by (iii)
the two coefficient maps are related by a power of the $q$-Frobenius.  Then
their centres on $X$ coincide, so $i_1=i_2$, the relation extends to
$K_{i_1}$ by continuity, and the unadjusted embeddings differ by a $p$-power
$p^b$; $b=0$ would give equal embeddings, already excluded, and $b>0$ would
make $\eta$ and its $p^b$-Frobenius twist conjugate on a Zariski dense
subgroup, hence as algebraic maps, although their differentials are
nonzero and zero respectively.  So the summands are pairwise
nonisomorphic.  Now $\Omega_*\otimes_{K_*}R_\Gamma[1/X_*]$ is a right submodule
of \eqref{eq:rowdecomp} with nonzero projection to each summand, since it
contains the identity tuple; in a finite direct sum of pairwise
nonisomorphic simple modules such a submodule is everything.  Hence
$R_\Gamma[1/X_*]=\cL$, the finitely generated $\cO_*$-module
$\cA/R_\Gamma$ is torsion and killed by some $X_*^c$, so $A_*^c\cA\subseteq
R_\Gamma$, and since each $A_i^c$ is invertible over $K_i$ there is $L$ with
$A_i^cM_n(\cO_i)\supseteq u_i^LM_n(\cO_i)$.
\end{proof}

A left scalar ring and a right group action are used so that no open
central subring needs to be found.

\subsection{From the order to congruence subgroups}

For an integral matrix $g$ put
$d_i(g)=\sup\{m\ge1:g\ \text{is scalar modulo}\ u_i^m\}$, with $0$ if it is not
scalar in the residue group and $+\infty$ if it is scalar.  For
$g\in\SL_r(\cO_i)$ of actual linear depth at least $m$, $g-I$ modulo
$u_i^{2m}$ is trace-free and multiplication becomes addition; projecting
away the scalar trace-free direction gives a vector in
\begin{equation}\label{eq:depthvec}
  u_i^m\cV(\cO_i/u_i^{2m}),
\end{equation}
which vanishes if and only if $g$ is projectively scalar at depth $2m$,
compatibly with conjugation through $\eta$.  More precisely, if this vector has valuation $t<2m$ then $d_i(g)=t$, since a trace-free matrix congruent to a scalar modulo $u_i^{t}$ is congruent to a trace-free scalar.

\begin{lemma}
\label{lem:depth}
Assume \textup{(i)}--\textup{(iii)} of Proposition~\ref{prop:compact} and
take $L\ge0$ from Lemma~\ref{lem:order}.
There is $C$ such that for each $i$ and every $g\in\Gamma$ of finite
projective depth $m>C$ at $i$, some commutator $h=[\gamma,g]\in D(\Gamma)$ has
actual linear depth at least $m$ at $i$, with vector in \eqref{eq:depthvec}
of valuation at most $m+C$; if the projective depths of $g$ at the other
factors are at least $b$, so are the actual depths of $h$ there.  If
moreover $m>C+L$, there is $g_1\in D(\Gamma)$ with
\begin{equation}\label{eq:depthstep}
  m+L\le d_i((g_1)_i)\le m+C+L,\qquad d_j((g_1)_j)\ge2b\quad(j\ne i).
\end{equation}
\end{lemma}

\begin{proof}
The linear maps $\fpgl_r\to\cV$, $Y\mapsto\operatorname{Ad}(\bar\gamma_i)Y-Y$
modulo the scalar trace-free direction, have zero common kernel, since a
nonzero projective class fixed by the dense adjoint image would, by density, span a conjugation-stable space of classes containing the image of $\fsl_r$ (Lemma~\ref{lem:linear}(3)), although the class of $E_{12}$ is moved by $I+E_{21}$; finitely many of them already have zero common
kernel, and a nonzero maximal minor of the stacked map gives: for a vector
of valuation $m$ some image has valuation at most $m+C$.  Writing
$g_i=c(I+X)$ with a scalar unit $c$ and $X$ of exact projective order $m$,
the commutator is $I+\operatorname{Ad}(\bar\gamma_i)X-X$ modulo $u_i^{2m}$,
which gives the first assertions.  This matrix calculation in factor $i$
also applies to any $g_i\in\GL_r(\cO_i)$ with the indicated finite
projective depth, with the conjugating element drawn from the projection
of $\Gamma$.  The addition rule \eqref{eq:depthvec}
holds independently at precision $2m$ in factor $i$ and $2b$ in the others.
By Lemma~\ref{lem:order} the order contains the tuple with $u_i^LI_n$ at $i$
and $0$ elsewhere; approximate it modulo $u_i^{m}$ at $i$ and modulo $u_j^{b}$ at $j\ne i$ (enough, since the vectors of $h$ have valuation at least $m$ at $i$ and at least $b$ elsewhere) by an
$\mathbb{F}_p$-combination of conjugation matrices of $\Gamma$, and realize the
combination by a product of conjugates of $h$ and their inverses, which lies
in $D(\Gamma)$ and whose vectors are the corresponding combinations.  Its
noncentral part at $i$ has valuation between $m+L$ and $m+C+L$, less than
$2m$, and its other components are scalar modulo $u_j^{2b}$.
\end{proof}

\begin{lemma}
\label{lem:normalopen}
Assume \textup{(i)}--\textup{(iii)} of Proposition~\ref{prop:compact} and
take $L\ge0$ from Lemma~\ref{lem:order}.
Let $N\subseteq\SL_r(\cO_i)$ be a closed subgroup normalized by the
projection of $\Gamma$.  If its projective image is nontrivial, $N$ is open.
\end{lemma}

\begin{proof}
The projective Zariski closure of $N$ is normal under the dense projective
image of $\Gamma$, hence normal in $\PGL_r$; it is not a nontrivial finite
normal subgroup, $\PGL_r$ being connected and centreless, so it is all of
$\PGL_r$, and $N$ has noncentral elements of arbitrarily large projective
depth.  Choose $g\in N$ of finite projective depth $m$ much larger than
$C+L$.  The hypotheses on $\Gamma$ and this depth allow the first
commutator construction of Lemma~\ref{lem:depth}, with the commutator
lying in $N$ by normalization.  It gives a vector in \eqref{eq:depthvec}
of order between $m$ and $m+C$.  Applying the $i$-component of the order,
through products of conjugates by the projection of $\Gamma$, gives all
classes of $\cV$ at every order $j$ with $m+C+L\le j<2m$ and zero
noncentral part below.  When $p\mid r$ the lifts may have a shallower scalar
part, which is discarded by writing them as a scalar unit times
$I+u_i^jX+\cdots$; scalars do not affect commutators, and the brackets of the
$X$'s span $\fsl_r(\kappa_i)$, including the scalars, by \eqref{eq:bracket}.
For $j,j+1$ in that interval, commutators give elements of $N$ of linear
depths $2j$ and $2j+1$ with full leading trace-free spaces; repeated
brackets give the full leading spaces at all depths in the semigroup
generated by $2j$ and $2j+1$, which contains all large integers since they
are coprime.  Correcting leading terms successively, $N$ contains a
principal congruence subgroup.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:compact}}

Induct on $\#I$; the hypotheses pass to subsets of factors.  Let
$D_\Gamma=D(\Gamma)$ and let $D_{-i}$ be its projection to the factors other
than $i$; it is the closed commutator subgroup of the corresponding
projection of $\Gamma$, so it is open by induction.  The projective image of
$\Gamma$ is infinite in every factor, so there are tuples of arbitrarily
large minimal projective depth with a nonscalar component; choose one and
an $i$ attaining the finite minimum $m$, larger than the constants of
Lemma~\ref{lem:depth}.  Let $N_i=D_\Gamma\cap(1\times\cdots\times\SL_r(\cO_i)
\times\cdots\times1)$.  For one factor, $\Gamma$ satisfies
\textup{(i)}--\textup{(iii)}, and the chosen tuple in $\Gamma$ has finite
depth $m>C+L$, so Lemma~\ref{lem:depth} gives a noncentral element of
$N_i$.  For several, suppose $N_i$ is central.  Then the
$i$-th projective coordinate of an element of $D_\Gamma$ is determined by the
others, giving a continuous homomorphism $h\colon D_{-i}\to\PGL_r(\cO_i)$
(a surjection of compact groups is a quotient map).  Choose $j_0$ with
$K_{-i}(j_0)\subseteq D_{-i}$ and $h(K_{-i}(j_0))$ in the first projective
congruence layer, $K_{-i}$ denoting the special linear congruence subgroups of
the complement.  For $k\ge2$, \eqref{eq:Kij} gives $K_{-i}(kj_0)=\overline{[K_{-i}((k-1)j_0),K_{-i}(j_0)]}$; a commutator of elements of projective depths $a,c\ge1$ has projective depth at least $a+c$ by \eqref{eq:bracket} (scalars drop out), and $h$ is a continuous homomorphism, so by induction $h(K_{-i}(kj_0))$ has projective depth at least $k$; since $K_{-i}(b)\subseteq K_{-i}(\lfloor b/j_0\rfloor j_0)$,
\begin{equation}\label{eq:hdepth}
  h(K_{-i}(b))\ \text{has projective depth at least}\ \lfloor b/j_0\rfloor
  \qquad(b\ge j_0).
\end{equation}
The hypotheses \textup{(i)}--\textup{(iii)} hold for $\Gamma$, and each
iterate is in $D_\Gamma\subseteq\Gamma$ with finite depth at least
$m>C+L$ in factor $i$.  Applying Lemma~\ref{lem:depth} repeatedly from
the chosen tuple produces
$g_k\in D_\Gamma$ whose $i$-th projective depth lies between $m$ and
$m+k(C+L)$ and whose other projective depths are at least $2^km$; one more
commutator step makes the other actual depths at least $2^km$, with $i$-th
projective depth at most $m+k(C+L)+C$.  For large $k$ this contradicts
\eqref{eq:hdepth}.  In both cases $N_i$ is closed, normalized by the
projection of $\Gamma$, and projectively nontrivial, and $\Gamma$ satisfies
\textup{(i)}--\textup{(iii)}.  Thus $N_i$ is open by
Lemma~\ref{lem:normalopen}.  With $D_{-i}$ open this makes $D_\Gamma$ open
with index the index of $D_{-i}$ times that of $N_i$.  \qed

The derivative test of Lemma~\ref{lem:separating} is where an inseparable
coefficient subfield would cause failure: without it the scalar extension in
\eqref{eq:rowdecomp} could be nonreduced.  The scalar direction when $p\mid r$
is handled in Lemmas~\ref{lem:depth}--\ref{lem:normalopen}, without dividing
by $r$.

\section{The small primes}
\label{sec:small}

Fix a finite set $S$ of primes and put
$\cG_S=\prod_{\lambda\in S}\GL_r(A_\lambda)$, $\cS_S=\prod_{\lambda\in S}
\SL_r(A_\lambda)$, $\fa_j=\prod_{\lambda\in S}\lambda^j$, and let $K_S(j)$ be the
kernel of reduction modulo $\fa_j$ in $\cS_S$.  For a closed $H\subseteq\cG_S$
let $H(j)$ be its image modulo $\fa_j$ and
\begin{equation}\label{eq:Vj}
  V_j(H)=\{s\in\cS_S:\ s\bmod\fa_j\in H(j)\},\qquad I_j(H)=[\cS_S:V_j(H)].
\end{equation}
The finite image is taken first on purpose, since image and intersection
with a special linear group need not commute.  The $V_j$ decrease and
contain $K_S(j)$, and, $\cS_S$ surjecting onto $\SL_r(A/\fa_j)$,
$I_j(H)=[\SL_r(A/\fa_j):H(j)\cap\SL_r(A/\fa_j)]$.

\begin{proposition}
\label{prop:cert}
If $I_j(H)=I_{4j}(H)$, then $K_S(2j)\subseteq D(H)$.  Consequently, for every
$b\ge1$, either $K_S(2\cdot4^{b-1})\subseteq D(H)$ or $I_{4^b}(H)\ge2^b$.
\end{proposition}

\begin{proof}
Equality gives $V_j=V_{4j}$, so the image of $H$ modulo $\fa_{4j}$ contains
$K_S(j)/K_S(4j)$, and commutators with \eqref{eq:Kij} show that the image of
$D(H)$ contains $K_S(2j)/K_S(4j)$; each of these elements lifts to
$D(H)\cap K_S(2j)$.  Now $P=K_S(2j)$ is pro-$p$ by \eqref{eq:layer}, and its
closed commutator subgroup is $K_S(4j)$ by \eqref{eq:Kij}.  A closed proper
subgroup of $P$ stays proper in a finite $p$-group quotient and lies in a
maximal subgroup there, of index $p$, which contains the commutator
subgroup; so a closed subgroup surjecting onto $P/K_S(4j)$ is $P$.  Hence
$K_S(2j)\subseteq D(H)$.  If no equality occurs on the chain $1,4,\dots,4^b$,
each inclusion is proper and the index at least doubles at each step.
\end{proof}

The level separation $4$ is possible because $[\fsl_r,\fsl_r]=\fsl_r$ for
$r\ge3$ in every characteristic.

\begin{proposition}
\label{prop:noescape}
Fix $A,r,D'$ and $S$.  There are $I_*$ and $H_*$ such that if $\phi$ is a
normalized module over its coefficient field $F_0=k(g_1,\dots,g_{R-1})$,
with $[F_0:k]\le D'$ and geometric endomorphism ring $A$, and
$I_j(\rho_{\phi,S}(G_{F_0}))\ge I_*$ for some $j$, then $H(\phi)\le H_*$.
\end{proposition}

\begin{proof}
Otherwise there is a sequence with $H(\phi_n)\to\infty$ and indices at levels
$j_n\to\infty$ tending to infinity.  Let $\Gamma'_n\subseteq\cG_S$ be the images.
Each finite quotient has finitely many subgroups, so on a diagonal
subsequence $\Gamma'_n(j)$ is eventually constant for every $j$; these limits are
compatible and define a closed subgroup $\Gamma\subseteq\cG_S$ with those
finite images.  By Proposition~\ref{prop:det}, $\det\Gamma$ has finite index,
so each local projection of $\det\Gamma$ is open.  We verify the hypotheses
of Proposition~\ref{prop:compact}.

\emph{(1) Zariski density.}  If a projective projection lies in a proper
algebraic subgroup over an algebraic closure of its local field, one
equation is defined over a finite extension; Lemma~\ref{lem:chevalley} and
the thick construction of Section~\ref{subsec:thickfam}, applied to the
stabilized images of $\Gamma'_n$, give a thick packet invariant over the
coefficient fields after a fixed constant extension, contrary to
Corollary~\ref{cor:incidence}(c).

\emph{(2) Jet density, $p\nmid r$.}  With a parameter from $A$ of nonzero
differential at the centre and the first derivative on the completion, a
proper Zariski closure of the jet projection gives in the same way a thick
packet for $J^1\PGL_r$, using one more level of congruence for the
continuity of the derivative; this contradicts
Corollary~\ref{cor:incidence}(d).

\emph{(3) Jet density, $p\mid r$.}  Let $N\subseteq J^1\PGL_r$ be the Zariski
closure of the first jets of a projective local projection; by (1) it maps
onto $\PGL_r$.  When $p\mid r$,
\begin{equation}\label{eq:logtrace}
  \mathcal{T}\colon J^1\PGL_r\to\mathbf{G}_a,\qquad
  g+\epsilon h\longmapsto\tr(g^{-1}h)
\end{equation}
is well defined on projective matrices (a scalar unit of the dual numbers
changes the trace by $r$ times its logarithmic derivative, which is $0$) and
is a homomorphism by the product rule.  On jets of actual integral matrices
its values are the logarithmic derivatives of the determinants.  The
determinant projection is open in $\cO^\times$, so it contains $1+u^k$ for
arbitrarily large $k$ prime to $p$, whose logarithmic derivatives have
distinct orders $k-1$; so $\mathcal T(N)$ is infinite, hence dense in
$\mathbf{G}_a$.  The image of $N$ in $\PGL_r\times\mathbf{G}_a$ surjects onto
both factors and is the product, since $\PGL_r$ is perfect and simple and
$\mathbf{G}_a$ abelian.  So the additive kernel of $N\to\PGL_r$ surjects onto
the trace line of $\fpgl_r$; it is a $\PGL_r$-stable additive subgroup with a
nonzero class, so it contains the image of $\fsl_r$ by
Lemma~\ref{lem:linear}(3), hence all of $\fpgl_r$, and $N=J^1\PGL_r$.

\emph{(4) The two-embedding condition.}  Take any pair in
Proposition~\ref{prop:compact}(iii), allowing the same prime twice.
Identify the target copy of $\Fq$ by the first embedding and
postcompose the second with the $p^a$-power map, $0\le a<f$, so
that both fix $\Fq$.  Each continuous field embedding sends a
uniformizer to an element of positive finite order and the unit
group to units, since the compact image of the unit group has
trivial valuation in $\mathbb Z$.  The adjustment preserves
injectivity and multiplies the second order by $p^a$.  The target
remains finite over the adjusted image since
$[\kappa((v)):\kappa((v^{p^a}))]=p^a$ for finite $\kappa$.
Thus the restrictions to the integer rings are continuous
$\Fq$-algebra embeddings.  If the adjusted maps on $A$ are unrelated
by powers of the $q$-Frobenius in both directions, a proper
algebraic subgroup containing the adjusted simultaneous image would give precisely
Lemma~\ref{lem:obstrdata}(c2) for the limit above, contrary to
Corollary~\ref{cor:incidence}(c).

By Proposition~\ref{prop:compact}, $D(\Gamma)\supseteq K_S(m_0)$ for some
$m_0$.  Then $\Gamma\supseteq K_S(m_0)$, so the decreasing chain $V_j(\Gamma)$
has indices bounded by $[\cS_S:K_S(m_0)]$ and stabilizes; choose $j_0$ with
$I_{j_0}(\Gamma)=I_{4j_0}(\Gamma)$.  This is a condition at a finite level, so
it holds for $\Gamma'_n$ for all large $n$, and Proposition~\ref{prop:cert} gives
$K_S(2j_0)\subseteq D(\Gamma'_n)$.  All $I_{j_n}(\Gamma'_n)$ are then bounded by
$[\cS_S:K_S(2j_0)]$, a contradiction.
\end{proof}

For a level $\fa$ supported on $S$ and $J\subseteq\GL_r(A/\fa)$ put
$I(J)=[\SL_r(A/\fa):J\cap\SL_r(A/\fa)]$.

\emph{The varieties $M_{\fa,J}$.}
Fix generators $a_1=T,a_2,\dots,a_m$ of $A$ as an $\Fq$-algebra and a
finite presentation.  Let $Y$ be the affine scheme of finite type over $k$
whose points with values in a field $L\supseteq k$ are the tuples of
$\tau$-polynomials $(\phi_{a_1},\dots,\phi_{a_m})$ over $L$ of
$\tau$-degrees $r\deg a_i$, with linear coefficients $a_i$, with $\phi_T$
normalized and with nonzero top coefficients, satisfying the commutation
relations and the relations of the presentation; these are exactly the
normalized Drinfeld $A$-modules of rank $r$ over $L$ with characteristic
map the inclusion.  For a nonzero ideal $\fa$ let $Y_\fa\to Y$ be the scheme
of full $\fa$-level bases, the $r$-tuples of $\fa$-torsion points of the
universal module whose map $(A/\fa)^r\to\phi[\fa]$ is an isomorphism, an
open and closed condition on the finite scheme of $r$-tuples of torsion
points.  The group $\GL_r(A/\fa)$ acts on $Y_\fa$ by change of basis, and the
group $\mu$ of the $\xi$ with $\xi^{q^R-1}=1$ acts on $Y$ and $Y_\fa$ by
$\phi\mapsto\xi^{-1}\phi\,\xi$ and $e_i\mapsto\xi^{-1}e_i$, commuting with
$\GL_r(A/\fa)$.  Let $k_1=k\,\mathbb{F}_{q^R}$, which contains $\mu$, and
for $J\subseteq\GL_r(A/\fa)$ let $M_{\fa,J}$ be the spectrum of the ring of
invariants of $J\times\mu$ in the coordinate ring of $Y_\fa\otimes_kk_1$.
It is an affine scheme of finite type over $k_1$, and its geometric points
are the isomorphism classes of pairs consisting of a Drinfeld $A$-module of
rank $r$ over $\kbar$ with characteristic map the inclusion and a $J$-orbit
of full $\fa$-level bases (proof of Theorem~\ref{thm:modfin}); it is the
affine Drinfeld modular variety of generic characteristic with level
structure $J$ that we use.  The \emph{total degree} of a closed point $P$ is
$[\kappa(P):k]$, and a point has geometric endomorphism ring $A$ if its
underlying module does.

\begin{theorem}
\label{thm:modfin}
Fix $A$, $r\ge3$, $D$ and a finite set $S$ of primes.  There is
$I_0=I_0(A,r,D,S)$ such that for every level $\fa$ supported on $S$ and every
$J$ with $I(J)\ge I_0$, the corresponding modular variety $M_{\fa,J}$ has
only finitely many points of total degree at most $D$ over $k$ with
geometric endomorphism ring $A$.  The underlying normalized modules, for all
these $\fa$ and $J$ together, form one finite list.
\end{theorem}

\begin{proof}
Since $A/\fa$ is finite, choose a nonzero monic
$b\in\fa\cap\Fq[T]$.  Normalization makes $\phi_b$ monic, and its
derivative is $b\in k^\times$, so $\phi[b]$ is finite and étale over $Y$.
Each generator of $\fa$ acts by an endomorphism of $\phi[b]$ with open and
closed zero fibre.  The intersection of these finitely many zero fibres
is $\phi[\fa]$.  The basis locus in its $r$-fold fibre product is open and
closed, so $Y_\fa$ is finite and étale over $Y$.  After base change to
$k_1$, the finite constant group $J\times\mu$ acts with affine quotient
$M_{\fa,J}$.  Its geometric points are the orbits, since invariants
separate distinct finite orbits in every characteristic.  Every Drinfeld module over $\kbar$ is isomorphic to a normalized
one (Lemma~\ref{lem:normalize}), and two isomorphic normalized modules
differ by a scalar $\xi$ with $\xi^{q^R-1}=1$, by the top coefficient of
$\phi_T$; this scalar acts on level bases too, so the orbits of $J\times\mu$
are the isomorphism classes of pairs, as asserted above.

Let a point downstairs have degree at most $D$.  For a normalized coordinate
$c$, the polynomial $\prod_{\xi^{q^R-1}=1}(X-c(\xi\cdot\phi))$ has coefficients in
the field of the point after the constant extension, so every normalized
coordinate has total degree at most $q^R-1$ over it, and the coefficient
field has total degree bounded in terms of $A,r,D$, independently of the
level; this bounds the inseparable degree too.  The $J$-orbit of the basis
has Galois orbit of size at most $q^R-1$ over the compositum, so there is a
numerical field $E$ of total degree at most $D_2(A,r,D)$ with
$\rho_{\phi,\fa}(G_E)\subseteq J$, where $\phi$ is normalized over its
coefficient field $F_0\subseteq E$.  Since $[E:F_0]\le D_2$, the special linear
index of the image of $G_{F_0}$ at level $\fa$ is at least $I(J)/D_2$ (if
$H_1\subseteq H_0$ has index at most $D_2$, so does $H_1\cap S'$ in $H_0\cap S'$ for
any subgroup $S'$).  For $j$ with $\fa\mid\fa_j$, $I_j(\rho_{\phi,S}(G_{F_0}))$ is
at least this.  By Proposition~\ref{prop:noescape} with the degree bound
$D_2$, if $I(J)\ge D_2I_*$ then $H(\phi)\le H_*$, and Northcott gives one
finite list of normalized modules.  At a fixed level each module has
finitely many full bases, so each quotient has finitely many such points.
\end{proof}

In particular, the normalized modules $\phi$ with $\End_{\kbar}(\phi)=A$
that are defined over a field $L$ of total degree at most $D$ over $k$ and
carry a $J$-orbit of full $\fa$-level bases fixed by $G_L$, for some level
$\fa$ supported on $S$ and some $J$ with $I(J)\ge I_0(A,r,D[k_1:k],S)$,
form a finite list.  The basis entries lie in $L^{\rm sep}$ by the finite
étale level construction.  Thus the image of the pair in the quotient of
$Y_\fa$ by $J$ is an $L^{\rm sep}$-point fixed by $G_L$, hence an $L$-point.
The pair defines a point of $M_{\fa,J}$ with residue field contained in
$Lk_1$, and Theorem~\ref{thm:modfin} applies with $D[k_1:k]$ in place of $D$.

This is the finiteness of points of bounded degree that the rank-two
argument obtained from curves; here it uses neither gonality nor an
Albanese map of a higher-dimensional Drinfeld modular variety.

\begin{proposition}
\label{prop:smalllevel}
For fixed $A,r,D'$ and $S$ there is $m_*=m_*(A,r,D',S)$ such that
$K_S(m_*)\subseteq D(\rho_{\phi,S}(G_{F_0}))$ for all normalized modules over
their coefficient fields of degree at most $D'$ with geometric endomorphism
ring $A$.
\end{proposition}

\begin{proof}
Choose $b\ge1$ with $2^b\ge I_*$ (Proposition~\ref{prop:noescape}) and apply
Proposition~\ref{prop:cert}.  In the first alternative we have
$K_S(2\cdot4^{b-1})$.  In the second, at the single level $\fa_{4^b}$, the
height is at most $H_*$, and these modules form a finite list by
Northcott.  Only now apply
Fact~\ref{fact:PR} to the finitely many modules of this list: their local
images at $S$ have finite index, so their indices $I_j$ are bounded by some
$B_*$, and with $b'\ge1$ and $2^{b'}>B_*$ Proposition~\ref{prop:cert} gives
$K_S(2\cdot4^{b'-1})$ for each of them.  Take $m_*$ the larger exponent.
\end{proof}

No maximum of individual constants of Fact~\ref{fact:PR} over a family of
unbounded height is taken.

\section{Proof of Theorem~\ref{thm:A}}
\label{sec:proofA}

Take first a normalized Drinfeld $A$-module $\phi$ of rank $r$ with
$\End_{\kbar}(\phi)=A$ over its coefficient field $F_0$ with
$[F_0:k]\le D'$.  Choose $N$ large enough for
Propositions~\ref{prop:residual}, \ref{prop:locallift} and~\ref{prop:indep},
let $S$ be the (nonempty) set of primes of degree at most $N$, and put
$D_{\rm ad}=D(\rho_\phi(G_{F_0}))$ and $D_S=\pr_SD_{\rm ad}$.  Then $D_S\supseteq
K_S(m_*)$ by Proposition~\ref{prop:smalllevel}, and the projection of
$D_{\rm ad}$ to the other factors is
$\prod_{\lambda\notin S}\SL_r(A_\lambda)$ by Proposition~\ref{prop:indep}.

\begin{lemma}
\label{lem:smallblock}
Every nonabelian continuous finite simple quotient of a closed subgroup
$J\subseteq\prod_{\lambda\in S}\SL_r(A_\lambda)$ has order at most
$\max_{\lambda\in S}\#\SL_r(\kappa_\lambda)$.
\end{lemma}

\begin{proof}
The intersection of $J$ with the product of the first congruence kernels is
pro-$p$, so it dies in a nonabelian simple quotient, which is therefore a
simple quotient of a subgroup of $\prod_{\lambda\in S}\SL_r(\kappa_\lambda)$.
Projecting to the first factor, the image of the kernel in the simple
quotient is normal: if trivial, the quotient comes from a subgroup of the
first factor; if everything, restrict to the kernel and continue with the
remaining factors.
\end{proof}

By \eqref{eq:PSLorder} every simple quotient of a factor $\SL_r(A_\lambda)$
with $\lambda\notin S$ has larger order.  Applying the two-factor argument of
Proposition~\ref{prop:indep} to $D_S$ and the complementary product, a
nontrivial common quotient would have a continuous finite simple quotient
coming from
one complementary factor, which Lemma~\ref{lem:smallblock} forbids.  Hence
\begin{equation}\label{eq:Dad}
  D_{\rm ad}=D_S\times\prod_{\lambda\notin S}\SL_r(A_\lambda)\supseteq
  K_S(m_*)\times\prod_{\lambda\notin S}\SL_r(A_\lambda),
\end{equation}
the principal congruence subgroup of $\SL_r(\Ahat)$ of level
$\prod_{\lambda\in S}\lambda^{m_*}$.  For any subgroup $H$ of $\GL_r(\Ahat)$,
\begin{equation}\label{eq:indexid}
  [\GL_r(\Ahat):H]=[\Ahat^\times:\det H]\,
  [\SL_r(\Ahat):H\cap\SL_r(\Ahat)]
\end{equation}
when these are finite.  The second factor is bounded by \eqref{eq:Dad} and
the first by Proposition~\ref{prop:det}, independently of the module.

\begin{lemma}
\label{lem:commonlevel}
Let $r\ge3$.  For closed subgroups $H\subseteq\GL_r(\Ahat)$ of index at most
$B$, the groups $D(H)$ contain a common principal congruence subgroup of
$\SL_r(\Ahat)$.
\end{lemma}

\begin{proof}
$H$ is open.  Its action on cosets gives a homomorphism to a symmetric
group of order at most $B!$.  For every $\lambda$ of large degree,
$\SL_r(A_\lambda)$ is perfect and its only nonabelian continuous finite
simple quotient has
order larger than $B!$ (Lemma~\ref{lem:simplequot}), so it acts trivially,
lies in $H$, and by perfectness in $D(H)$.  For the finitely many remaining
primes $S_0$, the intersection of $H$ with
$\prod_{\lambda\in S_0}\GL_r(A_\lambda)$ has index at most $B$ there, so its
indices $I_j$ are at most $B$; with $2^b>B$, Proposition~\ref{prop:cert} puts
$K_{S_0}(2\cdot4^{b-1})$ in its derived group, hence in $D(H)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Let $[L:k]\le D$ and let $\phi$ be as in the theorem.  By
Lemma~\ref{lem:normalize} there is $L^+\supseteq L$ with $[L^+:L]\le q^R-1$
over which $\phi$ is isomorphic to a normalized module $\tilde\phi$, defined
over its coefficient field $F_0\subseteq L^+$, with $[F_0:k]\le D'=(q^R-1)D$
and $\End_{\kbar}(\tilde\phi)=A$.  Identifying the Tate modules through the
isomorphism, the image of $G_{L^+}$ has index at most $[L^+:F_0]\le D'$ in
$\rho_{\tilde\phi}(G_{F_0})$, and it is contained in $\rho_\phi(G_L)$.  The
bound for normalized modules gives (a) with a constant depending only on
$A,r,D$.  Lemma~\ref{lem:commonlevel} applied to the images of index at
most $C(A,r,D)$ gives (b); principal congruence subgroups are normal in
$\GL_r(\Ahat)$, so the choices of bases do not matter.
\end{proof}

For modules as in Theorem~\ref{thm:A}, the proof also shows that the
closed commutator subgroup of the image contains $\prod_\lambda\SL_r(A_\lambda)$
over primes of degree above a bound depending only on $A,r,D$.
Propositions~\ref{prop:locallift} and~\ref{prop:indep} give the large-prime
assertions for normalized modules with geometric endomorphism ring $A$
over their coefficient fields.  Uniform surjectivity of
the residual representation onto $\GL_r$ at large primes fails in general
over varying $L$: for odd $q$, fix $\phi$ over $k$ with
$\End_{\kbar}(\phi)=A$; at every prime $\lambda$ with
$\bar\rho_{\phi,\lambda}(G_k)=\GL_r(A/\lambda)$, which holds at all but
finitely many primes by Fact~\ref{fact:PR}, the quadratic subextension
$L_\lambda$ of $k(\phi[\lambda])$ fixed by the elements whose residual
determinant is a square has degree $2$, and over $L_\lambda$ the residual
image at $\lambda$ has index $2$ in $\GL_r(A/\lambda)$ (see also
\cite[Remark~5.6(1)]{AHP24}).  Such modules exist for $A=\Fq[T]$: for odd
$q$ and $r\ge3$, Ray \cite[Theorem~A]{Ray26} gives a module
$\phi_T=\theta+g_1\tau+\dots+g_r\tau^r$ of rank $r$ with
$g_i\in\Fq[\theta]$ whose
adelic image has finite index in $\GL_r(\Ahat)$, and finite index forces
$\End_{\kbar}(\phi)=A$ by the argument of step~(4) of the proof of
Proposition~\ref{prop:composite}.  Indeed, let $f$ be an endomorphism not
in the image of $A$, let $k''$ be the finite extension of $k$ generated by
its coefficients, and let $\lambda=(P)$ be a prime.  The group
$\rho_{\phi,\lambda}(G_{k''})$ commutes with the action of $f$ on
$T_\lambda\phi$.  This action is not a scalar $c\in A_\lambda$: otherwise,
for large $m$, choose $b\in A$ with $b\equiv c\bmod P^m$ and
$\deg_Tb<m\deg_TP$; then $f-\phi_b$ is nonzero, vanishes on $\phi[P^m]$,
and has $\tau$-degree less than $rm\deg_TP$, so it has fewer than
$q^{rm\deg_TP}=\#\phi[P^m]$ roots, a contradiction.  So
$\rho_{\phi,\lambda}(G_{k''})$ lies in the unit group of the centralizer of
a nonscalar matrix, a proper Zariski-closed subgroup of $\GL_r$, and as in
step~(4) it has infinite index in $\GL_r(A_\lambda)$.  It has finite
index in $\rho_{\phi,\lambda}(G_k)$, so $\rho_{\phi,\lambda}(G_k)$ and
$\rho_\phi(G_k)$ have infinite index as well, contrary to the choice of
$\phi$.  Thus uniform full residual surjectivity over varying base fields
fails already for $D=2$, for every $A$ with $q$ odd for which a module
$\phi$ over $k$ with $\End_{\kbar}(\phi)=A$ exists, in particular for
$A=\Fq[T]$ with $q$ odd and $r\ge3$.
The determinant index is uniformly bounded by
Proposition~\ref{prop:det}, using the bounded-degree normalization of
Lemma~\ref{lem:normalize} and passage back to $L$.

\section{Proof of Corollary~\ref{cor:B}}
\label{sec:proofB}

(a) The image of $\rho_\phi(G_L)$ in $\GL_r(A/\fa)$ has index at most $C$, and
it is isomorphic to $\Gal(L(\phi[\fa])/L)$, the division points being
separable in generic characteristic.

(b) Nonzero isogenies are separable in generic characteristic (compare
lowest terms with $\phi_T$), so $\#\ker f=q^{\deg_\tau f}$ and $W=\ker f$ is a
finite $A$-submodule of the torsion, stable under $G_{L'}$.  At a prime
$\lambda$, with $Q=\#\kappa_\lambda$, the $\lambda$-primary part of $W$ in
elementary-divisor coordinates of $(K_\lambda/A_\lambda)^r$ is
$\bigoplus_i\lambda^{-a_i}A_\lambda/A_\lambda$ with $a_1\ge\dots\ge a_r$, and
primitivity means $a_r=0$.  The matrices $g=I+\sum_{i<r}x_iE_{ri}$, which add
$x_i$ times the last basis vector to the $i$-th, satisfy $gW=W$ if and only
if $\lambda^{-a_i}x_i\in A_\lambda$ for all $i<r$, since the last coordinate of
$W$ is zero; so distinct classes of $(x_i\bmod\lambda^{a_i})_{i<r}$ give
distinct submodules $gW$, and the $\GL_r(A_\lambda)$-orbit of the
$\lambda$-primary part has at least $\prod_{i<r}Q^{a_i}$ elements, its order.
Multiplying over the primes, the $\GL_r(\Ahat)$-orbit of $W$ has at least
$\#W$ elements.  For a subgroup $H$ of index at most $C$, every $H$-orbit
in a $\GL_r(\Ahat)$-orbit has at least $1/C$ of its size, since
$[H:H\cap\Stab(W)]\ge[\GL_r(\Ahat):\Stab(W)]/[\GL_r(\Ahat):H]$.  The
$\rho_\phi(G_L)$-orbit of $W$ has at most $[L':L]\le d$ elements.  Hence
$\#W\le Cd$.

\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, drafting, manuscript
organization, citation checking and language editing.  The author reviewed
and approved the final manuscript and accepts full responsibility for its
contents.

\begingroup\raggedright

\endgroup

\end{document}